\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{mathtools,amssymb,booktabs,microtype,tikz}
\DeclareMicrotypeSet[expansion]{bodytext}{encoding=T1,family={rm*,sf*}}
\UseMicrotypeSet[expansion]{bodytext}
\usetikzlibrary{arrows.meta,decorations.markings}
\definecolor{curve}{RGB}{0,106,160}
\definecolor{phase}{RGB}{177,66,10}
\definecolor{guide}{RGB}{82,96,107}
\usepackage[colorlinks=true,linkcolor=curve,citecolor=curve,urlcolor=curve]{hyperref}
\hypersetup{pdfauthor={Haibo Lu},
  pdftitle={Continuous null controls in small time and the critical dimension},
  pdfsubject={Continuous selection, endpoint directions, regular returns and oscillations},
  pdfkeywords={control-affine systems, null controllability, critical dimension, continuous selection}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfglyphtounicode
 \pdfglyphtounicode{parenleftbig}{0028}
 \pdfglyphtounicode{parenrightbig}{0029}
 \pdfglyphtounicode{parenleftBig}{0028}
 \pdfglyphtounicode{parenrightBig}{0029}
 \pdfglyphtounicode{parenleftbigg}{0028}
 \pdfglyphtounicode{parenrightbigg}{0029}
 \pdfglyphtounicode{producttext}{220F}
 \pdfglyphtounicode{productdisplay}{220F}
 \pdfglyphtounicode{tfm:msbm10/Q}{211A}
 \pdfglyphtounicode{uniontext}{22C3}
 \pdfglyphtounicode{braceleftbig}{007B}
 \pdfglyphtounicode{bracerightbig}{007D}
 \pdfglyphtounicode{parenleftBigg}{0028}
 \pdfglyphtounicode{parenrightBigg}{0029}
 \pdfglyphtounicode{ceilingleftBigg}{2308}
 \pdfglyphtounicode{ceilingrightBigg}{2309}
 \pdfglyphtounicode{summationtext}{2211}
 \pdfglyphtounicode{summationdisplay}{2211}
 \pdfglyphtounicode{integraltext}{222B}
 \pdfglyphtounicode{integraldisplay}{222B}
 \pdfglyphtounicode{uniondisplay}{22C3}
 \pdfglyphtounicode{bracketleftbig}{005B}
 \pdfglyphtounicode{bracketrightbig}{005D}
 \pdfglyphtounicode{tfm:msbm10/N}{2115}
 \pdfglyphtounicode{hatwide}{0302}
 \pdfglyphtounicode{tfm:msbm10/R}{211D}
 \pdfglyphtounicode{tfm:msbm10/Z}{2124}
\fi
\newtheorem{main}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{theorem}[proposition]{Theorem}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[proposition]{Definition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ep}{\varepsilon}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}

\newcommand{\cJ}{\mathcal J}
\newcommand{\ii}{\mathrm i}
\newcommand{\dt}{\,\mathrm{d}t}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\osc}{osc}
\newcommand{\Np}{\mathsf N_p}
\newcommand{\Sp}{\mathsf S_p}
\newcommand{\Cp}{\mathcal C_p}
\newcommand{\Zh}{Z_p(h)}
\newcommand{\Bh}{B_p(h)}
\newcommand{\ud}{\,\mathrm{d}}
\newcommand{\sm}{C^\infty_c}
\newcommand{\ob}{\overline B}

\newcommand{\Del}{\mathcal D_{\!+}}
\newcommand{\barb}{\bar b}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\Arc}{\mathcal A}

\newcommand{\Nul}{\mathsf N_1}
\newcommand{\Sel}{\mathsf S_1}
\title[Continuous null controls and the critical dimension]
{Continuous null controls in small time\\and the critical dimension}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{January 4, 2027}

\begin{document}
\begin{abstract}
For analytic single-input control-affine systems, does small-time
local null controllability at integral cost at most the available
time imply an $L^1$-continuous choice taking zero to zero?
We prove that failure first occurs in dimension four or five.
Assuming this controllability, we construct such choices through
dimension three using polynomial clocks and input primitives of
bounded degree and piece count. In dimension four their closed direction
cone is full or a half-space. In the latter
case it suffices to choose continuously through zero on one
opposite ray at arbitrarily small times. The ray may vary.
Four-state examples admit selection despite sharp small-time
growth in pointwise sign counts. The general four-dimensional implication remains open.
In a five-state example, displacement matching precludes based
selection on the negative height axis. For $C^1$ multi-input systems
we characterize based selection by regular returns in the component
of zero at each small scale and by endpoint directions.
\end{abstract}
\maketitle

\section{The dimension of failure}\label{sec:intro}

A local choice of controls steering a state to an equilibrium
assigns a loop to the equilibrium itself. Can we choose the
controls continuously and take this loop to be the stationary
motion with zero control? This is Marbach's Open Problem~4.17
\cite{Marbach} for analytic systems with one input and an integral
budget. Zixuan He \cite[Theorems~1 and~2]{He} gives a negative
answer in dimension sixteen. We study the least dimension in
which a continuous choice through zero can fail.

Consider the control-affine system
\begin{equation}\label{eq:system}
 \dot w=f_0(w)+\sum_{i=1}^m u_i(t)f_i(w),\qquad
 w(0)=w_*\in\R^n,\qquad f_0(0)=0 .
\end{equation}
Here $m\ge1$, $u(t)\in\R^m$ and the fields are $C^1$ near zero. Write $\cE_T(w_*,u)=w(T)$ and
$E_T(u)=\cE_T(0,u)$. An endpoint condition includes existence
of the absolutely continuous solution on $[0,T]$. We use a
separate exponent for the cost so that the topology of the
selection problem stays fixed.

\begin{definition}\label{def:properties}
Fix $1\le p\le\infty$. We use the $L^1$ metric on controls.
\begin{itemize}
\item $\Np$ holds if for every $T>0$ some $\delta>0$ has the
following property. For each $|w_*|<\delta$ there exists $u$ with
$\cE_T(w_*,u)=0$ and $\|u\|_p\le T$.
\item A \emph{based choice} at time $T$ is a continuous map
\begin{equation}\label{eq:selection}
 U_T:B(0,\delta_T)\longrightarrow L^1(0,T;\R^m),\qquad
 U_T(0)=0,\qquad \cE_T(w_*,U_T(w_*))=0 ,
\end{equation}
where $\delta_T>0$. On a set containing zero we intersect
the ball with that set.
\item $\Sp$ holds if for every $T>0$ there is a based choice
with values in $L^p$ and $\|U_T(w_*)\|_p\to0$ as $w_*\to0$.
\end{itemize}
\end{definition}

For $p=1$ the cost limit is automatic and shrinking the ball gives
the budget $T$. There is no amplitude restriction. With $m=1$ and
real analytic fields, $\Nul\Rightarrow\Sel$ is the implication in
\cite[Definition~4.1, p.~39, Definition~4.16 and Open Problem~4.17,
p.~45]{Marbach}, also listed as Clopen OP-00499 \cite{Clopen}
and AIM 409 \cite{AIM}. The polynomial counterexample of He
satisfies $\Nul$, but at $T=1$ there is no based choice even
on the ray $r e_{16}$, $r\ge0$. A change of clock preserves
both properties and gives globally bounded, globally Lipschitz
analytic fields. We can impose these global conditions from
\cite[(4.1)]{Marbach} on our counterexamples as well.

Let $n_{\min}$ be the least dimension of an analytic single-input
system satisfying $\Nul$ and violating $\Sel$. We prove
\begin{equation}\label{eq:dimension}
                            4\le n_{\min}\le5 .
\end{equation}
The general four-dimensional implication remains open.
We give an exact criterion in dimension four, where a based
choice can require unboundedly many sign intervals. In the
five-state example of Theorem~\ref{thm:five}, at each fixed
$T>0$ every sufficiently small point on the negative $z$-axis
admits a null control at time $T$, yet even on that axis there
is no based choice.

\subsection{Which directions admit a finite description?}
For the dimension bounds we take $m=1$ and real analytic fields.
It is convenient to start all motions at the same point. Reversal
$u(t)\mapsto -u(T-t)$ identifies null controls with motions to
$w_*$ for
\begin{equation}\label{eq:forward}
 \dot w=F_0(w)+u F_1(w),\qquad w(0)=0,\qquad
 F_0=-f_0,\quad F_1=f_1 .
\end{equation}
We call \eqref{eq:forward} the reversed system. Its endpoint
directions point along the \emph{initial} data in \eqref{eq:system}.
We allow the clock to vary so that short inputs of large amplitude
have a finite description.

\begin{definition}\label{def:arc}
A \emph{polynomial parametrization of size at most $M$} consists
of at most $M$ successive pieces on $0\le s\le1$, with
\begin{equation}\label{eq:arc}
 \ud t=A(s)\ud s,\qquad u\ud t=B(s)\ud s,\qquad
 w_s=A F_0(w)+B F_1(w)
\end{equation}
in the reversed system. The polynomials $A,B$ have degrees at
most $M$ and $A>0$ on $(0,1)$.
A \emph{polynomial variation} is a fixed finite list of pieces
with $A,B$ polynomial in $(\tau,s)$, both zero at $\tau=0$, and
$A>0$ in the interior for all sufficiently small $\tau>0$.
Let $\Arc$ consist of zero and all $v\ne0$ realized from rest
by such a variation with endpoint $\tau^k v+O(\tau^{k+1})$ for
some positive integer $k$. Put $K=\overline{\Arc}$.
\end{definition}

A null control has size at most $M$ if its reversal admits a
polynomial parametrization of size at most $M$.
A constant clock rate includes ordinary polynomial inputs on
each piece. The choice $A=2s$, $B=1$ gives $u(t)=1/(2\sqrt t)$.
In either case the cost is $\int_0^1 |B|\ud s$. Write $m(u)$ for
the least number of intervals in a partition on each of which
$u\ge0$ a.e.\ or $u\le0$ a.e., and set $m(u)=\infty$ if no finite
partition exists. Counting zeros of the nonzero polynomials $B$
gives $m(u)\le M(M+1)$.

We can determine how much of the state space is covered by this
class under the pointwise hypothesis alone. A ray below is
$\R_+v$ with $\R_+=[0,\infty)$ and $v\ne0$.

\begin{main}\label{thm:polycone}
Let \eqref{eq:system} be real analytic with one input, $n\le4$
and $\Nul$.
\begin{enumerate}
\item In dimensions at most three, $K=\R^n$. In dimension four,
either $K=\R^4$ or a unique unit covector $\ell$ satisfies
\begin{equation}\label{eq:half}
                        K=\{v:\ell v\ge0\}.
\end{equation}
\item Take $D=\R^n$ in the full case. In \eqref{eq:half} take
$D=\{v:\ell v\ge\eta|v|\}$ for any fixed $0<\eta<1$.
There are $C,\alpha>0$ and an integer $M$ such that for every
$T>0$ there is a based choice on $D$ of size at most $M$ in
Definition~\ref{def:arc}, with
\begin{equation}\label{eq:bounded}
 \|u\|_1\le C|w_*|^\alpha,\qquad
 w(t)=0\quad(C|w_*|^\alpha\le t\le T).
\end{equation}
For each such $D$ the conclusion persists for all analytic pairs
agreeing through a sufficiently high finite order at zero.
\item In \eqref{eq:half}, $\Sel$ holds if and only if at
arbitrarily small times $T>0$ there is a based choice on
\emph{one} ray $\R_+v$ with $\ell v<0$. The ray may depend on $T$.
If $\Sel$ fails, there is $T_0>0$ such that for $0<T<T_0$ no
continuous curve of null controls through the zero control steers
data $w_*(s)=s v+o(s)$ with $\ell v<0$ for all small $s\ge0$.
\end{enumerate}
\end{main}

In particular we obtain the lower bound in \eqref{eq:dimension}.
Part~(2) makes no assertion on the boundary in \eqref{eq:half}.
In any dimension fullness is equivalent to $\Nul$ with uniformly
bounded polynomial size (Proposition~\ref{prop:words}).
For \eqref{eq:half}, the size required in any fixed strict
opposite sector tends to infinity as duration and cost vanish.

To determine $K$ we seek a subspace of codimension at most one in it.
Straightening the input gives two signed directions when $n\ge2$.
For the remaining one or two coordinates we compare each height
velocity with the slope of a graph. In four dimensions we need
\emph{one graph for both heights}. We obtain its slopes by
minimizing over mixtures of primitive levels and solving a singular
equation. Write $x$ for the first transverse coordinate after
straightening the input. Either the sum of the final heights
is nonnegative for all sufficiently short, small motions from
rest with $x(T)=0$, contrary to $\Nul$, or we obtain a missing
direction.
The exact correction in part~(3) needs only an interior sector
and a short excursion to the other side.

Theorem~\ref{thm:osc} gives four-state polynomial systems with
$K=\{z\ge0\}$ and even $\mathsf S_\infty$. For any prescribed
rational $\beta>0$ we can arrange that every motion from rest
to $z<0$ at small time $T$ needs $m(u)\ge cT^{-\beta}$,
regardless of the integral cost. Separately chosen controls
with $m(u)\le CT^{-\beta}$ cover a ball of sharp power order.
At fixed time, every based choice on the negative axis has
$m(u)\to\infty$ as the data approach zero through nonzero values.
Thus four is the first dimension in which $\Nul$ for an
analytic single-input system need not yield a based choice
with a locally uniform sign bound.

\subsection{How an additional coordinate prevents selection}
The four-dimensional construction allows a planar oscillation to
grow gradually from rest. We now use an extra coordinate $x$ to
record the displacement between successive turns. Take
$w=(r,h,y,x,z)$ and set
\begin{equation}\label{eq:prototype}
\begin{aligned}
 Q_*(r,h,y)&=r^{55}+rh^{42}+y^{35},\qquad D(y,x)=y^{37}-x^{11},\\
 L_+(r,h,y,x)&=r^{580}+\big(h^{316}+D(y,x)^8\big)Q_*^2-h^{450},\\
 \Del(w)&=(0,r,h,r^5+h^4,L_+).
\end{aligned}
\end{equation}
We call $z$ the height. A $j$-jet specifies both fields through
ordinary total degree $j$ at zero. The following example gives
the upper bound in \eqref{eq:dimension}.

\begin{main}\label{thm:five}
For \eqref{eq:system} with $f_0=-\Del$ and $f_1=e_r$,
there are $c,T_0>0$ such that
\begin{equation}\label{eq:ball}
 0<T\le T_0,\quad |w_*|<cT^{8104}
 \quad\Longrightarrow\quad
 \exists\,u,\quad \|u\|_\infty\le T,\quad \cE_T(w_*,u)=0 .
\end{equation}
For every $T,\delta>0$ there is no continuous $U:[0,\delta)\to L^1(0,T)$
with $U(0)=0$ and $\cE_T(-\lambda e_z,U(\lambda))=0$ throughout the
interval. Both conclusions hold for every analytic pair with the
same $580$-jet, with constants allowed to depend on the pair.
\end{main}

The drift has degree $580$, and successive integration gives
global solutions for integrable controls. The multiplier
$(1+|w|^{1160})^{-1}$ on the drift preserves its $580$-jet and
gives globally bounded, globally Lipschitz analytic fields.
For $T\le1$ the pointwise controls satisfy $\|u\|_1\le T^2$
and $\|u\|_p\le T$ for every $p$. One can wait at zero after
arrival. Corollary~\ref{cor:higher} gives examples in every
dimension $n\ge5$.

Consider the reversed motion for \eqref{eq:prototype} ending
at $-\eta e_z$, $\eta>0$. The sign of the height bounds the
integral of $(h^{316}+D^8)Q_*^2$ by $\int_0^T h^{450}\ud t$.
The weight vanishes only at $h=0$, $y^{37}=x^{11}$. Away from
that curve the bound controls the error in imposing $Q_*=0$
in $\dot h=r$, $\dot y=h$. On the exact oscillator the integral
of $r^5$ between turns vanishes and that of $h^4$ is positive.

The endpoint also requires $r(T)=h(T)=y(T)=x(T)=0$.
For small motions, this return of the base and the integral
bound give a passage through a maximum of $|h|$ with both ends
near the curve. The change in $x$ between them must match an
odd number of the turn increments to high accuracy. The resulting
gaps in the possible maxima accumulate at zero. The maximum depends
continuously on the control, even if a maximizing time does not.

Theorem~\ref{thm:family} distinguishes matching the two ends
at discrete scales from matching them at every small scale.
It also gives a four-state family in which pointwise
controllability suffices. Changing the pure power $r^{580}$
leads to both examples where a finite jet determines failure
and examples where none does. It also yields a sharp threshold in $p$ for $\Sp$
(Theorem~\ref{thm:cost}).

\subsection{Costs, returns and related theory}
The conjecture following Coron's Definition~1.1
\cite[p.~805]{Coron95} specializes here, for analytic fields,
to $\mathsf N_\infty\Rightarrow\mathsf S_\infty$.
Indeed, at a fixed horizon use successively shorter times on
nested shrinking balls and wait at rest. Under $\mathsf N_\infty$
this gives pointwise controls with amplitude tending to zero.
Conversely, shrinking the ball gives the prescribed budget.
The amplitude limit and $L^1$ continuity imply value zero.
Retraction to a smaller closed ball extends a local map to the
whole space with the endpoint requirement on that ball.

Each row below disproves this implication as well as
$\Nul\Rightarrow\Sel$. The columns give the dimension, drift
degree and guaranteed exponent for a ball of radius $cT^N$
with amplitude at most $T$.
\[
\begin{array}{lrrr}
 \toprule
 & n& d& N\\ \midrule
 \text{Displacement between turns (Theorem~\ref{thm:five})}&5&580&8104\\
 \text{One chain of length three (Theorem~\ref{thm:example})}&8&144&7100\\
 \text{Two oscillating chains (Theorem~\ref{thm:example})}&11&376&24826\\
 \bottomrule
\end{array}
\]
For small nonzero data use time $(2|w_*|/c)^{1/N}$. Waiting and
decreasing $c$ give the polynomial ball condition of
\cite[Open Problem~4.24]{Marbach} for $0<T\le1$. We claim no
optimality for these degrees or exponents. In a second system
on $\R^{16}$ satisfying $\Nul$, He \cite[Theorem~3]{He} rules
out every such polynomial radius. For small $T$, steering
$r e_{16}$, $r>0$, to zero at time $T$ with $\|u\|_1\le T$ requires
$r\le C e^{-c/T}$.

Coron's feedback theorem \cite[Theorem~1.4]{Coron95} assumes
continuous selection.
See also \cite{Coron92} on stabilization and
\cite[Definition~1.3]{MarbachHDR}, \cite[Definitions~1.1--1.3]{BM}
on amplitude and Sobolev costs.

Boarotto \cite[\S\S1.3--1.4, Theorems A and B]{Boarotto}
obtains continuous right inverses from a polynomial forward ball
for analytic systems at a drift equilibrium with a fixed compact
convex control set containing zero. A fixed terminal piece and
positive durations allow a nonzero control at the center.
Our inversion for \eqref{eq:prototype} also gives such a section
for the reversed system at each fixed small scale. Its value
at zero must be nonzero by Theorem~\ref{thm:five}.

For general $C^1$ fields and several inputs, $\Np$ already gives
arbitrarily small returns with surjective endpoint derivative.
Thus a continuous choice exists if its value at zero is free
(Theorem~\ref{thm:point}).
For $\Sp$ the component of zero among small returns must contain
a regular return at each small scale. This condition is also
sufficient (Theorem~\ref{thm:path}). Theorem~\ref{thm:cone}
gives an equivalent test by directions of connected families
of arbitrary controls. For analytic fields a power bound in
this test characterizes continuous tangent variations of a
common order (Theorem~\ref{thm:power}). Compare
\cite[Definition~4.18, Lemma~4.19 and Theorem~4.22]{Marbach}.

\par\noindent\textbf{Organization.}
Sections~\ref{sec:polynomial}--\ref{sec:comparison} prove
Theorem~\ref{thm:polycone}, using the singular equation proved in
Appendix~\ref{sec:singular}. Sections~\ref{sec:sign-lower}
and~\ref{sec:sign-upper} determine the number of sign intervals.
The same planar coordinates lead to the obstruction and the
exact controls in Sections~\ref{sec:family}--\ref{sec:integrability}.
Sections~\ref{sec:rank}--\ref{sec:power} develop the general
criteria. Appendix~\ref{sec:lowdim} gives an alternative proof
of Theorem~\ref{thm:lowdim} by scalar comparison.
Sections~\ref{sec:eight}--\ref{sec:examples} use two phase
measurements to distinguish continuous tangency from a based
choice of exact controls on a ray.

\par\noindent\textbf{Conventions and notation.}
Norms are Euclidean with induced operator norms unless specified,
and balls are open. We use coordinate vectors $e_i$,
$x_+=\max(x,0)$, $a\lesssim b$ for $a\le Cb$, $a\asymp b$ for
two-sided comparability, and $a\gg b$ for $b=o(a)$ on positive
quantities. Constants may change and may depend on a fixed horizon.
Dots denote physical time derivatives. Controls are identified
a.e.\ and extended by zero when comparing different durations.
In $u*v$ the control $u$ comes first. On an interval $[0,T]$
write $\check u(t)=-u(T-t)$. Reversal is an involutive
isometry for every cost, also for several inputs, and preserves
$m(u)$ for scalar inputs. Waiting at zero precedes a short motion
from rest and follows a short null motion.

\section{Exact steering inside the polynomial cone}\label{sec:polynomial}

We first separate inversion from the dimension bound. Throughout
this section the fields are analytic and the control is scalar.
The constructions work in every dimension. In particular we can
prove parts~(2) and~(3) of Theorem~\ref{thm:polycone} assuming the
specified shape of $K$. We will then ask which shapes are possible.

\subsection{Clocks, changes of coordinates and addition}
Consider a finite list of pieces as in Definition~\ref{def:arc},
allowing $A,B$ to be analytic near $\{0\}\times[0,1]$ in
$(\tau,s)$. Both vanish at $\tau=0$ and $A>0$ on $0<s<1$ for
all small $\tau>0$.
In the interior of a piece the clock
$t(s)=\int_0^s A(\tau,\xi)\ud\xi$ has a smooth inverse and the
input is $B/A$. For $\tau>0$ the input varies continuously in
$L^1$, even for a ratio unbounded at an end. In fact, deleting
short end intervals in $s$ costs at most the integral of $|B|$
there, locally uniformly in the parameters. On the remaining
interval the inverse, the ratio and the physical endpoints vary
continuously. Truncation and continuity of translation in $L^1$
give the assertion for the whole concatenation. Duration and
cost are $O(\tau)$ at zero. The same arguments apply with
auxiliary parameters in a compact set.

The flow of \eqref{eq:arc} is analytic in the parameters and the
initial state near $\tau=0$, by analytic dependence for ordinary
differential equations. At $\tau=0$ it is the identity. To return
to polynomial data we will use the following truncation.

\begin{lemma}\label{lem:trunc}
Suppose that on each piece of such a list the Taylor coefficients
of $A,B$ in $\tau$ are polynomials in $s$, with no common degree
bound required. For each $k\ge1$ the endpoint from rest through
order $k$ is realized by a polynomial variation.
\end{lemma}
\begin{proof}
Truncate $A,B$ at degree $k$ in $\tau$. Add $C\tau^{k+1}$
to each truncated $A$, where $C$ exceeds a uniform bound on
the remainder divided by $\tau^{k+1}$ in absolute value.
This ensures positivity even near the ends. The change in the
right-hand side in \eqref{eq:arc} is $O(\tau^{k+1})$ uniformly
on a small state box. Gronwall's inequality gives the same bound
on the change of endpoint.
\end{proof}

Take leading vectors $v_i$ of orders $k_i$ and a common multiple $k$.
For positive $c_i$ concatenate the variations with parameters
$\tau_i=c_i^{1/k_i}\tau^{k/k_i}$. The endpoint has expansion
\begin{equation}\label{eq:add}
                  \tau^k \sum_i c_i v_i+O(\tau^{k+1}).
\end{equation}
Indeed, each later flow has initial-state derivative $I+O(\tau)$
and acts on a point of order $O(\tau^k)$. Thus $\Arc$ is a convex
cone. The endpoint is analytic also in the positive coefficients.
We may replace them by analytic $c_i(\tau)$ with $c_i(0)>0$ and use Lemma~\ref{lem:trunc} for leading terms.

An analytic coordinate change fixing zero acts by its derivative
on $\Arc$. Replacing $F_0$ by $F_0+gF_1$ for analytic $g$ with
$g(0)=0$ leaves $\Arc$ unchanged. Along a prescribed motion
replace $B$ by $B-A g(w)$. Since the coefficients in
\eqref{eq:arc} vanish at $\tau=0$, each successive Taylor
coefficient of $w$ is an integral of a polynomial in $s$
involving only earlier orders, plus the initial coefficient
from the preceding piece. Thus Lemma~\ref{lem:trunc} applies to
the replacement as well as its inverse. For arbitrary integrable
inputs in a fixed small chart the cost changes by at most $Ct$
in duration $t$. Smallness is sufficient here. Integrating the
bounds on the fields up to first exit keeps every motion from
zero in the chart when duration and integral cost are small.

\subsection{A uniform correction on compact sets}
Every interior point of $K$ belongs to $\Arc$. Enclose it in
a simplex in the interior and approximate the vertices by elements
of $\Arc$. Convexity gives the claim. The same argument works in
the relative interior. We need exact inversion on compact sets,
including when the initial point varies.

\begin{lemma}\label{lem:sector}
Let $\mathcal P$ be a compact set of pairs $(X,Y)$ in
$\R^n\times\R^n$ with $Y-X\in\operatorname{int} K$.
If $K$ is full or a half-space, there is an integer $k\ge1$
such that, for all small $\tau>0$, one can steer
$\tau^k X$ to $\tau^k Y$ in the reversed dynamics by polynomial
parametrizations of uniformly bounded size, with coefficients
analytic in $(\tau,X,Y)$ near $\{0\}\times\mathcal P$.
The duration and cost are $O(\tau)$.
\end{lemma}
\begin{proof}
When $K$ is full, take variations for the positive and negative
coordinate vectors. In \eqref{eq:add} fix all negative-direction
coefficients at a constant larger than $1+\max_{\mathcal P}|Y-X|$.
The other $n$ coefficients can then represent $Y-X$ with strictly
positive values. For a half-space take $n$ vectors in
$\{\ell v=1\}$ whose simplex contains all
$(Y-X)/\ell(Y-X)$ in its relative interior.
The $n$ vectors form a basis, and the coefficients of $Y-X$
are again strictly positive.

Use the common order in \eqref{eq:add}. The endpoint from
$\tau^k X$, divided by $\tau^k$, extends analytically through
zero and equals $X+\sum_i c_i v_i$ there.
The derivative in the $n$ free coefficients is an invertible
constant matrix at zero. The analytic implicit function theorem
gives positive coefficients for the required endpoint. On a
compact neighborhood of the limiting coefficients the derivative
is uniformly close to that matrix. Applying its inverse and the
mean value estimate on small balls gives uniform local uniqueness,
so the local solutions agree after shrinking their domains.
The changes of parameter preserve the degrees in $s$ of the
individual pieces. The cost and time estimates follow from
vanishing at $\tau=0$.
\end{proof}

We can now correct a family on one opposite ray by displacements
strictly inside $K$.

\begin{proof}[Proof of Theorem~\ref{thm:polycone}\textup{(2) and (3)} under \textup{(1)}]
\textbf{(2).} For $w_*\ne0$, take
$\tau=|w_*|^{1/k}$, $X=0$, $Y=w_*/|w_*|$ in
Lemma~\ref{lem:sector}, using the compact set of unit directions
in $D$. We wait at rest, then use the exact motion, and reverse.
Waiting costs one more constant piece. Reversal reverses the
list and replaces $(A(s),B(s))$ by $(A(1-s),-B(1-s))$.
The controls vanish after arrival and satisfy \eqref{eq:bounded}
with $\alpha=1/k$. The cost bound gives continuity at zero.

For each of the finitely many variations of order $k_i$ the
state is $O(\tau)$ in its own parameter. Agreement through order
$k_i$ gives a forcing error $O(\tau^{k_i+2})$ in \eqref{eq:arc}.
Gronwall's inequality gives the same endpoint error. Hence
agreement through the maximum of these orders retains all the
leading vectors used for $D$. Repeat the inversion with these
vectors. Constants and neighborhoods may depend on the pair.

\smallskip\noindent\textbf{(3).}
Let a continuous curve of controls through zero reach
$\gamma(s)=s v+o(s)$ from rest in \eqref{eq:forward} at time
$T'$, with $\ell v<0$. Choose $L>0$ with $-L\ell v>3$.
We first follow this curve at $s=L|w_*|$, then apply
Lemma~\ref{lem:sector} with
\begin{equation}\label{eq:correct}
 X=\gamma(L|w_*|)/|w_*|,\qquad Y=w_*/|w_*|,\qquad
 \tau=|w_*|^{1/k}.
\end{equation}
For small nonzero data the pairs lie in a compact set with
$\ell(Y-X)\ge1$ (Figure~\ref{fig:sector}). The normalized data $X,Y$ vary
continuously away from zero by continuous dependence on controls
in $L^1$. Both costs and the additional duration tend to zero.
At every $T>T'$ we thus get a based choice by waiting,
concatenation and reversal. Failure at $T_0$ excludes all such
curves for $T'<T_0$. Conversely $\Sel$ includes every ray at
each horizon.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\fill[curve!8] (-3.0,0) rectangle (4.3,1.52);
\coordinate (X) at (1.65,-3.03);
\coordinate (Y) at (.72,.54);
\fill[curve!16] (X)--(-2.99,1.35)--(1.28,1.35)--cycle;
\draw[guide] (-3.0,0)--(4.3,0) node[right] {$\ell=0$};
\draw[guide,->] (0,-1.24)--(0,1.74) node[above] {$\ell$};
\draw[curve,dotted,thick] (X)--(-2.99,1.35) (X)--(1.28,1.35);
\draw[guide,dashed] (0,0) circle (.90);
\draw[phase,thick,->] (0,0)--(X) node[below] {$X$};
\draw[curve,very thick,->] (X)--(Y) node[above right] {$Y$};
\fill (0,0) circle (1.2pt) node[below left] {$0$};
\fill[phase] (X) circle (1.5pt);
\fill[curve] (Y) circle (1.5pt);
\node[anchor=west,text=curve] at (2.5,.76) {$\ell>0$};
\node[anchor=west,align=left] at (2.04,-1.45) {all corrections $Y-X$\\point strictly into $K$};
\end{tikzpicture}
\caption{Displacements in \eqref{eq:correct}, schematically.
The dotted rays from $X$ enclose the dashed unit circle.}
\label{fig:sector}
\end{figure}

\subsection{A rank obstruction to equality with a hyperplane}
For a cone containing a hyperplane one must still find a vector
off that hyperplane. We vary durations in finite concatenations.
This rank calculation uses analyticity and differs from the
fixed-time derivative argument of Section~\ref{sec:rank}.

\begin{lemma}\label{lem:rank}
Under $\Nul$ the cone $K$ cannot be a linear hyperplane.
\end{lemma}
\begin{proof}
A word is a concatenation of flows of $F_0$ and $F_0+F_1$
from zero. The endpoint is analytic in its durations on
$\sum |t_i|<\delta$ for a common small $\delta>0$.
The bound on the sum keeps every partial flow in the chart.
Let $r_*$ be the largest differential rank attained using
positive durations there, over all words. The same rank bound
holds for signed durations by analytic continuation of minors.

Suppose $r_*<n$. A word attaining the rank can be shortened
to total length less than $\delta/3$ by a common dilation
preserving a nonzero minor, by analyticity on the dilation line.
For rank zero the same argument uses an arbitrary short word.
Vary its durations near these values, then append the fixed
inverse word in reverse order with negative durations.
The image locally is a smooth patch of dimension $r_*$ through
zero by the constant rank theorem. Appending either flow for a
further signed duration near zero cannot increase rank. Hence
both fields are tangent along the patch. Their difference is
tangent as well. In coordinates flattening the patch, Gronwall's
inequality with coefficient $C(1+|u|)$ keeps any trajectory from
zero in the patch while it remains in the chart. This contradicts
$\Nul$ for small times. We have proved $r_*=n$.

If $K=H$ were a hyperplane, the relative interior argument would
give $\Arc=H$. For a basis of $H$ use both signs in \eqref{eq:add}
at a common order $k$, with coefficients initially one. Prepend
the full-rank word with durations $\tau^{k+1}c_j$, where $c_j$
are the positive durations found above. Allow the $n$ parameters
of a full minor to vary. The prefix endpoint is $O(\tau^{k+1})$.
Analyticity on the dilation line again gives rank $n$ at the
original coefficients for all small $\tau>0$.

Divide the final endpoint by $\tau^k$ and set its projection onto
$H$ equal to zero. As in Lemma~\ref{lem:sector}, solve analytically
for the $n-1$ positive-direction coefficients. For each fixed
prefix parameter near the original one the remaining normal germ
vanishes identically. Otherwise its leading term belongs to
$\Arc$ by Lemma~\ref{lem:trunc}, an impossibility. Expansion in
$\tau$ and joint analyticity give vanishing on a product
neighborhood. Yet the partial derivative in the prefix parameters
has rank $n$ at the original values, since the subsequent flow
has invertible derivative. The derivative contributed by varying
the $n-1$ correction parameters has rank at most $n-1$. This
contradiction proves the lemma.
\end{proof}

\subsection{Finite size and finite jets}\label{sec:cells}
A uniform bound on polynomial size lets us pass from individually
chosen controls to a single analytic family. We record the
analytic geometry used here and in the comparison arguments.

We call sets and functions \emph{definable} if they are globally
subanalytic. We work over the real field with real parameters
and restricted analytic functions, analytic on neighborhoods of
closed boxes and set to zero outside them. We restrict local
analytic data to such boxes.

We use two results of van den Dries and Miller
\cite[Facts~3.1(1),(4), p.~1380]{DriM} for this structure with
powers from the field $\mathbb Q$. Adjoining these powers on the
positive half-line leaves the structure unchanged since their
graphs are semialgebraic.
\begin{itemize}
\item The structure is o-minimal and admits analytic cell
decomposition. Definable subsets of the line are finite unions of
intervals and points. In any fixed coordinate order, finitely many
definable sets and functions admit a common finite decomposition
into cells. The sets are unions of cells and the functions are
analytic on the cells in their domains. Over a base cell the next
coordinate ranges over a graph or an open strip between graphs,
allowing infinite endpoints.
\item A nonzero one-variable definable germ at $0+$ has the form
$x^\alpha U(x^{\beta_1},\ldots,x^{\beta_l})$, with
$\alpha\in\mathbb Q$, $\beta_i\in\mathbb Q_{>0}$ and $U$ analytic
at zero with $U(0)\ne0$.
\end{itemize}
For definable choice on nonempty fibers, decompose with the
parameters first and choose successively a graph value or a
point of a strip. Use the midpoint for finite ends, a point one
unit from the finite end for a half-line, and zero for the line.
A fixed ordering resolves choices among finitely many cells.
A one-variable definable function is eventually monotone at $0+$,
since on an interval next to zero its derivative is definable by limits
and has constant sign after restriction.

Clearing denominators in the germ formula gives a convergent
Laurent series in $x^{1/N}$ for a positive integer $N$. We call
these Puiseux germs. A bounded germ has no negative powers, and
a positive germ is comparable to a rational power of $x$.
Conversely a convergent Puiseux germ is definable by restricting
the analytic factor to a small box.
The next criterion concerns $\Arc$ itself, before closure.

\begin{proposition}\label{prop:words}
In any dimension a unit vector $v$ belongs to $\Arc$ if and only
if there are reversed motions from rest with the following properties.
Their controls have polynomial parametrizations of uniformly
bounded size, their durations and costs tend to zero, and their
endpoints $w$ are nonzero with $w/|w|\to v$.

Consequently $K=\R^n$ if and only if $\Nul$ holds with a uniform
size bound over all horizons and data. Fullness is certified
by one of a countable list of finite systems of polynomial
conditions on jets, allowing quantifiers over the reals.
\end{proposition}
\begin{proof}
A variation gives the required sequence. Conversely take a
subsequence with a fixed number of pieces, padding coefficient
vectors with zeros up to the common degree bound. Write $a$
for the vector of all coefficients. It tends to zero by
equivalence of norms in fixed degree, since each $\int_0^1 A\ud s$
and $\int_0^1 |B|\ud s$ tends to zero. The endpoint $E(a)$
is analytic near zero by \eqref{eq:arc}, also for signed clock
coefficients in the parametrized equation.

Restrict $E$ to a small closed coefficient box about zero.
Clock positivity on each interior is a real quantified polynomial
condition. Thus the pairs $(a,d)$ with positive interior clocks,
$E(a)\ne0$ and $d=E(a)/|E(a)|$ form a definable set. Its closure
contains $(0,v)$. The definable set of distances to $(0,v)$
accumulates at zero and hence contains an interval $(0,\epsilon)$.
Choose a pair definably at each such distance. The coefficients
are bounded and tend to zero, so for distance $\tau^N$ with a
common denominator $N$ they extend analytically through zero.
Since $d\to v$, the first nonzero endpoint term points along $v$. By
Lemma~\ref{lem:trunc} and constant rescaling we have $v\in\Arc$.

A uniform size bound in $\Nul$ therefore gives every direction
by reversal. Conversely for full $K$, Lemma~\ref{lem:sector}
gives a based choice of bounded size as in
Theorem~\ref{thm:polycone}\textup{(2)}. Shrinking the ball gives
the required integral cost.

Finally $K=\R^n$ is equivalent to membership of all signed
coordinate vectors in $\Arc$ by the simplex argument. Fix the
numbers of pieces, degrees in $s$ and orders $k$ for these
finitely many tests. By Lemma~\ref{lem:trunc} degrees $k+1$
in $\tau$ suffice. Clock positivity is a polynomial condition
with quantifiers over $\tau,s$ and a positive threshold.
Expanding \eqref{eq:arc} from rest through order $k$ requires
only the $(k-1)$-jets of the fields. Each coefficient of the
endpoint is polynomial in these jets and the coefficients of
the parametrization, by successive polynomial integration.
The conditions are vanishing below order $k$ and the prescribed
vector at order $k$, with the parametrization coefficients
existentially quantified.
\end{proof}

The certificate has no asserted bound on its order or size
in terms of dimension. For comparison, Sun
\cite[Theorem~1.1 and \S4.3]{Sun} obtains a computable
threshold for smooth endpoint variations with uniformly
bounded controls in polynomial systems $\dot x=u$, $\dot y=P(x)$.
Theorem~5.1 there distinguishes the minimum order for smooth
finite words of constant inputs. Here we vary the clock and use
only an integral budget.

In \eqref{eq:half}, fix a size bound in Definition~\ref{def:arc}
and $\eta>0$. No parametrization of that size can reach a nonzero
endpoint with $\ell w\le-\eta|w|$ when duration and cost are both
sufficiently small. Otherwise a subsequence of directions would converge
to a unit vector outside $K$, contrary to
Proposition~\ref{prop:words}. In particular this applies to
piecewise polynomial inputs with bounded numbers of pieces and
bounded degrees in physical time.

One can also allow arbitrary real analytic $A,B$ in
Definition~\ref{def:arc}. The resulting closed cone is convex
by \eqref{eq:add} and contains $K$. Thus under the assumptions
of Theorem~\ref{thm:polycone} it is full or coincides with the same
half-space. For the finitely many arcs in the inversion proof,
restrict each $B$ to a closed parameter box and $0\le s\le1$.
Decomposition by sign with $s$ last bounds the number of sign
intervals uniformly in the parameter.
The criterion of Proposition~\ref{prop:words} refers specifically
to the polynomial cone.

\subsection{An integral budget can require large amplitudes}
The difference between an integral budget and a fixed amplitude
cap already appears in a certificate for the full cone. Replace
the cubic term of \cite[(4.2)]{Marbach} by a fifth power and
adjoin an integral. Use in \eqref{eq:forward}
\begin{equation}\label{eq:fifth}
   \dot r=u,\qquad \dot h=r,\qquad \dot y=h,\qquad
   \dot z=h^2+r^5.
\end{equation}
Put $t=\tau^2s$ and $r=\pm\tau R(s)$ for $0\le s\le1$,
where $R(0)=0$. Thus $A=\tau^2$ and $B=\pm\tau R'$.
The successive base coordinates have orders at least
$1,3,5$ and $z$ has order at least seven.
The choices $R=s$, $R=s(1-s)$ and $R=(s^2(1-s)^2)'$
give both signs of the first three axes, respectively.
For $f=s^3(1-s)^3$ take $R=f''$. Then $r,h,y$ return
to zero and polynomial integration gives
\[
 z(\tau^2)=\pm\tau^7\int_0^1(f'')^5\ud s
               +\tau^8\int_0^1(f')^2\ud s
           =\mp\frac{216}{323323}\tau^7+\frac{\tau^8}{770}.
\]
Thus $K=\R^4$ and the based choices of
Theorem~\ref{thm:polycone}\textup{(2)} exist.

Now fix $L>0$ and impose $|u|\le L$. For any return
to $h=0$ we have
\[
  \int_0^T r^4\ud t=-3\int_0^T h r^2u\ud t,\qquad
  \int_0^T r^4\ud t\le9 L^2\int_0^T h^2\ud t
\]
by integration by parts and Cauchy--Schwarz. Since $|r|\le LT$,
we have $z(T)\ge (1-9L^3T)\int_0^T h^2\ud t$.
Thus every fixed amplitude bound excludes the negative $z$
ray at short times.

\section{Two signed directions and the remaining heights}\label{sec:reduction}

We prove Theorem~\ref{thm:polycone}(1). Assume $\Nul$ and
$n\le4$. Since $K$ is convex, a hyperplane and one point outside
it generate a whole closed half-space. Lemma~\ref{lem:rank}
supplies the point once we have the hyperplane. In dimension
three the same construction will fill the whole space.

\subsection{Rectification and the first odd order}
The input field cannot vanish at zero, since then no motion
could leave zero in \eqref{eq:forward}. Flow along $F_1$
from a transverse hyperplane. The analytic inverse function
theorem gives coordinates $(r,w)$, where $w$ now denotes the
$n-1$ transverse coordinates. The equations are
$\dot r=f(r,w)+u$, $\dot w=G(r,w)$, with $f(0,0)=0$ and $G(0,0)=0$.
For any absolutely continuous $r$ starting at zero we solve for
$w$ in the chart and take $u=\dot r-f(r,w)$. This costs at most
$\operatorname{Var}r+Ct$ in time $t$.
For computing $\Arc$ we may remove $f$ by
Section~\ref{sec:polynomial}, obtaining
\begin{equation}\label{eq:primitive}
                 \dot r=u,\qquad \dot w=G(r,w),\qquad G(0,0)=0 .
\end{equation}
For exclusions we use the fact that all competitors with the
original budget stay small, including those with arbitrarily
large spikes. In particular $\|r\|_\infty=O(T)$.
Analytic changes of state preserve the pointwise and based
properties with power bounds, since controls are unchanged,
small motions stay in the chart and initial norms are comparable.

The ramps $r=\pm\tau s$ in time $\tau$ give $w=O(\tau^2)$
and both signs of the $r$ direction. This suffices if $n=1$.
For $n\ge2$, invariance excludes $G(r,0)\equiv0$. With a linear
change let $G(r,0)=r^d e_1+O(r^{d+1})$, $d\ge1$.
Gronwall's inequality gives
$\sup|w|\le C\int_0^T |r|^d\ud t$. For even $d$ this implies
\[
 w_1(T)\ge(1-C\|r\|_\infty-CT)\int_0^T |r|^d\ud t ,
\]
contrary to $\Nul$. For odd $d$, take $r=\pm\tau s(1-s)$ in
time $\tau$. The leading term of $w(\tau)$ is
$\pm\tau^{d+1} e_1\int_0^1(s(1-s))^d\ud s$, giving the two signs
of the first transverse direction. This settles $n=2$.

Write $w=(x,W)$ with $W\in\R^\kappa$, $\kappa=n-2\in\{1,2\}$.
We call its components heights. Write $(g_d,F_d)$ for the
coefficient of $r^d$ in $G$. Subtract from $W$ the graph
$\phi(x)$ given by
\[
  \phi'=F_d(x,\phi)/g_d(x,\phi),\qquad \phi(0)=0 .
\]
This is analytic with $\phi'(0)=0$, since $(g_d,F_d)(0)=e_1$.
Thus in the new equations
\begin{equation}\label{eq:height-normal}
 \dot x=g(r,x,W),\qquad
 \dot W=F(r,x,W)=x^j P(r,x)+Q(r,x,W) W,
\end{equation}
the coefficient of $r^d$ in $F(r,x,0)$ vanishes identically.
Invariance excludes $F(r,x,0)\equiv0$. We have factored out
the largest common power $x^j$, $j\ge0$, and $Q$ is a matrix.
Consequently
\begin{equation}\label{eq:orders}
 \begin{split}
 g(r,x,W)&=r^d(1+O(r))+O(|x|+|W|),\\
 P(r,0)&=c r^q+O(r^{q+1}),\qquad c\ne0,\quad q\ge0,\quad q\ne d .
 \end{split}
\end{equation}
When $j=0$ we have $q>d$.

\subsection{A reference motion on a graph}
For a side $\sigma=\pm1$ use $x>0$ for distance and replace the
original $r,x$ by $\sigma r,\sigma x$. The velocity $g$ acquires the
factor $\sigma$ and its first term remains $r^d$. In the
height velocity the corresponding leading term follows from
\[
 (\sigma x)^j P(\sigma r,\sigma x)
   =\sigma^{j+q}c x^j r^q+O\big(x^j(|r|^{q+1}+x)\big).
\]
On this side prescribe a primitive on a reference motion of
duration $t_*$ from $x=0$ back to $x=0$. It need only satisfy
the $x$ equation on a $C^1$ graph $W=B(x)$, $B(0)=0$.
The discrepancy in the height velocities is
\begin{equation}\label{eq:residual-height}
 H=F(r,x,B(x))-B'(x)g(r,x,B(x)).
\end{equation}
Along the same primitive the true final value of $(x,W)$ is
\begin{equation}\label{eq:comparison}
          (0,\textstyle\int H\ud t)+O(t_*\textstyle\int |H|\ud t).
\end{equation}
Indeed the difference from the reference motion is driven by
$(0,H)$ and a uniformly Lipschitz difference in the state.
Its supremum is $O(\int|H|\ud t)$ by Gronwall's inequality.
Integrating once more proves \eqref{eq:comparison}.
When a piecewise absolutely continuous primitive has jumps,
insert linear ramps, also at the ends to give initial and
terminal primitive zero. The extra variation is the sum of the
jump sizes. Bounded transverse velocities and Gronwall's inequality
bound the change of endpoint by a constant times the total ramp
duration, independently of the steepness. We choose the durations
of sufficiently high order.

First use $B=0$ and travel out to $a$ and back with levels
$c_+a^\nu$ and $-c_-a^\nu$, respectively, where $c_\pm>0$
and $0<\nu<1/\max(d,q)$. The speed magnitudes are uniformly
$(c_\pm^d+o(1))a^{\nu d}$. Integration of the reciprocals gives
durations continuous in $a>0$, so the controls with ramps are
continuous in $L^1$ after padding. Integrating the height error
against these reciprocals gives
\begin{equation}\label{eq:signed}
 \int H\ud t=
 \frac{\sigma^{j+q} c}{j+1}\,
 a^{j+1+\nu(q-d)}
 \left(c_+^{q-d}+(-1)^q c_-^{q-d}+o(1)\right).
\end{equation}
The absolute integral has the order of the prefactor.
For membership in $\Arc$, take $\nu$ rational. With
$a=\tau^N$ clearing the denominators and $x=a s$ or
$x=a(1-s)$ the clock coefficient is $a/|g|$. The quotient
$g/a^{\nu d}$ is analytic and bounded away from zero. By
$\nu d<1$ and \eqref{eq:orders} its value at $\tau=0$ is constant
and its Taylor coefficients in $\tau$ are polynomial in $s$.
This remains true for its reciprocal. Ramps of duration $a^L$
for a sufficiently large integer $L$ are polynomial pieces.
Lemma~\ref{lem:trunc} therefore applies.

For odd $q$, fix $\sigma=1$. Exchanging unequal $c_\pm$ gives both signs in
\eqref{eq:signed} since $q\ne d$. For even $q$ and odd $j$ use
both sides. In either case $K$ contains a line of heights.
For even $q,j$ we get $c\in\Arc$ in the height space.

\subsection{The case of a cone containing no line of heights}
We first rule out $q<d$ when $q,j$ are even. Choose a linear
form $l$ with $lc>0$ and return to signed $x$. On both sides,
\[
 lF\ge c_0|x|^j |r|^q-C(|x|^{j+1}+|W|),\qquad
 |F|\le C\big(|x|^j |r|^q+|x|^{j+1}+|W|\big).
\]
For $q=0$ we use $|r|^0=1$.
With $D=\max |x|$ and $J=\int |x|^j |r|^q\ud t$ this gives
$\sup|W|\le C(J+T D^{j+1})$. By \eqref{eq:orders},
\[
 D^{j+1}\le (j+1)\int |x|^j|\dot x|\ud t
             \le C(J+T D^{j+1}+T\sup|W|).
\]
Hence $D^{j+1}\le C J$ and $lW(T)\ge(c_0-CT)J$ at small
times. This contradicts $\Nul$.

Thus it remains to consider even $j,q$ with $q>d$. Since $K$
contains the entire $(r,x)$-plane, it is the sum of that plane
and its intersection $K_W$ with the space of heights.
Suppose $K_W$ contains no line. The convex hull of its compact
set of unit vectors excludes zero, since a convex combination
equal to zero would give a line. Strict separation persists
under small perturbations. We can therefore use $\kappa$
independent strictly positive forms on $K_W\setminus\{0\}$ as
our new height coordinates. They give
\begin{equation}\label{eq:pointed}
 c_i>0,\qquad W\in K_W\setminus\{0\}\ \Longrightarrow\
 W_i>0\quad(1\le i\le \kappa).
\end{equation}
We will contradict either \eqref{eq:pointed} or $\Nul$.
When $\kappa=2$ an estimate for one height alone would leave
the error $O(t_*\int|H|\ud t)$ in \eqref{eq:comparison}
uncontrolled. This is why both height comparisons must be made
on the same motion.

\section{Choosing a common comparison graph}\label{sec:duality}

At each transverse position we minimize the average velocity of
one height under a balance condition. The multiplier for that
condition gives the desired graph slope. The difficulty is to
evaluate these slopes at the unknown heights of the graph. We
first control their dependence on those heights and then solve
the resulting system at $x=0$.

\subsection{Supporting planes for the mean velocities}
Fix one side and set $W=x^{j+1}b$ for $x>0$, $|b|\le1$ in
the maximum norm. In this section $g$ is the oriented velocity
at $(r,x,x^{j+1}b)$ and $p$ denotes the normalized velocity
of one height, $p(r,x,b)=x^{-j} F_i(r,x,x^{j+1}b)$.
By \eqref{eq:height-normal} and \eqref{eq:pointed},
\begin{equation}\label{eq:data}
 \begin{split}
  g&=r^d(1+O(r))+O(x),\qquad
  p=c_i r^q(1+O(r))+O(x),\\
  \partial_b g&=O(x),\qquad \partial_b p=O(x).
 \end{split}
\end{equation}
The $O(x)$ terms are divisible by $x$ analytically, also
after differentiating in $r$. Restrict $|r|\le r_0$ for a
fixed small $r_0$. Taking $0\le x\le x_0$ with $x_0$ small,
we have restricted analytic data on the full $(r,x,b)$ box.

Choose $s$ as a lower bound on the mean absolute speed. With
brackets denoting convex combinations over $r$ at fixed $(x,b)$,
put
\begin{equation}\label{eq:primal}
 D(s)=\min\{\langle p\rangle:\ \langle g\rangle=0,\quad
                           \langle |g|\rangle\ge s\}.
\end{equation}
In $\R^3$ at most four points suffice for a convex combination
of $(g,|g|,p)$, by eliminating affine dependences. The hull is
compact. For $0\le s\le s_0$ with $s_0>0$ small, mixtures at
$\pm r_0$ give zero mean velocity with strict slack in speed.
The minimum exists and is definable by the real quantifiers in
the constraints and in minimality. Mixing gives convexity in $s$,
and $D$ is nondecreasing.

Add $\{0\}\times(-\infty,0]\times[0,\infty)$ to the hull.
The projection of the sum onto the first two coordinates contains
$(0,s)$ in its interior, by the two endpoint velocities and
strict slack. We can therefore normalize the third coefficient
of a supporting plane at $(0,s,D(s))$ to one. This gives
\begin{equation}\label{eq:dual}
 p-vg\ \ge\ D(s)+\lambda(|g|-s)\quad (|r|\le r_0),\qquad
                            \lambda\ge0 .
\end{equation}
Conversely averaging verifies any such lower bound. Each point
of a minimizing mixture is \emph{active}, meaning equality in
\eqref{eq:dual}, and $\lambda(\langle|g|\rangle-s)=0$. Also
$\lambda$ is a subgradient of $D$ in $s$.

Since $D\ge-Cx$, tests at $\pm r_0$ give
$\pm v+\lambda/2\le C$ after division by the respective speeds.
Thus $D$ is the maximum, over a fixed compact box in $(v,\lambda)$
with $\lambda\ge0$, of
\[
                 \min_{|r|\le r_0}\{p-vg-\lambda(|g|-s)\}.
\]
It follows that $D$ is continuous in the data, uniformly Lipschitz
in $s$, and at fixed $x$ satisfies
\begin{equation}\label{eq:Dlip}
             |D(s,b)-D(s,\tilde b)|\le Cx|b-\tilde b|.
\end{equation}
We display the $b$ argument when comparing different data.
In particular the pairs $(v,\lambda)$ satisfying \eqref{eq:dual}
form a definable family by quantification over $|r|\le r_0$.
By \eqref{eq:data}, $\langle p\rangle\le0$ implies
$\langle |r|^q\rangle\le Cx$ and then
$\langle |g|\rangle\le C(x^{d/q}+x)$. Consequently
$D(s_0)>0$ for small $x$.

We next show how the fast levels in each minimizing mixture
determine both slopes. Choose a large constant $K_0$ and use
\begin{equation}\label{eq:srange}
                         K_0 x\le s\le s_0 .
\end{equation}
The constants in the next two lemmas are independent of
$K_0$ once it exceeds a fixed threshold.

\begin{lemma}\label{lem:support}
In \eqref{eq:srange} the slopes $v,\lambda$ are unique,
continuous and definable. They tend to zero when $x+s\to0$,
uniformly in $b$. Every active level $r$ belongs to $(-r_0,r_0)$
and tends to zero by a positive power of $x+s$, after reducing
$s_0$ and the range of $x$ if necessary.
For $S\ge s$ in \eqref{eq:srange},
\begin{equation}\label{eq:slopemon}
                |v(S)-v(s)|\le \lambda(S)-\lambda(s).
\end{equation}
\end{lemma}
\begin{proof}
For $R=(x+s)^\nu$, $0<\nu<1/q$, the speeds at $\pm R$
have magnitudes comparable to $R^d\gg x+s$ as $x+s\to0$.
A balanced mixture gives $D(s)\le C R^q$.
Testing \eqref{eq:dual} there and using $D(s)\ge-Cx$ gives
$|v|+\lambda\le C R^{q-d}$. At equality in \eqref{eq:dual}
the bound $p\ge c' |r|^q-Cx$ now gives the stated power bound.

Each sign of the velocity contributes at least $s/2$ to the
mean absolute speed. Thus a minimizing mixture contains an
active point with $u=|g|\ge s/2$ of each sign. Here and in the
speed estimates below $u$ denotes speed and $r$ denotes the level
of the primitive. Whenever
$u\ge K_0 x/10$, \eqref{eq:data} gives
\begin{equation}\label{eq:fast}
 \sgn g=\sgn r,\qquad |r|\asymp u^{1/d},\qquad
                     g_r\asymp |r|^{d-1}.
\end{equation}
At these interior active points stationarity gives
$p_r/g_r=v+(\sgn g)\lambda$. The same two points are active
for every supporting plane. This gives uniqueness, hence
continuity by compactness and \eqref{eq:dual}. The slopes are
definable by their characterizing conditions.

For $S\ge s$ put $\Delta\lambda=\lambda(S)-\lambda(s)\ge0$.
At each support point for $S$ compare equality there with
\eqref{eq:dual} at $s$. Since $D(S)-D(s)\le(S-s)\lambda(S)$,
\[
          (v(S)-v(s))g\ge\Delta\lambda(s-|g|).
\]
Dividing by $|g|$ for the two signs gives \eqref{eq:slopemon}.
\end{proof}

\subsection{Changing the height data at fixed speed}
Active velocities of opposite signs may have almost equal
magnitudes. To compare two sets of height data we compare
extrema of the speed on each sign. The scalar comparison in
Appendix~\ref{sec:lowdim} uses a related estimate.
No separation between the two magnitudes is needed.

\begin{lemma}\label{lem:lip}
At fixed $x,s$ in \eqref{eq:srange},
\begin{equation}\label{eq:lip}
 |v(s,b)-v(s,\tilde b)|+|\lambda(s,b)-\lambda(s,\tilde b)|
                       \le C x |b-\tilde b|/s .
\end{equation}
\end{lemma}
\begin{proof}
Write $\delta=x|b-\tilde b|$ and interchange the two data
if necessary so that $\Delta\lambda=\lambda-\tilde\lambda\ge0$.
We show that a large difference would put the speeds of one
minimizing mixture strictly above those of the other, sign by
sign. The constraints on the weights will then be incompatible.

\par\noindent\textbf{Step 1. A lower bound at every active level.}
At an active point for $b$ of sign $\epsilon=\sgn g$ and speed
$u=|g|$, compare with \eqref{eq:dual} for $\tilde b$.
By \eqref{eq:data} and \eqref{eq:Dlip},
\begin{equation}\label{eq:activechange}
 t_\epsilon u\ge s\Delta\lambda-C\delta,\qquad
          t_\epsilon=\Delta\lambda+\epsilon(v-\tilde v).
\end{equation}
At zero speed the left side is taken to be zero. The two
fast signs first give $|v-\tilde v|\le\Delta\lambda+C'\delta/s$.
If $s\Delta\lambda\le C_1\delta$ for a large fixed $C_1$
we are done. Otherwise every active point has
\begin{equation}\label{eq:highchange}
      t_\epsilon u\ge s\Delta\lambda/2,\qquad
      t_\epsilon\le 5\Delta\lambda,\qquad u\ge s/10 .
\end{equation}

\par\noindent\textbf{Step 2. Comparing speeds of the same sign.}
Fix minimizing mixtures for the two data. For each sign
$\epsilon$ let $U_\epsilon\ge s/2$ be the largest speed of
that sign in the mixture for $\tilde b$. We claim that every
speed of this sign in the mixture for $b$ exceeds $U_\epsilon$.
Suppose $u\le U_\epsilon=U$. For $u\le y\le U$ and all intermediate
data $\beta$ on the segment from $b$ to $\tilde b$, there is a
unique inverse $r_\epsilon(y,\beta)$ with $g=\epsilon y$.
Indeed \eqref{eq:fast} applies throughout the range, and the
speeds are small compared to those at the interval endpoints
by Lemma~\ref{lem:support}. Write
$C_\epsilon(y,\beta)=p(r_\epsilon(y,\beta),x,\beta)$.
We have
\begin{equation}\label{eq:inverseest}
 |(C_\epsilon)_y(y,b)-(C_\epsilon)_y(y,\tilde b)|
                                      \le C\delta/y .
\end{equation}
To see this, $(C_\epsilon)_y=\epsilon p_r/g_r$.
Since $x=O(|r|^d)$, $p_r=O(|r|^d)$ by $q>d$.
The derivative of $p_r/g_r$ at fixed $r$ in $\beta$ is
$O(x |r|^{1-d})$ and its derivative in $r$ is $O(1/|r|)$,
using \eqref{eq:data} and \eqref{eq:fast}.
Also $\partial_\beta r_\epsilon=O(x |r|^{1-d})$.
The chain rule gives \eqref{eq:inverseest}.

The speed $u$ minimizes $C_\epsilon(y,b)-(\lambda+\epsilon v)y$
on this interval, and $U$ minimizes the corresponding tilded
expression. Adding the two minimizing inequalities for $u<U$ gives
\[
 t_\epsilon(U-u)\le
 \int_u^U\big((C_\epsilon)_y(y,b)-(C_\epsilon)_y(y,\tilde b)\big)\ud y
 \le C\delta (U-u)/u .
\]
For $u=U$ both derivatives at the active levels give the
same bound $t_\epsilon u\le C\delta$ directly.
This contradicts \eqref{eq:highchange} for large $C_1$,
proving the claim.

\par\noindent\textbf{Step 3. The total mass.}
The tilded mixture has mean speed at least $s$, so
\[
                 1\ge \frac{s}{2}
                      \left(\frac1{U_+}+\frac1{U_-}\right).
\]
Indeed the total weight of either sign is at least $s/(2U_\epsilon)$.
Since $\lambda>0$, the mixture for $b$ has mean speed exactly
$s$. All its speeds exceed the respective $U_\epsilon$,
and none is zero. Its total weight is strictly less than the
right-hand side, a contradiction.
\end{proof}

\subsection{Selecting the speed and integrating the slopes}
To use the estimates for every height at once, we need both a
one-sided bound valid at every level and equality on the active
levels that will be traversed. For each height we take the
least admissible speed at which $J$ is nonnegative, where
\begin{equation}\label{eq:choice}
 J(s)=D(s)+s\lambda(s),\qquad
 s_*=\min\{s\in[K_0 x,s_0]:J(s)\ge0\}.
\end{equation}
This minimum exists since $J$ is continuous, nondecreasing and
$J(s_0)>0$. When $s_*>K_0x$ we have $J(s_*)=0$ and
$\lambda(s_*)>0$. Otherwise $\lambda$ would be zero up to
$s_*$ and $D$ constant there, contrary to minimality.
Also $s_*\to0$ uniformly as $x\downarrow0$ by the bound on
speeds with $D\le0$.

We need no continuity assumption on $s_*$. The selected slopes
are uniformly Lipschitz in $b$ with constant $C/K_0$. Indeed, if the two
selected speeds are $s$ at $b$ and $S>s$ at $\tilde b$, then
$J(S,\tilde b)=0$ and
\[
 S(\lambda(S,b)-\lambda(s,b))
 \le J(S,b)-J(s,b)\le Cx|b-\tilde b|
\]
by \eqref{eq:Dlip} and \eqref{eq:lip}. Apply \eqref{eq:slopemon}
and then \eqref{eq:lip} at $S$. Equality of the selected speeds
requires only \eqref{eq:lip}.

Let $V(x,b)$ be the vector of the $\kappa$ selected slopes $v_i$.
The minimum in \eqref{eq:choice} is definable by real quantifiers,
and the slopes there are unique by Lemma~\ref{lem:support}.
Thus $V$ is definable throughout $0<x<x_0$, $|b|\le1$ for small
$x_0$. By the same lemma and uniform decay of $s_*$, $V\to0$
uniformly, so $V$ is bounded. Its Lipschitz constant in $b$ in
the maximum norm is at most $C/K_0$.

The graph $B=x^{j+1}b$ must have derivative $x^j V$. We prove
the following regularity result in Appendix~\ref{sec:singular}.
It will let us return to polynomial variations.

\begin{theorem}\label{thm:ode}
Let $\kappa=1$ or $2$, $a\ge1$, and use the maximum norm on $\R^\kappa$.
Suppose $V(x,b)\in\R^\kappa$ is bounded and definable for
$0<x<x_0$, $|b|\le1$, with $V(x,b)\to0$ uniformly as
$x\downarrow0$. Suppose $V$ is Lipschitz in $b$ with constant
$L<a$ independent of $x$. Then
\begin{equation}\label{eq:briot}
                 xb'(x)+a b(x)=V(x,b(x))
\end{equation}
has a unique small bounded solution germ, and this germ is a
vector of convergent Puiseux series tending to zero.
Here a solution is locally absolutely continuous and satisfies
the equation almost everywhere. It satisfies it everywhere
after possibly shortening the interval.
\end{theorem}

Here $\kappa=1$ or $2$. Fix $K_0$ so large that $C/K_0<j+1$.
Theorem~\ref{thm:ode} with $a=j+1$ gives $b(x)\to0$ and a graph
$B(x)=x^{j+1}b(x)$ with $B'=x^j V(x,b(x))$ and a $C^1$ extension
through zero with $B'(0)=0$. The solution $b$ is now definable
by its convergent series. Hence the selected speeds $s_i$ and
weights $l_i=x^j\lambda_i(s_i)$ on this graph are one-variable
definable functions, so they too are Puiseux germs by
Section~\ref{sec:cells}. We have $l_i\to0$ by
Lemma~\ref{lem:support}. For the discrepancy
\eqref{eq:residual-height} we have on this common graph
\begin{equation}\label{eq:graph}
 H_i\ge l_i(|g|-2s_i),\qquad
 H_i=l_i(|g|-2s_i)\quad
 \text{at active levels if }s_i>K_0x .
\end{equation}
Indeed $D(s)-s\lambda(s)=J(s)-2s\lambda(s)$ in \eqref{eq:dual}.
At the selected speed $J\ge0$, with equality whenever the
crossing is above $K_0x$.

\section{A height inequality or a new direction}\label{sec:comparison}

The comparison will depend on the ratio of the selected speed
to the distance from zero. Puiseux expansion gives precisely two
possibilities for each height on each side. If $s_i=O(x)$, the
term $2s_i l_i$ in \eqref{eq:graph} can be controlled by the
integral of $l_i|\dot x|$ on short trajectories. If $s_i/x\to
\infty$, the time needed to traverse a short interval at this
speed tends to zero. We will use active levels to construct a
variation in that case.

\subsection{Bounded ratios on both sides}
Suppose all $s_i$ are $O(x)$ on both sides. Join the graphs
across zero, now using signed $x$. They have a common derivative
zero there. Use $l_i(x)$ for the corresponding weights and put
$l_i(0)=0$. For an actual motion of \eqref{eq:height-normal}
from rest let $Z=W-B(x)$. By \eqref{eq:graph},
\begin{equation}\label{eq:actual}
 \dot Z_i\ge l_i(x)|\dot x|-C\big(|x|l_i(x)+|Z|\big).
\end{equation}
Indeed evaluating both velocities at $W$ instead of $B(x)$
costs $O(|Z|)$ since the derivatives of the original fields
and the graph slopes are bounded. At $x=0$ the inequality
holds by $F_i(r,0,0)\ge0$ and $B'(0)=0$.

To track possible cancellation, write
$\dot Z_i=D_i-C(|x|l_i(x)+|Z|)$ with $D_i\ge l_i(x)|\dot x|$,
and set $J=\sum_i\int_0^T D_i\ud t$. On either side, integrating
to an extreme value of $x$ bounds the integral of $l_i$ over
that range by $J$. A nonzero weight is comparable to a positive
power of the distance. Hence $\max_{[0,T]}|x|l_i(x)\le C J$,
including the case of a zero weight. Gronwall's inequality
applied to the equation for $\dot Z_i$ bounds $Z$ uniformly.
Inserting this bound in the integral of \eqref{eq:actual},
with $D_i$ in place of $l_i(x)|\dot x|$, gives
\[
       \sup |Z|\le C J,\qquad \sum_i Z_i(T)\ge (1-CT)J .
\]
At $x(T)=0$ this excludes all $W_i<0$ simultaneously. Every
competitor with the original integral budget stays in the
chart for short times, contradicting $\Nul$.

\subsection{An excursion at large relative speed}\label{sec:excursion}
Fix a side with some $s_i/x\to\infty$ and use $x>0$ for distance
again. Among just those indices choose $i$ maximizing $s_i l_i$
for all small $x$, possible by Puiseux expansion. Set $s=s_i$,
$l=l_i$. We have $l>0$ by \eqref{eq:choice}. Along the graph
the minimizing mixtures in \eqref{eq:primal} with at most four
atoms form a definable family with nonempty fibers. By
Section~\ref{sec:cells} we can choose the levels and weights
definably as functions of $x$. They are Puiseux germs. After
discarding zero weights and merging coincident levels the number
of atoms and the velocity signs are constant for small $x$.
All these levels $r(x)$ tend to zero by Lemma~\ref{lem:support}.
On these branches, with $u$ denoting speed,
\begin{equation}\label{eq:active}
                     H_i=l(u-2s),\qquad u=|g|.
\end{equation}
Since $s(x)\sim c_0x^\gamma$ with $0<\gamma<1$, we can travel
from zero to $a$ or back on a branch with $u\ge c s$ in time
$O(a/s(a))$ by integration of $1/u$. We need an excursion
out to $a$ and back on the graph such that
\begin{equation}\label{eq:negative}
           t_*\lesssim a/s(a),\qquad
           \int H_i\ud t\le-c a l(a).
\end{equation}

\par\noindent\textbf{Case 1. All support speeds are at least $c s$.}
On each passage choose the smallest speed $u_\pm$ of the
appropriate sign. The mean absolute speed is exactly $s$ by
$\lambda_i>0$. Each sign thus has total weight at most
$s/(2u_\pm)$, whence $1/u_++1/u_-\ge2/s$. The sum of the
residuals per unit distance satisfies
\[
              l\big(2-2s(1/u_++1/u_-)\big)\le-2l .
\]
Now $\int_0^a l(x)\ud x\asymp a l(a)$ gives \eqref{eq:negative}.

\par\noindent\textbf{Case 2. A support speed $u_0$ is $o(s)$.}
Use a branch of speed at least $s/2$ in each direction and
insert one slow interval of duration $16a/s(a)$ at the outer
end. For zero speed wait at $a$ on the stationary branch. For
$u_0>0$ use that branch between $a_0$ and $a$ on the outward
journey if $g>0$ and on the inward journey otherwise, where
\begin{equation}\label{eq:slowtime}
                \int_{a_0}^a \frac{\ud x}{u_0(x)}
                       =16a/s(a).
\end{equation}
The integral from $(1-\delta)a$ to $a$ exceeds the required time
for each fixed $0<\delta<1$ and small $a$. Thus $a_0$ exists
and $a_0/a\to1$. On the slow portion $ls\sim l(a)s(a)$
uniformly. Its contribution by \eqref{eq:active} is at most
$-8a l(a)$. Each fast portion contributes at most $a l(a)$,
since $H_i/u\le l$ and $l$ is eventually increasing. This proves
\eqref{eq:negative}. Puiseux expansion exhausts the cases.

\subsection{The other height and the endpoint error}
A large error in another component might obscure the sign in
\eqref{eq:negative}. The choice of $i$ controls every component
with $s_k/x\to\infty$, since by \eqref{eq:graph}
\[
 \int (H_k)^-\ud t\le 2t_*\max_{0\le x\le a}l(x)s(x)
                                  \lesssim a l(a),
 \qquad v^-=\max(0,-v).
\]
For a component with $s_k=O(x)$, \eqref{eq:graph} gives
\[
 \int (H_k)^-\ud t\le C t_* a l_k(a),\qquad
 \int H_k\ud t\ge 2\int_0^a l_k(x)\ud x-Ct_* a l_k(a).
\]
If this weight is nonzero, the lower bound is at least
$c a l_k(a)$ since $t_*\to0$. If it vanishes, $H_k\ge0$.
Using $|H_k|=H_k+2(H_k)^-$ and \eqref{eq:negative}, we obtain
\begin{equation}\label{eq:total}
         \int |H|\ud t\le C\left|\int H\ud t\right|,
         \qquad \left|\int H\ud t\right|\ge c a l(a).
\end{equation}
Thus the full error in \eqref{eq:comparison} is of smaller order
than the norm of the integrated discrepancy. This is the step
that uses the same graph in all the optimization problems.

\subsection{Polynomial approximation of the excursion}
It remains to obtain a leading vector in $\Arc$. We check the
Taylor coefficients required in Lemma~\ref{lem:trunc} before
truncating, first on a fast passage, then on the slow interval
and the ramps.

All full fast branches have $r(x)$ Puiseux with positive order
when nonzero, and $u(x)$ has order $\gamma'<1$.
After a common substitution $a=\tau^N$, parametrize a passage
from zero to $a$ by $x=a\xi^N$ for $0\le\xi\le1$.
The clock coefficient $x_\xi/u(x)$ is analytic, with leading
factor $N\tau^{N(1-\gamma')}\xi^{N(1-\gamma')-1}$
up to a nonzero constant. The increment $r_\xi$ is analytic
as well. Both vanish at $\tau=0$. Here $N$ clears all
denominators and can be enlarged. Reflection describes the
inward passage with positive clock coefficient. Every Taylor
coefficient in $\tau$ is polynomial in $\xi$, since the
Puiseux powers of $x$ become powers of $\tau\xi$.

For \eqref{eq:slowtime}, let $v(a)=u_0(a)/s(a)\to0$.
With $a_0=a(1-v(a)D)$ that equation becomes
\[
         \int_0^D\frac{u_0(a)}{u_0(a(1-v(a)y))}\ud y=16 .
\]
The quotient extends analytically after ramification, with
value one at zero uniformly near $0\le y\le17$.
At $(\tau,D)=(0,16)$ the derivative of the integral with
respect to $D$ is one. Hence $D$ is analytic near $\tau=0$
with $D(0)=16$.
A truncated fast branch now uses $a_0$ instead of $a$ in
the same parametrization, since $a_0/a$ is an analytic unit.
On the slow branch use $x=a(1-v(a)D\xi)$ or its reflection.
The positive clock coefficient is $(D a/s(a))\,u_0(a)/u_0(x)$,
corresponding to $y=D\xi$ or $D(1-\xi)$ in the integral.
It is analytic and vanishes at zero. The primitive and its
derivative in $\xi$ also extend analytically, with
zero limiting values. On the truncated fast branch the extra
factor $a_0/a$ depends only on $\tau$. On the slow branch
each power of $1-v(a)D\xi$ has polynomial Taylor coefficients
in $\xi$ at successive orders in $\tau$, by the binomial
series and $v(0)=0$. Inverting an analytic unit with constant
nonzero limit preserves this property. The stationary insertion has constant
clock coefficient $16a/s(a)$ and constant primitive.
Finally, all jump sizes are analytic in $\tau$ and vanish at
zero. Use linear ramps of duration $a^L=o(a l(a))$ with
$L$ a sufficiently large integer.

By \eqref{eq:comparison} and \eqref{eq:total} the true
endpoint is
\[
       \left(0,0,\textstyle\int H\ud t\right)
                        +o\left(\left|\textstyle\int H\ud t\right|\right)
\]
in the coordinates $(r,x,W)$, with $r$ exactly zero.
It is a nonzero analytic germ. By Lemma~\ref{lem:trunc}
its leading vector belongs to $\Arc$. It lies in
the $W$-space and has $i$-th coordinate nonpositive by
\eqref{eq:negative}, even if other components dominate.
This contradicts \eqref{eq:pointed}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:polycone}\textup{(1)}]
In dimensions one and two Section~\ref{sec:reduction} gives
$K=\R^n$. In dimension three the line in $K_W$ gives
$K=\R^3$. In dimension four the line and the $(r,x)$-plane
give a hyperplane in $K$. Lemma~\ref{lem:rank} and convexity
give the asserted alternatives. A proper half-space through
zero has a unique inward unit normal.
\end{proof}

\section{The number of sign intervals in four dimensions}\label{sec:sign-lower}

What can happen on the opposite side of \eqref{eq:half}?
We give systems in which the choice exists, yet no fixed bound
on the number of weak sign intervals suffices. The lower bound
applies even if the control is allowed arbitrarily large integral
cost. The upper bound will use small amplitude.

Kawski \cite[Claims~1--2]{Kawski} gave a four-dimensional example
with bounded inputs in which the primitive must change sign
increasingly often to reach the negative fourth axis.
Boarotto \cite[Theorems~8.3 and 8.5]{Boarotto} counts constant
pieces for a two-input system and treats a quartic four-state
system with $|u|\le1$ in Theorem~10.9. Lu \cite[Theorem~1.2]{Switch}
counts changes of field or of a constant convex combination for
finite families of fields. A single interval counted in $m(u)$
allows a continuum of control values.

\subsection{The polynomial family and the sharp exponents}
Let $d\ge2$ and $1\le e\le d$ be integers. We assign weights
$\omega,q,b$ to the first three coordinates and define the
exponents of the height equation by
\begin{equation}\label{eq:weights-sign}
 \omega=2d-1,\qquad q=3d-1,\qquad b=4d-1,\qquad
 W=3\omega b,\qquad i=2b-4e,\qquad j=3e-1 .
\end{equation}
In \eqref{eq:forward} use the polynomial system
\begin{equation}\label{eq:example}
\begin{aligned}
 &\dot r=u,\qquad \dot h=r,\qquad \dot y=h,\qquad
 \dot z=Q(r,h,y)^2-h^{2i}y^{2j},\\
 &Q(r,h,y)=r^{3b}+rh^{4\omega}+y^{3\omega}.
\end{aligned}
\end{equation}
Thus the null system has the opposite drift. Write
$P=2W+d+e$. For example, $d=2$, $e=1$ gives
$\dot z=(r^{21}+rh^{12}+y^9)^2-h^{20}y^4$ and $P=129$.
Successive integration gives global solutions on every finite
interval for every integrable input.

\begin{main}\label{thm:osc}
For \eqref{eq:example}, $\Nul$ fails if $e=d$.
If $e<d$, then $K=\{z\ge0\}$ and $\Sel$ holds.
In the case $e<d$ the following assertions hold, with constants
independent of $T$ in \textup{(1)} and \textup{(2)}.
\begin{enumerate}
\item For all sufficiently small $T>0$, every control reaching
any $z<0$ from rest at time $T$
satisfies
\begin{equation}\label{eq:lower}
 |z|\le C T^{P/(d-e)},\qquad m(u)\ge c T^{-e/(d-e)} .
\end{equation}
No bound on $\|u\|_1$ is needed.
\item For all sufficiently small $T>0$, every point of the ball of radius $cT^{P/(d-e)}$ about
zero can be reached exactly at time $T$ with
\begin{equation}\label{eq:upper}
            \|u\|_\infty\le T,\qquad m(u)\le C T^{-e/(d-e)} .
\end{equation}
\item At each fixed $T>0$ there are based choices of null controls
with amplitude tending to zero at the origin. For every based choice
on the negative $z$ ray, even without the amplitude condition,
$m(u)$ tends to infinity as the nonzero data tend to zero.
\end{enumerate}
\end{main}

For $e<d$ the supremum of centered reachable radii has order
$T^{P/(d-e)}$, and the least sign count sufficient to cover
some neighborhood by separately chosen controls has order
$T^{-e/(d-e)}$. Both orders hold under either the integral
budget or the cap $|u|\le T$. Taking $e=m$, $d=m+n$ yields
the exponent $m/n$ for any positive integers $m,n$. Together
with Theorem~\ref{thm:polycone}(2), Theorem~\ref{thm:osc}(3) proves the assertion
in Section~\ref{sec:intro} about the first dimension of
unbounded sign counts.

\subsection{A planar orbit and its dilates}\label{sec:orbit}
Negative height in \eqref{eq:example} requires an integral
bound on the deviation from $Q=0$. To measure this deviation
on the trajectory, we introduce coordinates adapted to the
planar motion on $Q=0$. We need
the coordinates throughout a change of radius.

For each $(H,Y)\ne(0,0)$ write $\rho(H,Y)$ for the unique
root in $R$ of $Q(R,H,Y)=0$.
The power $3b$ is odd, and
$Q_R=3bR^{3b-1}+H^{4\omega}>0$ at the root away from the origin.
Thus $\rho$ is analytic there, even in $H$, odd in $Y$
and of sign opposite to $Y$.
The weight identities
\begin{equation}\label{eq:wident}
 q=\omega+d,\quad b=q+d,\quad
 \omega+4\omega q=3\omega b=W,\qquad iq+jb=W+e
\end{equation}
imply $\rho(\lambda^q H,\lambda^b Y)=\lambda^\omega\rho(H,Y)$
for $\lambda>0$.

Let $(h_0,y_0)$ solve
\begin{equation}\label{eq:orbit}
 h_0'=r_0:=\rho(h_0,y_0),\qquad y_0'=h_0,\qquad
                     (h_0(0),y_0(0))=(0,1).
\end{equation}
The following argument for periodicity uses only the symmetries,
sign and homogeneity of the root, so it also applies in
Section~\ref{sec:family}. Start at $(H,Y)=(1,0)$. While $H>0$,
$Y$ increases and $H$ decreases. Once $Y\ge c>0$, the root
for $0\le H\le1$ is bounded above by a negative constant.
This follows by compactness on bounded sets and by scaling
with $\lambda=Y^{1/b}$ for large $Y$. Hence $H=0$ is reached
transversely in finite time. Dilation multiplies travel time
by $\lambda^d$, so we may normalize this turn to $(0,1)$
and set its time to zero. Reflection in $H=0$ with time
reversal, reflection in $Y=0$ with time reversal, and
simultaneous negation give a periodic orbit of period $\Pi$.
The next turn from $(0,1)$ occurs at $(0,-1)$ at time $\Pi/2$.
Both turns $h_0=0$ are transverse and $|h_0|$ is maximal
exactly at the intervening crossings of $y_0=0$. In
\eqref{eq:example} the root equation also gives $|r_0|\le1$.

With the actual orbit time as phase, the coordinates are
\begin{equation}\label{eq:polar-sign}
                (H,Y)=(\lambda^q h_0(\theta),
                         \lambda^b y_0(\theta)),\qquad
                \lambda>0,\quad \theta\in\R/\Pi\Z.
\end{equation}
Indeed $J=q h_0^2-b y_0r_0>0$ is the determinant at
$\lambda=1$ for differentiation in $\log\lambda,\theta$.
In each quadrant the two absolute coordinates on the orbit
vary strictly in opposite directions, from one axis to the
other. A curve of positive dilations in that quadrant meets
the orbit exactly once, as is also seen by the ratio
$|H|^b/|Y|^q$. The axes are covered once per period.
This proves global invertibility with analytic local inverse.
The radius extends continuously by zero at the origin.

\subsection{An estimate at the actual maximum}
Consider a motion from rest with $z(T)<0$. The radius of $(h,y)$
must have a positive maximum $a$, since otherwise $h=y=0$
throughout and $r=0$. Scale by this maximum,
\begin{equation}\label{eq:scale-sign}
  t=a^d s,\qquad r=a^\omega R,\qquad h=a^q H,\qquad y=a^b Y .
\end{equation}
Now $\max\lambda=1$ for the pair $(H,Y)$ in \eqref{eq:polar-sign}.
In these variables $H_s=R$, $Y_s=H$, and
\begin{equation}\label{eq:height-sign}
 z(T)=a^{2W+d}\int_0^{T/a^d}
        \left(Q(R,H,Y)^2-a^{2e}H^{2i}Y^{2j}\right)\ud s .
\end{equation}
In particular $\int Q^2\ud s\le C a^{2e}T/a^d$.

The negative-height hypothesis does not provide a pointwise
bound on $R$. Use the last passage from $\lambda=1/2$ to the
maximum in the annulus $1/2\le\lambda\le1$. There, for every
real $R$,
\[
       |R-\rho(H,Y)|\le C |Q(R,H,Y)|.
\]
This follows from simplicity on the compact root graph,
absence of other roots and the monic leading term at infinity.
For the exact root the velocities are
$\lambda_s=0$, $\theta_s=\lambda^{-d}$ by \eqref{eq:wident}.
The inverse coordinate derivatives are bounded on the annulus.
Thus, with a real lift of the phase,
\begin{equation}\label{eq:annulus-sign}
        |\lambda_s|+|\theta_s-\lambda^{-d}|\le C |Q|.
\end{equation}
Integrating the radial inequality and using Cauchy--Schwarz gives
\begin{equation}\label{eq:tbound}
            1\lesssim\int_{\rm passage}|Q|\ud s
                \le (T/a^d)^{1/2}\left(\int Q^2\ud s\right)^{1/2}
                \lesssim T a^{e-d}.
\end{equation}
This already excludes negative height at small $T$ if $e=d$.
When $e<d$ it implies $a\le C T^{1/(d-e)}$, and
\eqref{eq:height-sign} gives $|z(T)|\le C T a^{2W+2e}$,
as required in \eqref{eq:lower}.

\subsection{A count that remains valid at a fixed horizon}
To detect divergence even at fixed $T$, we estimate the time
spent in the annulus in terms of $M=m(u)$. The lower count is
automatic for $M=\infty$. For finite $M$, $r$ has at most
$M+1$ sign intervals. In fact, successive samples of alternating
strict signs have differences of alternating signs. Each
difference requires $u$ to have that strict sign on a set of
positive measure in the corresponding interval. Thus there
are at most $M$ differences. Assign zeros to either adjacent
interval and apply the same argument to $h$, obtaining at most
$M+2$ sign intervals.

The total variation of $Y$ is therefore $O(M)$, since $Y_s=H$
and $Y$ is bounded. Using $i\ge1$ and boundedness of $H$ gives
\begin{equation}\label{eq:var-sign}
 \int H^{2i}Y^{2j}\ud s\lesssim \int |H|\ud s\lesssim M,\qquad
                   \int Q^2\ud s\lesssim a^{2e}M .
\end{equation}
During each sign interval of $H$ on the passage, the lifted
phase stays in a closed interval of length $\Pi/2$. This
follows from continuity of the lift, even with reversals.
Only the net displacement is needed. It is $O(M)$ on the
passage. If $L$ denotes the length in $s$, integration of
\eqref{eq:annulus-sign} and Cauchy--Schwarz give
\[
                   L\lesssim M+a^e\sqrt{LM}.
\]
For $a\le1$ this gives $L\lesssim M$. Applying \eqref{eq:var-sign}
on the passage in the first inequality of \eqref{eq:tbound}
now yields
\begin{equation}\label{eq:peakcount}
             m(u)\ge c a^{-e}\qquad (0<a\le1).
\end{equation}
For small $T$ this proves the second bound in \eqref{eq:lower}.
For any fixed $T$ a based choice on the negative $z$ ray has
inputs tending to zero in $L^1$, hence $r,h,y\to0$ uniformly
and $a\to0$. Thus its sign counts diverge. A polynomial
variation cannot have a negative leading height, since its
duration tends to zero and its counts stay bounded.

\section{Reaching the opposite side continuously}\label{sec:sign-upper}

We now attain the orders in Theorem~\ref{thm:osc}. We perturb
the acceleration in the direction of $H$ so that the radius
increases by order $a^e$ per period. An integer number of
periods would be difficult to vary continuously. Instead we
fix the final turn and solve backwards to determine the initial
phase. A separate short correction then reaches a whole ball.

\subsection{The initial phase at a prescribed inner radius}
Assume $1\le e<d$ and use \eqref{eq:scale-sign}, now with
$a>0$ free. In \eqref{eq:polar-sign} prescribe
\begin{equation}\label{eq:drive}
 \mu=\ep a^e/\lambda,\qquad
 R=\lambda^\omega(r_0+\mu h_0),\qquad a^e\le\lambda\le1,
\end{equation}
where $\ep>0$ is a small constant. Since $J>0$, solving
the two equations $H_s=R$, $Y_s=H$ gives
\begin{equation}\label{eq:growth}
 \begin{aligned}
 A(\theta)&=h_0^2/J,\qquad B(\theta)=-b y_0 h_0/J,\\
 \theta_s&=\lambda^{-d}(1+\mu B),\qquad
 \frac{\ud\lambda}{\ud\theta}
        =\ep a^e\,\frac{A}{1+\mu B}.
 \end{aligned}
\end{equation}
In fact the perturbation in the two normalized velocities
is $(\mu h_0,0)$, and the matrix with columns
$(q h_0,b y_0)$ and $(r_0,h_0)$ has determinant $J$.
We have $0<\mu\le\ep$, so $1/2\le1+\mu B\le3/2$
for all small $\ep$.

Solve backwards from $\lambda(0)=1$ to the first phase
$\theta_-<0$ with $\lambda(\theta_-)=a^e$. The integral of
$A$ over any period is positive, and its zeros are isolated.
The radius increases strictly in the phase. A complete period
adds between $c\ep a^e$ and $C\ep a^e$ with constants uniform
for small $\ep$. This proves existence and yields
\begin{equation}\label{eq:nperiod}
    |\theta_-|\asymp(\ep a^e)^{-1},\qquad
    \int_{\theta_-}^0 \frac{\lambda^d}{1+\mu B}\ud\theta
                                  \asymp(\ep a^e)^{-1}.
\end{equation}
Indeed the upper bound on the increment implies that at least
$c/(\ep a^e)$ complete periods lie above radius $1/2$, allowing
two incomplete periods. This gives the lower duration bound.
For each $a>0$ the equation extends slightly past the inner
end. Strict crossing and continuous dependence give continuity
of $\theta_-$ in $a$, even at a zero of $A$
(Figure~\ref{fig:growth}).

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\draw[guide,->] (-.45,0)--(9.2,0) node[right] {$\theta$};
\draw[guide,->] (8.42,-.12)--(8.42,3.35) node[above] {$\lambda$};
\foreach \x/\lab in {1.22/{-4\Pi},3.02/{-3\Pi},4.82/{-2\Pi},6.62/{-\Pi},8.42/0}{
\draw[guide] (\x,.06)--(\x,-.06) node[below] {$\lab$};}
\draw[guide,dashed] (-.14,1.5)--(8.42,1.5) node[right] {$1/2$};
\draw[guide,dotted,thick] (.52,.35)--(8.42,.35) node[right] {$a^e$};
\draw[guide,dashed] (.52,.35)--(.52,-.58) node[below] {$\theta_-$};
\draw[guide,dotted] (4.82,0)--(4.82,1.81) (6.62,0)--(6.62,2.4);
\draw[curve,line width=1.05pt,postaction={decorate},
 decoration={markings, mark=at position .24 with {\arrow{Latex}},
 mark=at position .73 with {\arrow{Latex}}}]
 (.52,.35) .. controls (.76,.45) and (.95,.6) .. (1.22,.6)
 \foreach \j in {0,...,7}{
 .. controls ({1.22+.9*\j+.39},{.6+.30*\j})
 and ({1.22+.9*\j+.51},{.6+.30*(\j+1)})
 .. ({1.22+.9*(\j+1)},{.6+.30*(\j+1)}) };
\fill[phase] (.52,.35) circle (1.8pt);
\fill[curve] (8.42,3) circle (1.8pt) node[right] {$1$};
\draw[phase,|<->|] (4.82,2.9)--(6.62,2.9) node[midway,above] {$\Pi$};
\draw[phase,densely dashed] (4.82,1.8)--(6.62,1.8);
\draw[phase,<->] (6.62,1.82)--(6.62,2.38);
\node[anchor=south west,align=left] at (.25,1.78)
 {one period adds\\between $c\ep a^e$ and $C\ep a^e$};
\end{tikzpicture}
\caption{Lifted phase and radius in \eqref{eq:growth}, schematically.
The inner phase varies while the outer turn stays fixed.}
\label{fig:growth}
\end{figure}

Homogeneity, $Q(r_0,h_0,y_0)=0$ and $W>1$ give the bound
\begin{equation}\label{eq:smallcost}
 |Q(R,H,Y)|\le C\lambda^W\mu\le C\ep a^e .
\end{equation}
On each full period above $1/2$, the integral of $H^{2i}Y^{2j}$
in $s$ has a uniform positive lower bound, since $h_0y_0\ne0$
on an open phase interval and $\ud s/\ud\theta$ is bounded
below there. By \eqref{eq:nperiod} the integral in
\eqref{eq:height-sign} is at most
$(C\ep^2-c)a^{2e}/(\ep a^e)$. Fixing $\ep$ sufficiently small
gives a negative physical height change of magnitude comparable
to $a^{2W+d+e}=a^P$.

\subsection{Amplitude and zeros of the control}
Differentiating the prescribed primitive in \eqref{eq:drive} gives
\begin{equation}\label{eq:speed-derivative}
 \lambda^{-\omega} R_\theta
   =r_0'+\mu h_0'
     +\frac{\mu A}{1+\mu B}\big(\omega r_0+(\omega-1)\mu h_0\big),
 \qquad \mu_\theta=-\frac{\mu^2 A}{1+\mu B}.
\end{equation}
It follows that $|\dot r|\le C a^{\omega-d}\lambda^{\omega-d}$
since $r=a^\omega R$ and $t=a^d s$.
To bound the number of sign intervals we need a uniform bound
on zeros of $R_\theta$ per period. The periodic analytic function
$r_0'$ is not identically zero. Cover one period by finitely many
intervals on each of which some derivative of $r_0'$ of order
at most $k$ is bounded away from zero, for a common $k$.
By \eqref{eq:speed-derivative} and successive differentiation of
the equation for $\mu$, the difference
$\lambda^{-\omega}R_\theta-r_0'$ and its derivatives through
order $k$ are $O(\ep)$ there. Choose $\ep$ small enough for the
lower bounds to persist. Repeated Rolle's theorem bounds the
number of zeros on each interval, even after truncation. This
gives $O(a^{-e})$ sign intervals by \eqref{eq:nperiod}.

\subsection{Joining the origin and reflecting at the turn}
At $\theta_-$ the coordinates $r,h,y$ are bounded after division
by the powers $\omega,q,b$ of $\delta=a^{1+e}$. On the joining
arc take $t=\delta^d s$, $0\le s\le1$. In scaled units prescribe
a polynomial $y$ of degree at most five, with $y,y',y''$ zero at
zero and equal to the prescribed $y,h,r$ at one. The six
conditions are independent since a nonzero polynomial of degree
at most five cannot have two triple roots. Its coefficients
are bounded and depend continuously on the data. The physical
control has at most three sign intervals and is bounded by
$C\delta^{\omega-d}$. The height change is $O(\delta^{2W+d})
=o(a^P)$ since $(1+e)(2W+d)-P=e(2W+d-1)>0$.

The outer turn has $h=0$. Reflect the entire motion in time
with $h$ negated and $r,y$ unchanged under reflection.
The base equations still hold and $r$ agrees at the join.
The height integrand is unchanged. Thus we reach $-D(a)e_z$
from rest, with
\begin{equation}\label{eq:excursion}
 D(a)\asymp a^P,\qquad
 \text{duration}\le C a^{d-e},\qquad
 \|u\|_\infty\le C a^{d-1},\qquad m(u)\le C a^{-e}.
\end{equation}
All of these motions depend continuously on $a>0$ in $L^1$.
For the oscillating portion this follows locally from continuous
dependence in \eqref{eq:growth}, continuity of $\theta_-$,
and inversion of the strictly increasing clock with continuous
positive derivative on the compact phase interval. The polynomial
arc and the reflection preserve continuity, as does translation
by a continuous duration. In particular $D$ is continuous.

\subsection{An exact positive correction}
The excursion has left all three base variables at zero.
We increase the height on a shorter interval of duration $\tau$,
simultaneously adjusting the base. Divide $r,h,y,z$ by powers
of $\tau$ with respective exponents
\begin{equation}\label{eq:terminalweights}
                      2,\quad 3,\quad 4,\quad k=24\omega+1 .
\end{equation}
With independent variable $s=t/\tau$ the scaled base equations
are again $h'=r$, $y'=h$, and the limiting height velocity is
$y^{6\omega}$. In fact
\[
       \frac2\omega>\frac3q>\frac4b,\qquad
       6i+8j>\frac8b(iq+jb)>24\omega .
\]
The unique term of least new weight in $Q$ is $y^{3\omega}$.
Thus the scaled equations extend polynomially to $\tau=0$.

The profile $y=s^3(1-s)^3$, $h=y'$, $r=y''$ on $[0,1]$ returns
the limiting base to zero and adds a height $H_+>0$. Add the
three quintic interpolants just constructed to vary the three
terminal base data, and vary the coefficient of $s^3(1-s)^3$
near one. In the coordinates of the terminal data the first
three rows of the derivative are $(I_3,0)$ and the last
entry of the fourth row is $6\omega H_+>0$.
The implicit function theorem gives a fixed terminal
neighborhood of zero from $-H_+e_z$ in these units for all
small $\tau$, continuously in $\tau$ and the scaled target.
The input in physical units is $\tau$ times a uniformly bounded
polynomial of degree at most three in $s$.

The two applications use different choices of the scale $a$.
For a ball with controlled sign count it depends only on the
horizon. For a based choice it has to tend to zero with the data.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:osc}]
For $e=d$, \eqref{eq:tbound} excludes $\Nul$. Assume $e<d$.

\smallskip\noindent\textbf{(1).}
Equations \eqref{eq:tbound}, \eqref{eq:height-sign} and
\eqref{eq:peakcount} give both inequalities.

\smallskip\noindent\textbf{(2).}
Take $\tau=(D(a)/H_+)^{1/k}$ so the correction starts
at exactly the required height. Its terminal neighborhood
contains a ball of radius $c a^P$ in the physical coordinates,
since $k$ is the largest weight. Also
\[
       P-k(d-e)=(24\omega+2)e-6\omega>0,
\]
so $\tau=o(a^{d-e})$. With $a=c_0 T^{1/(d-e)}$ for sufficiently
small $c_0>0$, \eqref{eq:excursion} and $d-1\ge d-e$
give duration and amplitude at most $T$, including the
correction. Initial waiting gives \eqref{eq:upper}. This
proves $\Nul$ by reversal and extension to larger horizons
using rest. By \eqref{eq:peakcount}, $K\subset\{z\ge0\}$.
Theorem~\ref{thm:polycone}(1) gives equality.

\smallskip\noindent\textbf{(3).}
For a nonzero target $w_*$ take $a=C_1 |w_*|^{1/P}$ with
$C_1$ large enough to put the target inside the terminal
neighborhood. This time $a$ varies continuously with the
target, and so do $\tau$, the scaled terminal coordinates
and the joined controls away from zero. At any fixed $T$,
we restrict to a small enough ball, wait at rest initially
and reverse. The amplitude tends to zero, so assigning the
zero control at zero gives the required based choice.
The last assertion follows from \eqref{eq:peakcount} at
fixed $T$.
\end{proof}

\subsection{A change of clock for both fields}\label{sec:bothclocks}
We can impose the global conditions preceding (4.1) in
\cite{Marbach} while retaining the lower bounds even against
inputs of unrestricted cost.

\begin{corollary}\label{cor:global}
Multiply both fields of \eqref{eq:example} by
$\chi(w)=(1+|w|^{2N})^{-1}$, where $N$ is an integer and
$2N$ exceeds the polynomial
degrees. The fields are then globally bounded, globally
Lipschitz and real analytic. Theorem~\ref{thm:osc} holds for
the resulting pair.
\end{corollary}
\begin{proof}
The fields and their first derivatives are bounded by the
degree condition. A solution of the modified system in time
$t$ follows the original system in time
$s(t)=\int_0^t\chi(w(v))\ud v$, with the same input values.
The clock is bi-Lipschitz on each trajectory and $s(T)\le T$.
It preserves $m(u)$ and does not increase the integral cost
in passage to the original system. Thus \eqref{eq:tbound},
\eqref{eq:lower} and \eqref{eq:peakcount} still apply, with
the same peak radius. In particular the last bound again
excludes bounded counts on a based choice along the negative
ray, since the trajectories converge uniformly to zero there.

Conversely the constructed short motions stay near zero,
where $\chi\ge1/2$. Changing time by
$\ud t=\ud s/\chi(w(s))$ at most doubles duration, preserves
amplitude and sign count, and does not alter the endpoint.
Apply \eqref{eq:upper} at $T/2$ and wait to fill the time.
For the based choices use the same change of time on the
short motions before waiting. Along a converging family of
nonzero targets, durations and extended controls converge. By
continuous dependence, trajectories converge uniformly on common
compact time intervals. The clocks and their inverses converge
uniformly on common intervals with uniform bi-Lipschitz bounds.

We will also use this $L^1$ approximation argument in
Section~\ref{sec:boundary} for the change of clock described in
Section~\ref{sec:clock}. For uniformly bi-Lipschitz increasing
clocks the change-of-variables bound on $L^1$ is uniform (at
most two here). This handles the difference of the inputs and
then the error in approximating the limiting input by a
continuous function in $L^1$. For that function composition
converges by uniform continuity and convergence of the interval
endpoints. At zero we use the amplitude limit directly.
Finally \eqref{eq:lower} excludes negative leading directions.
Theorem~\ref{thm:polycone} again gives $K=\{z\ge0\}$ for $e<d$.
\end{proof}

\section{A displacement test in four and five dimensions}\label{sec:family}

In \eqref{eq:example} every deviation from $Q=0$ contributes its
square to the height, even at a turn. The lower bound on
$\int_{\rm passage}|Q|\ud s$ in \eqref{eq:tbound} leads to the
sign constraint \eqref{eq:peakcount}. In the construction attaining the bound,
the initial phase still varies continuously. In \eqref{eq:prototype} the weight
on the square can vanish. This permits rapid access to a turn
but also constrains the position of that turn in the additional
coordinate $x$. We will classify a family containing
\eqref{eq:prototype} by answering two questions. Can a short
motion reach an oscillation large enough to lower the height?
If so, can the displacements in $x$ be matched at every small
scale?

\subsection{Weighted terms and perturbations of the fields}
We use new weights $(7,9,11)$ on $(r,h,y)$. Let $P_{[j]}$ denote
the sum of monomials of weight $j$ in an analytic germ $P$,
and write $O_{\rm w}(j)$ for a germ whose weights are all at
least $j$. The agreement of jets below uses ordinary total degree.

\begin{definition}
\label{def:family}
Let $F,\Phi$ be real analytic germs of $(r,h,y)$ of the form
\begin{equation}\label{eq:layers}
\begin{aligned}
 F&=Q+Q_1+O_{\rm w}(387),\qquad Q=F_{[385]},\quad Q_1=F_{[386]},\\
 \Phi&=r^5+\alpha h^4+\beta rh^2y+\gamma r^2y^2+O_{\rm w}(37).
\end{aligned}
\end{equation}
Assume $Q$ is monic of degree $55$ in $r$, even in $h$, and,
for each $(h,y)\ne(0,0)$, has a unique real root $r=\rho_0(h,y)$.
The root is simple and
$\sgn\rho_0(h,y)=-\sgn y$, with $\sgn0=0$.
There is no symmetry condition on the remainder $F-Q$.

Let $g$ be a nonnegative analytic germ of $y$ and let $k\ge0$.
In five states set
\begin{equation}\label{eq:family}
\begin{aligned}
 L&=r^{580}+\big(h^{316}+g(y)+kD(y,x)^8\big)F^2-h^{450},\\
 \cD&=(0,r,h,\Phi,L),\qquad D(y,x)=y^{37}-x^{11}.
\end{aligned}
\end{equation}
In four states omit $x$ and $\Phi$ and take $k=0$, omitting the
term $kD^8$. We consider all analytic fields in \eqref{eq:system} with
\begin{equation}\label{eq:jet}
                f_0=-\cD+O(|w|^{581}),\qquad
                f_1=e_r+O(|w|^{581}).
\end{equation}
\end{definition}

The root condition holds for $Q_*$ in \eqref{eq:prototype}.
The map $r\mapsto r^{55}+rh^{42}$ is strictly increasing and its
derivative is positive at the root unless $h=y=0$.
The coefficients in \eqref{eq:layers} allow all monomials of
weight $36$ in $\Phi$.

The equations with the prescribed drift and its reverse are
\begin{equation}\label{eq:null}
 \dot w=-\cD(w)+u e_r,\qquad
 \dot w=+\cD(w)+u e_r,
\end{equation}
respectively. The second, started at zero, will be called the
\emph{model}. For the fields in \eqref{eq:jet} a motion of the
model serves as a reference for \eqref{eq:forward}. We call all
coordinates except $z$ the \emph{base}. In four states we omit
$x$ and every expression for its displacement, including the
quantities $J$ and $M$ below. In five states the equation for
$x$ is retained even if $k=0$.

For a scale $a>0$ put
\begin{equation}\label{eq:scaling}
 (r,h,y,x)=(a^7 R,a^9 H,a^{11}Y,a^{37}X),\qquad s=t/a^2 .
\end{equation}
Define
\begin{equation}\label{eq:rescale}
 \mathcal F_a(R,H,Y)=a^{-385}F(a^7R,a^9H,a^{11}Y),\qquad
 \Phi_a(R,H,Y)=a^{-35}\Phi(a^7R,a^9H,a^{11}Y).
\end{equation}
By the convergent power series these functions extend analytically
through $a=0$ on each compact set, with $\mathcal F_0=Q$, $\Phi_0=R^5$.
On compact subsets of the punctured $(H,Y)$ plane let $\rho_a$ be
the continuation of the simple root of $\mathcal F_0$ by the implicit
function theorem. The scaled model satisfies
\begin{equation}\label{eq:scaledbase}
                 H_s=R,\qquad Y_s=H,\qquad X_s=\Phi_a(R,H,Y).
\end{equation}
The subscripts $s$ indicate derivatives. The first two equations
with $R=\rho_a(H,Y)$ describe the constrained planar motion.

\subsection{Motion between successive turns}
For $a$ near zero let $(H_a,Y_a)$ be the constrained motion
from $(0,1)$ and set $R_a=\rho_a(H_a,Y_a)$. We will show that
$H_a$ has a first positive zero $P_a$ and that for $a=0$
the motion reaches $(0,-1)$ there. Write $P=P_0$. In five states put
\begin{equation}\label{eq:mean}
  J(a)=\int_0^{P_a}\Phi_a(R_a,H_a,Y_a)\ud s,\qquad M=J'(0).
\end{equation}
We verify these definitions and normalize the phase so that
one unit corresponds to a half period of the leading orbit.

The root $\rho_0$ is smooth off zero by simplicity. Homogeneity and
the parity of $Q$ give
\begin{equation}\label{eq:sym}
 \rho_0(\lambda^9 H,\lambda^{11}Y)=\lambda^7\rho_0(H,Y),\qquad
 \rho_0(-H,Y)=\rho_0(H,Y)=-\rho_0(H,-Y)
 \quad(\lambda>0).
\end{equation}
Indeed all three weights and $385$ are odd, so simultaneous
negation of the three arguments negates $Q$.

\begin{lemma}\label{lem:orbit}
The solution $(H_0,Y_0)$ from $(0,1)$ is periodic with half
period $P$. The next turning time $P_a$ and, in five states,
the integral $J(a)$ in \eqref{eq:mean} are analytic near zero.
Put
\[
        h_0(\theta)=H_0(P\theta),\quad
        y_0(\theta)=Y_0(P\theta),\quad
        r_0(\theta)=\rho_0(h_0(\theta),y_0(\theta)).
\]
These functions change sign under $\theta\mapsto\theta+1$,
$h_0$ has simple zeros precisely at integers, and
$|h_0|$ attains its maximum $H_*>0$ precisely at
$\theta\in\frac12+\Z$. The map
\begin{equation}\label{eq:polar}
 (\lambda,\theta)\longmapsto
       (H,Y)=(\lambda^9 h_0(\theta),\lambda^{11}y_0(\theta))
\end{equation}
is a smooth diffeomorphism from $(0,\infty)\times(\R/2\Z)$
onto the punctured plane.
\end{lemma}
\begin{proof}
Apply the orbit argument of Section~\ref{sec:orbit} to
\eqref{eq:sym} with $(\omega,q,b,d)=(7,9,11,2)$ and $\Pi=2P$. The sign
condition, the two reflection symmetries and dilation of travel
time by $\lambda^2$ give the transverse turns, the intervening
maxima and the change of sign after a half period. The
quadrant argument there gives bijectivity. With phase divided
by $P$, the Jacobian of \eqref{eq:polar} is
\[
 \lambda^{19}P(9h_0^2-11y_0r_0)>0 .
\]
This proves the diffeomorphism. Finally, the root is analytic on a
neighborhood of the compact orbit for small $a$. The solution and
the integral of $\Phi_a$ are analytic in time and $a$ there, by
local analytic ODE dependence and continuation on a compact time
interval. One may obtain this dependence by Picard iteration on
small complex neighborhoods, where the integral equation is a uniform
contraction. Transversality and the sign of $H_0$ between turns
give the analytic first return to $H=0$ near time $P$.
\end{proof}

The derivative $M$ measures the first change in the displacement
of $X$ from turn to turn. This definition does not require the
perturbed planar motion to close. We will see that $J(0)=0$.
When $k>0$, the simultaneous vanishing of $h^{316}$ and $D^8$
confines $(h,y,x)$ to
\begin{equation}\label{eq:curve}
     \Gamma=\{(0,b^{11},b^{37}): b\in\R\}.
\end{equation}
At such a turn $y$ determines $x$. The classification depends
on $M$ and the vanishing order of the nonnegative germ $g$.
We set $\ord 0=\infty$. A finite order is even.

\begin{main}\label{thm:family}
In Definition~\ref{def:family} the following assertions hold.
\begin{enumerate}
\item If $\ord g\le298$, then $\mathsf N_1$ fails. At all sufficiently
small $T$ no point of the open negative $z$ ray admits a null
control of $L^1$ norm at most $T$.
\item If $\ord g\ge300$, then \eqref{eq:ball} holds. When $k>0$
and $M\ne0$, the exclusion in Theorem~\ref{thm:five} holds
at every fixed horizon.
\item If $\ord g\ge300$ and either $k=0$ or $(k>0,\ M=0)$,
then $\mathsf S_\infty$ holds.
On each horizon the choices near zero can have amplitude at most
$C|w_*|^{1/4052}$ and reach zero and stay there by time
$C|w_*|^{1/8104}$.
\end{enumerate}
In five states, for fixed $Q$, $M$ is linear in $(Q_1,\alpha,\beta,\gamma)$.
When $Q_1=0$ it equals
\begin{equation}\label{eq:plane}
 M=(\alpha-\beta/3)\int_0^P H_0^4\ud s
           +\gamma\int_0^P R_0^2Y_0^2\ud s .
\end{equation}
Both integrals are positive.
\end{main}

For $\ord g\ge300$ and $k>0$, the coefficients admitting a
based choice at fixed $Q$ form a hyperplane. Selection fails
on both sides. In four states the order of $g$ alone decides
the question for this family. The two relevant weights straddle
that of the negative height term,
\[
  2\cdot385+11\cdot298=4048<4050=450\cdot9
               <4070=2\cdot385+11\cdot300 .
\]
At order $298$ the comparison alone gives too little control of
$R-\rho_a$ over many oscillations. We will use that changes in
amplitude are less sensitive to this error at a turning point.

The exact example \eqref{eq:prototype} illustrates how the
hyperplane enters. Its normalized planar orbit is independent
of $a$, and each half period adds $aM$ to $X$. Consider
a nonconstant constrained arc with both ends on $\Gamma$, starting at
$(H,Y,X)=(0,-1,-1)$. Since $M>0$, it must end at $(0,1,1)$.
Figure~\ref{fig:turns} shows the five half periods for $aM=2/5$. In the general family the comparison
must remain accurate over order $1/a$ half periods.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\begin{scope}[shift={(2.15,0)},x=1.73cm,y=1.32cm]
 \draw[guide,->] (-1.27,0)--(1.34,0)node[right]{$Y$};
 \draw[guide,->] (0,-1.25)--(0,1.27)node[above]{$H$};
 \draw[curve,very thick,postaction={decorate},
 decoration={markings,mark=at position .32 with {\arrow{Stealth}},
 mark=at position .80 with {\arrow{Stealth}}}]
 (1,0) .. controls (1,-.88) and (.61,-1) .. (0,-1)
 .. controls (-.61,-1) and (-1,-.88) .. (-1,0)
 .. controls (-1,.88) and (-.61,1) .. (0,1)
 .. controls (.61,1) and (1,.88) .. (1,0);
 \foreach \x in {-1,1}
  {\fill[phase] (\x,0) circle (2.1pt);}
 \node[below left] at (-1,0){$-1$};
 \node[below right] at (1,0){$1$};
 \node[above right] at (0,1){$H_*$};
 \node[below right] at (0,-1){$-H_*$};
\end{scope}
\begin{scope}[shift={(7.0,0)},x=1.03cm,y=1.30cm]
 \draw[guide,->] (-.42,0)--(5.82,0)node[right]{$j$};
 \draw[guide,->] (-.32,-1.25)--(-.32,1.28)node[above]{$X$};
 \foreach \y in {-1,1}{
  \draw[guide,dashed] (-.32,\y)--(5.4,\y);
  \node[left] at (-.32,\y) {$\y$};
 }
 \foreach \j in {0,...,5}{
  \pgfmathsetmacro{\yy}{-1+2*\j/5}
  \draw[guide] (\j,.03)--(\j,-.03);
  \ifnum\j<3
    \node[above,inner sep=1.5pt] at (\j,.03){$\j$};
  \else
    \node[below,inner sep=1.5pt] at (\j,-.03){$\j$};
  \fi
  \fill[curve] (\j,\yy) circle (2pt);
  \draw[phase,very thick] (\j,{-1*(-1)^\j}) circle (3.6pt);
 }
 \draw[curve,<->] (3.52,.2)--(3.52,.6)node[midway,left,xshift=-2pt]{$aM$};
 \node[curve,anchor=west] at (.08,1.31) {$\bullet$ actual $X_j$};
 \draw[phase,very thick] (3.12,1.31) circle (3pt);
 \node[phase,right] at (3.21,1.31) {$\Gamma$};
\end{scope}
\end{tikzpicture}
\caption{The leading orbit (schematic) and the turning values for
$aM=2/5$. The dots $X_j=-1+2j/5$ meet the circles
$X=(-1)^{j+1}$ prescribed by $\Gamma$ only at the two ends.}
\label{fig:turns}
\end{figure}

\section{Amplitude and displacement over many turns}\label{sec:polar}

We first study the exact constraint $R=\rho_a(H,Y)$. For
$k>0$, $M\ne0$ and endpoints on the open negative $z$-axis,
we will need to distinguish adjacent odd numbers of half periods.
The mean first variation gives the leading count. Two smaller
terms determine the locations of the gaps between possible
amplitudes.

\subsection{Expansion in the phase variable}
Use \eqref{eq:polar} and write $\xi=a\lambda$. Rescaling once
by $a$ and then by $\lambda$ is equivalent to rescaling by $\xi$,
including for all higher terms of the germs. Hence
\[
 \rho_a(\lambda^9 h_0,\lambda^{11}y_0)=\lambda^7\rho_\xi(h_0,y_0),
 \qquad
 \Phi_a(\lambda^7R,\lambda^9h_0,\lambda^{11}y_0)
      =\lambda^{35}\Phi_\xi(R,h_0,y_0).
\]
Here and below the continued root is used wherever $|\xi|$ is
sufficiently small. Define $A,B$ as functions of $(\xi,\theta)$ by
\begin{equation}\label{eq:AB}
 \begin{pmatrix}9h_0&h_0'\\11y_0&y_0'\end{pmatrix}
 \binom{A}{B}=\binom{\rho_\xi(h_0,y_0)}{h_0}.
\end{equation}
Primes on functions of $\theta$ denote phase derivatives.
By \eqref{eq:polar}, $A(0,\theta)=0$ and $B(0,\theta)=1/P$.
The exact equations in $s$ and in increasing phase are
\begin{equation}\label{eq:exactpolar}
\begin{aligned}
 \lambda_s&=\lambda^{-1} A,\qquad \theta_s=\lambda^{-2} B,\\
 \frac{\ud\lambda}{\ud\theta}&=\lambda L^\circ(\xi,\theta),
 & L^\circ&=A/B,\\
 \frac{\ud X}{\ud\theta}&=\lambda^{37}G(\xi,\theta),
 & G&=\Phi_\xi(\rho_\xi(h_0,y_0),h_0,y_0)/B .
\end{aligned}
\end{equation}
Equations involving $X$ are used only in five dimensions.
For small $|\xi|$ the phase is strictly increasing by the value
of $B$ at zero. Uniformly on the phase circle we have
\begin{equation}\label{eq:expansions}
\begin{aligned}
 L^\circ(\xi,\theta)&=\xi l_1(\theta)+\xi^2 l_2(\theta)+O(\xi^3),\\
 G(\xi,\theta)&=g_0(\theta)+\xi g_1(\theta)+\xi^2 g_2(\theta)+O(\xi^3).
\end{aligned}
\end{equation}
We call $v$ antiperiodic if $v(\theta+1)=-v(\theta)$.
The signs of the coefficients in \eqref{eq:expansions} follow
from the identities
\[
 \mathcal F_{-\xi}(-R,-H,-Y)=-\mathcal F_\xi(R,H,Y),\qquad
 \Phi_{-\xi}(-R,-H,-Y)=-\Phi_\xi(R,H,Y).
\]
The change $(\xi,\theta)\mapsto(-\xi,\theta+1)$ preserves $A,B$
in \eqref{eq:AB} and negates $G$. This argument uses no parity
of $Q_1$ in $h$.
Thus $l_1,g_0,g_2$ are antiperiodic, while $l_2,g_1$ have
period one.

\subsection{Correcting the radius and subtracting the oscillation in position}
Since $g_0=P r_0^5$ and $r_0(1-\theta)=-r_0(\theta)$, the
integral of $g_0$ on $[0,1]$ is zero, proving $J(0)=0$.
Let $U$ be the primitive of $l_1$ with
$U(0)=-\frac12\int_0^1l_1$ and $V(\theta)=\int_0^\theta g_0(v)\ud v$.
Both are antiperiodic and $V(j)=0$ for $j\in\Z$. Set
\begin{equation}\label{eq:bZ}
      b=\lambda-a\lambda^2 U(\theta),\qquad
      Z=X-\lambda^{37}V(\theta).
\end{equation}
For the equations in these variables define
\begin{equation}\label{eq:coeff}
 \begin{aligned}
 f&=l_2-2U l_1,\qquad m=g_1-37 l_1V,\qquad
 v=g_2-37 l_2 V+38 U m,\\
 \bar f&=\int_0^1 f(\theta)\ud\theta .
 \end{aligned}
\end{equation}
Thus $f,m$ have period one and $v$ is antiperiodic.
The estimate on the $H$ derivative below is important close to
a turn, where a bound on the residual alone will be insufficient.

\begin{lemma}\label{lem:normal}
On any compact annulus $0<c\le\lambda\le C$ the constrained
equations give
\begin{equation}\label{eq:normal}
 \frac{\ud b}{\ud\theta}=a^2 b^3 f+O(a^3),\qquad
 \frac{\ud Z}{\ud\theta}=a b^{38}m+a^2 b^{39}v+O(a^3).
\end{equation}
Moreover, for $a\lambda$ small,
\begin{equation}\label{eq:slowb}
 \tfrac12\lambda\le b\le 2\lambda,\qquad
                 |b_s|\le C_0 a^2 b
\end{equation}
with $C_0$ independent of the annulus. As a function of $H,Y$
at fixed $a$, $b$ satisfies $|\partial_H b|\le C|H|$ on each
compact annulus, uniformly for small $a$.
Finally $M=\int_0^1 m(\theta)\ud\theta$.
\end{lemma}
\begin{proof}
Before reexpanding in $a$, the derivatives are
\[
\begin{aligned}
 \frac{\ud b}{\ud\theta}
   &=\lambda\big[(1-2\xi U)L^\circ-\xi l_1\big],\\
 \frac{\ud Z}{\ud\theta}
   &=\lambda^{37}\big[G-g_0-37 L^\circ V\big].
\end{aligned}
\]
The first bracket is $\xi^2 f+O(\xi^3)$.
Since $\theta_s=\lambda^{-2} B$, this proves \eqref{eq:slowb}.
The second bracket is $\xi m+\xi^2(g_2-37l_2V)+O(\xi^3)$.
Substitution of $\lambda=b+a b^2 U+O(a^2)$ gives
\eqref{eq:normal}, including the term $38Um$.

At $H=0$ we have $h_0=0$, $y_0'=0$, so
$\partial_H\lambda=0$ by \eqref{eq:polar} and $A=0$ by
\eqref{eq:AB}. Hence $U'=l_1=0$ at those phases and
$\partial_H b=0$. The stated bound follows by smoothness there
and compactness elsewhere.

Starting from $\lambda=1$, $\theta=0$, the next turn is at
$\theta=1$. On this phase interval $\lambda=1+O(a)$ by
\eqref{eq:exactpolar}. Since $V$ vanishes at both turns,
$J(a)=a\int_0^1m+O(a^2)$ by \eqref{eq:normal}.
\end{proof}

\subsection{Dependence on the first perturbation}
To compute $M$ we differentiate the simple root $\rho_\xi$
in $\xi$. Its derivative at $\xi=0$ is $-Q_1/\partial_R Q$ evaluated at
$(r_0,h_0,y_0)$. By \eqref{eq:AB}, $l_1$ is linear in $Q_1$.
By \eqref{eq:exactpolar}, $g_1$ is linear in
$(Q_1,\alpha,\beta,\gamma)$. Since $V$ uses only the leading
orbit, the formula for $m$ in \eqref{eq:coeff} gives the same
linearity for $M$. If $Q_1=0$, then $l_1=0$ and
$g_1=P\Phi_{[36]}(r_0,h_0,y_0)$. Integration by parts gives
\[
 \int_0^P R_0 H_0^2Y_0\ud s
   =\frac13[H_0^3Y_0]_0^P-\frac13\int_0^P H_0^4\ud s ,
\]
which proves \eqref{eq:plane}. Both integrals there are positive
since their integrands are positive on open subintervals.

\section{Estimates on the negative height axis}\label{sec:est}

Consider a reversed motion from rest to $-\eta e_z$, $\eta>0$.
We use the sign of the final height to estimate the weighted
error in the constraint and the vanishing of the other terminal
coordinates to locate the ends of a passage through a maximum.
We must allow large spikes in the input and choose the scale
from the motion itself.

\subsection{A comparison with the same primitive}
As in Section~\ref{sec:reduction}, straighten the input field,
this time keeping track of the order of the change of state.
The map $\Psi$ obtained by flowing from $r=0$ for time $r$
along $f_1$ fixes that hyperplane and satisfies
\[
 \Psi(w)=w+O(|w|^{582}),\qquad D\Psi(w)=I+O(|w|^{581}).
\]
Indeed the path defining $\Psi$ stays within $C|w|$ of zero,
and integrating $f_1-e_r$ gives the first estimate. The map is
analytic, giving the second. Its inverse is defined near zero.
In these coordinates the reversed equation is
\begin{equation}\label{eq:straight}
 \dot r=u+\mathcal R_r(w),\qquad
 \dot w_\perp=\cD_\perp(w)+\mathcal R_\perp(w),\qquad \mathcal R=O(|w|^{581}),
\end{equation}
where $\perp$ denotes all coordinates except $r$. This follows from
\eqref{eq:jet} since the drift vanishes at zero. The open negative
$z$ ray is fixed. Given an absolutely continuous $r$ starting at
zero, we can first solve the transverse equation and then take
$u=\dot r-\mathcal R_r(w)$.

The key point is that there is no factor $u$ in the transverse
error. Let $\widehat w$ be the model motion with $\widehat r=r$,
so its transverse equation has $\mathcal R_\perp=0$. At each
fixed $T$ and for sufficiently small $\|r\|_\infty$ we have
\begin{equation}\label{eq:modelerr}
 \begin{aligned}
 |w_\perp(t)|+|\widehat w_\perp(t)|
       &\le C_T\int_0^t|r|\ud t',\\
 \|w-\widehat w\|_\infty
       &\le C_T\int_0^T |r|^{581}\ud t.
 \end{aligned}
\end{equation}
The first estimate follows by Gronwall. It and H\"older's
inequality bound $\int |w|^{581}$ by $C_T\int |r|^{581}$.
Apply Gronwall to the difference for the second estimate.
The constants are uniform for $T\le1$. For fixed $T$, integrating
\eqref{eq:straight} from rest and applying Gronwall up to first
exit gives $\|w\|_\infty\le C_T\|u\|_1$ for small $L^1$ inputs.
The same argument on differences gives uniform convergence
of trajectories under $L^1$ convergence of these inputs.

Since $z(T)=-\eta<0$, the model height $\widehat z(T)$ is
at most the error in \eqref{eq:modelerr}, bounded by
$C_T\|r\|_\infty\int_0^T r^{580}\ud t$. For small $\|r\|_\infty$
we absorb this error into the pure power and obtain
\begin{equation}\label{eq:heightineq}
 \int_0^T\left(\tfrac12 r^{580}
       +[\widehat h^{316}+g(\widehat y)+kD(\widehat y,\widehat x)^8]
                    F(r,\widehat h,\widehat y)^2\right)\ud t
          \le \int_0^T\widehat h^{450}\ud t .
\end{equation}
If $\widehat h\equiv0$, then $r\equiv0$ and the full trajectory is
zero by uniqueness. Thus
\begin{equation}\label{eq:peak}
          a=\left(\max_{[0,T]}|\widehat h|/H_*\right)^{1/9}>0 .
\end{equation}
This number varies continuously with the input, including at
the zero control, where we set $a=0$. For $\eta>0$ we have
$\int_0^T r^{580}\ud t\le 2T H_*^{450} a^{4050}$ by
\eqref{eq:heightineq} and \eqref{eq:peak}. Now use the exact
terminal base $r(T)=h(T)=y(T)=x(T)=0$ in the straightened
coordinates. We have $\widehat r(T)=0$ exactly, and
\eqref{eq:modelerr} gives
\begin{equation}\label{eq:terminal}
 |\widehat h(T)|+|\widehat y(T)|+|\widehat x(T)|=O_T(a^{4050}),
\end{equation}
where $x$ is omitted in dimension four.

\subsection{Finding a passage where the scaled position is bounded}
We now suppress hats on the model variables. Let
$S=\mathcal F_a(R,H,Y)$ and $D_0=Y^{37}-X^{11}$ in
\eqref{eq:scaling}. The height velocity becomes
\begin{equation}\label{eq:scaledheight}
 a^{-4050}L
 =a^{10}R^{580}
 +\left(a^{-436}H^{316}+a^{-3280}g(a^{11}Y)+k a^{-24}D_0^8\right)S^2
 -H^{450}.
\end{equation}
For later use with other pure powers we isolate a weaker pair
of hypotheses. We require the terminal estimate
\eqref{eq:terminal} and the bound in physical time
\begin{equation}\label{eq:costweak}
 \int_0^T \left(a^{-436}H^{316}
       +a^{-3280}g(a^{11}Y)+k a^{-24}D_0^8\right)S^2\ud t
       \le C_T .
\end{equation}
Dropping the pure power in \eqref{eq:heightineq} and dividing
by $a^{4050}$ gives \eqref{eq:costweak} since $|H|\le H_*$.
For \eqref{eq:terminal} we also used the zero terminal base
and the comparison \eqref{eq:modelerr}.
On the following open set the coefficient of $S^2$ is large,
\begin{equation}\label{eq:open}
 \mathcal O=\{|H|>a^{5/4}\}
       \ \cup\ \{k>0,\ |D_0|>a^{5/4}\}.
\end{equation}
In the first set the square root of the coefficient of $S^2$
is at least $a^{-218+158(5/4)}=a^{-41/2}$. In the second it
is at least $\sqrt{k}\,a^{-12+4(5/4)}=\sqrt{k}\,a^{-7}$.
Consequently
\begin{equation}\label{eq:residual}
  \|S\|_{L^2(\mathcal O,\ud t)}\le C_T a^7,\qquad
  \int_{\mathcal O}|S|\ud s\le C_T a^5 .
\end{equation}
In the last integral and below an interval denotes the same portion
of a motion in either time coordinate.

The maximum in \eqref{eq:peak} controls $H$, but neither $Y$
nor $R$ is known to be bounded at the maximizing time.
The next lemma locates a point in the same passage from which
the polar estimates can be continued in both directions.

\begin{lemma}\label{lem:anchor}
Consider model motions from zero with $a$ defined by
\eqref{eq:peak}. Assume \eqref{eq:terminal} and \eqref{eq:costweak}
with uniform constants, and suppose the unscaled base variables
tend uniformly to zero as $a\to0$. The following conclusions hold
for each fixed $T$ and uniformly for $T\le1$.
On each fixed compact annulus in \eqref{eq:polar},
\begin{equation}\label{eq:simple}
 |R-\rho_a(H,Y)|
 +|\Phi_a(R,H,Y)-\Phi_a(\rho_a(H,Y),H,Y)|\le C |S| .
\end{equation}
In four dimensions the term involving $\Phi_a$ is omitted.
The component of $\{|H|>H_*/2\}$ containing any given maximum
point of $|H|$ contains a point with $|Y|\le1$.
\end{lemma}
\begin{proof}
On compact sets of $R,H,Y$ over the annulus, use the simple
root, the mean value theorem near it and compactness away from it.
For large scaled variables normalize once more. Set
\[
       d=\max\{|R|^{1/7},|H|^{1/9},|Y|^{1/11}\}.
\]
Writing $(R,H,Y)=(d^7R',d^9H',d^{11}Y')$ gives
\[
 S=d^{385}\mathcal F_{ad}(R',H',Y'),\qquad
 \Phi_a(R,H,Y)=d^{35}\Phi_{ad}(R',H',Y').
\]
The parameter $ad$ tends to zero uniformly by physical smallness.
For $|R|$ large on the annulus the normalized triple is close
to $(\pm1,0,0)$, where $|Q|=1$. Hence
$|S|\ge c d^{385}$, while the left side of \eqref{eq:simple}
is $O(d^{35})$.

The component in the statement has $|H|=H_*/2$ at each end
by \eqref{eq:terminal}. Suppose $|Y|>1$ throughout, so $Y$
has constant sign. Where $R$ has this sign we have
$|R|\le C|S|$. Indeed $d\ge1$, and the normalized triples
lie in the compact set
\[
 R'Y'\ge0,\qquad
 \max(|R'|,|H'|,|Y'|)=1,\qquad |H'|\le H_* |Y'|^{9/11}.
\]
The root sign and monicity exclude a zero of $Q$ there.
But $H_s=R$, $H$ has constant sign and the net changes of $|H|$
before and after the maximum are $H_*/2$ and $-H_*/2$.
One change requires $\int|R|\ud s\ge H_*/2$ over the part with
the sign of $Y$. This contradicts \eqref{eq:residual}.
\end{proof}

\subsection{Exclusion when the order of the penalty is at most 298}
Assume $\ord g\le298$. At the point from
Lemma~\ref{lem:anchor} the radius lies in a fixed compact
interval $[c_1,c_2]\subset(0,\infty)$. A motion from rest must
therefore have crossed the annulus $c_1/2\le\lambda\le c_1$.
The full coefficient in \eqref{eq:costweak} will now control
the change of $b$ throughout that crossing, including outside
$\mathcal O$.

Let $W$ denote the square root of the coefficient of $S^2$ in
\eqref{eq:costweak}. On this annulus, since
$g(y)\ge c|y|^{298}$ for $y$ small, one has
\[
 W\ge c\max(a^{-218}|H|^{158},a^{-1}|Y|^{149}),\qquad
                         |H|\le C a^{9/4}W .
\]
For the second bound, where $|H|>a^{5/4}$ use
$218-157(5/4)>9/4$. Elsewhere $|Y|$ is bounded below.
The only change in the planar velocity is $R-\rho_a$ in
the $H$ component. By \eqref{eq:slowb}, the derivative bound
$|\partial_H b|\le C|H|$ from Lemma~\ref{lem:normal}, and
\eqref{eq:simple},
\[
                   |b_s|\le C a^2+C|H||S|.
\]
Integrating over a crossing inside the annulus and using
Cauchy--Schwarz in physical time gives
\[
 |\Delta b|\le C T+C a^{9/4-2}\sqrt{T}
              \left(\int_0^T W^2 S^2\ud t\right)^{1/2}.
\]
For \eqref{eq:heightineq} the integral is bounded by $T H_*^{450}$.
The left side tends to $c_1/2$ because $b=\lambda+O(a)$ there.
For controls with $\|u\|_1\le T$ the physical smallness and
$a\to0$ hold uniformly as $T\to0$. The contradiction excludes
the open negative axis for all sufficiently small $T$, proving the
obstruction in Theorem~\ref{thm:family}(1).

\section{An odd number of half periods}\label{sec:count}

When $k>0$, we use \eqref{eq:terminal} and \eqref{eq:costweak}
to show that the passage through a maximum has both ends
near $\Gamma$. When $M\ne0$,
matching the change of $X$ between them determines the parity
of the number of half periods. To locate the forbidden maxima
we then need the first correction to the mean amplitude.

\begin{proposition}\label{prop:count}
Assume $k>0$ and $M\ne0$. Fix $T>0$. Consider model base
motions from rest tending uniformly to zero, with $a>0$ defined
by \eqref{eq:peak} and satisfying \eqref{eq:terminal} and
\eqref{eq:costweak} with uniform constants.
Put
\begin{equation}\label{eq:K}
 \Lambda=\frac{2}{|M|},\qquad
       \chi=\frac{\Lambda|\bar f|}{2}+|U(1/2)|.
\end{equation}
Then
\begin{equation}\label{eq:oddgap}
                \dist\big(\Lambda/a+\Lambda\chi,\,2\Z+1\big)=o(1).
\end{equation}
\end{proposition}

\subsection{A single passage with controlled phase error}
Let $I$ be the closure of the component of $\mathcal O$ through
a maximum of $|H|$. The component in Lemma~\ref{lem:anchor}
lies in $I$ for small $a$, so $I$ contains a point with
$\lambda\in[c_1,c_2]$ for fixed positive constants. First we claim
\begin{equation}\label{eq:annulus}
                     c_T\le\lambda\le C_T\qquad\text{on }I .
\end{equation}
To prove this, follow the motion from that point in both directions
up to exit from a larger compact annulus $\mathcal I$.
By \eqref{eq:slowb} and \eqref{eq:simple},
\[
          |b_s|\le C_0 a^2 b+C_{\mathcal I}|S| .
\]
The fast time length is at most $T/a^2$.
By \eqref{eq:residual}, integration in either direction bounds
$b$ above by $e^{C_0T}(2c_2+O_{\mathcal I,T}(a^5))$
and below by $e^{-C_0 T}c_1/2-O_{\mathcal I,T}(a^5)$.
Choose the annulus using these limiting bounds and
$\frac12\lambda\le b\le2\lambda$, leaving room at both ends.
Since $C_0$ is independent of the annulus, taking $a$ small now
prevents exit. This proves \eqref{eq:annulus}.

A real lift of the phase on $I$ need not be increasing.
Use instead the increasing variable $\sigma$ defined by
\[
 \sigma_s=\lambda^{-2}B(a\lambda,\theta),
       \qquad \sigma=\theta\quad\text{at the left end of }I .
\]
Its derivative is bounded above and below by positive constants by
\eqref{eq:annulus}. The errors in the equations for $\lambda_s$,
$\theta_s$ and $X_s$, compared with the constrained velocities at
the current point, have total $L^1(\ud s)$ norm $O_T(a^5)$ by
\eqref{eq:simple} and \eqref{eq:residual}. Thus
$\|\theta-\sigma\|_\infty=O_T(a^5)$. In the equations for
$\ud\lambda/\ud\sigma$ and $\ud X/\ud\sigma$, replacing
$\theta$ by $\sigma$ in $L^\circ,G$ costs $O_T(a^3)$ in
$L^1(\ud\sigma)$ by bounded phase derivatives and length
$O_T(a^{-2})$.

In \eqref{eq:bZ} take the phase to be $\sigma$ from now on.
Writing primes for derivatives in $\sigma$, we obtain from
Lemma~\ref{lem:normal}
\begin{equation}\label{eq:perturbed}
\begin{aligned}
 b'&=a^2 b^3 f(\sigma)+O_T(a^3)+e_b,\\
 Z'&=a b^{38}m(\sigma)+a^2 b^{39}v(\sigma)+O_T(a^3)+e_Z,\\
 \int_I(|e_b|+|e_Z|)\ud\sigma&\le C_T a^3.
\end{aligned}
\end{equation}
The changes of coordinates have bounded first derivatives on
the annulus, even if $X$ is large, since $X$ enters $Z$ additively.

\subsection{The two ends and the mean displacement}
The motion starts at rest. By \eqref{eq:terminal} and
\eqref{eq:scaling}, $H,Y,X$ are all $O_T(a^{4050-37})$
at $s=T/a^2$. Thus the initial and final times lie outside
$\mathcal O$, so $|H|,|D_0|\le a^{5/4}$ at both ends of $I$.
Let $\sigma_0,\sigma_1$
be their phases in the increasing variable. Simple turns and
\eqref{eq:annulus} yield integers $j_i$ and signs $d_i=(-1)^{j_i}$
with
\begin{equation}\label{eq:turns}
 \sigma_i=j_i+O_T(a^{5/4}),\qquad
 Y_i=d_i\lambda_i^{11}+O_T(a^{5/4}),\qquad
 X_i=d_i\lambda_i^{37}+O_T(a^{5/4}).
\end{equation}
Indeed $|Y_i|$ is bounded below and $X_i^{11}=Y_i^{37}+O_T(a^{5/4})$.
The integer $N=j_1-j_0$ is positive, since $\sigma$ increases
and $|H|$ reaches $H_*$ inside $I$.
The endpoint values $Z_i$ are bounded and $Z_i-X_i=O_T(a^{5/4})$,
since $V(j_i)=0$.

We first improve the crude bound $O_T(a^{-2})$ on the phase
length. The first line of \eqref{eq:perturbed} gives
$\int_I|b'|\ud\sigma=O_T(1)$. Integrating the second line by
parts against a bounded periodic primitive of $m-M$ gives
\[
 Z_1-Z_0=aM\int_I b^{38}\ud\sigma
                       +O_T(a+a^2 N).
\]
By \eqref{eq:annulus}, the leading term has absolute value at least
$c_T a N$ for small $a$. Since $Z_0,Z_1$ are bounded, absorbing
the $a^2 N$ term gives $N=O_T(1/a)$. Thus by \eqref{eq:perturbed},
$\int_I |b'|\ud\sigma=O_T(a)$.

The improved bound allows one more order of accuracy. Write
$\barb=(b_0+b_1)/2$ and $\bar\sigma=(\sigma_0+\sigma_1)/2$.
We claim
\begin{equation}\label{eq:average}
\begin{aligned}
 b(\sigma)&=\barb+a^2\bar f\barb^3(\sigma-\bar\sigma)+O_T(a^2),\\
 Z_1-Z_0&=a N M\barb^{38}+O_T(a^2).
\end{aligned}
\end{equation}
For the first line use $b=\barb+O_T(a)$ to replace $b^3$ by
$\barb^3$ in \eqref{eq:perturbed} at integrated cost $O_T(a^2)$.
The primitive of $f-\bar f$ is bounded. Integrate from both
ends and take the mean. For the second line use the primitive
of $m-M$ vanishing at zero. It vanishes at all integers, so
the boundary term is $O_T(a^{5/4})$ before multiplication by
$a$. The integral involving $b'$ is $O_T(a)$. The term in $v$
has a bounded primitive by antiperiodicity, hence contributes
$O_T(a^2)$ after multiplication. In $b^{38}$ the term linear
in $\sigma-\bar\sigma$ integrates to zero, and the error integrates
to $O_T(a^2 N)$. The constant term contributes
$\barb^{38}(N+O_T(a^{5/4}))$. This proves \eqref{eq:average}.

At either end $U(j_i)=d_i U(0)$. Inverting \eqref{eq:bZ} in
\eqref{eq:turns} gives
\begin{equation}\label{eq:turnb}
             X_i=d_i b_i^{37}+37a U(0)b_i^{38}+O_T(a^{5/4}).
\end{equation}
If $d_0=d_1$, then \eqref{eq:turnb} and the first line of
\eqref{eq:average} give $X_1-X_0=O_T(a^2 N+a^{5/4})$.
Since $Z_i-X_i=O_T(a^{5/4})$, we get $Z_1-Z_0=o(aN)$,
contrary to the second line of \eqref{eq:average} and $M\ne0$.
Thus $N$ is odd. The terms involving
$U(0)$ in \eqref{eq:turnb} differ by $O_T(a^2)$.
Also $b_1^{37}+b_0^{37}=2\barb^{37}+O_T(a^2)$. Hence
\begin{equation}\label{eq:Nb}
   aN M\barb^{38}=2d_1\barb^{37}+O_T(a^{5/4}),\qquad
                      aN\barb=\Lambda+O_T(a^{5/4}).
\end{equation}

\subsection{The two corrections to the measured maximum}
An $O(a)$ ambiguity in $\barb$ in \eqref{eq:Nb} gives an
$O(1)$ ambiguity in $N$, comparable to the spacing of odd
integers. The normalization in \eqref{eq:peak} will determine
both contributions to $\chi$ in \eqref{eq:K}.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:count}]
Throughout $I$,
\begin{equation}\label{eq:maxfactor}
  (|H|/H_*)^{1/9}=\lambda\,(|h_0(\theta)|/H_*)^{1/9},\qquad
  \lambda=b+a b^2 U(\sigma)+O_T(a^2).
\end{equation}
The first expression has maximum one on $I$. Since
$\lambda=\barb+O_T(a)$ and $\theta$ reaches a half integer,
$\barb=1+O_T(a)$. Thus $aN=\Lambda+O_T(a)$.
At any maximizing point the distance of $\theta$, hence also of
$\sigma$, to $\frac12+\Z$ tends to zero by Lemma~\ref{lem:orbit}.
Equations \eqref{eq:average} and \eqref{eq:maxfactor} give
\[
                      1\le\barb+a\chi+o_T(a).
\]
For the reverse inequality choose the end where the affine term
in \eqref{eq:average} is largest. Within a bounded phase distance
of that end inside $I$, the actual lift $\theta$ attains half
integers of both parities because $N\to\infty$ and
$\|\theta-\sigma\|_\infty=O_T(a^5)$. Use one where
$U(\theta)=|U(1/2)|$. There $|h_0(\theta)|=H_*$, while the
affine term differs from its value at the chosen end by $O_T(a^2)$.
Thus $1\ge\barb+a\chi+o_T(a)$. We conclude that
$\barb=1-a\chi+o_T(a)$, so \eqref{eq:Nb} gives
$N=\Lambda/a+\Lambda\chi+o_T(1)$.
\end{proof}

\subsection{Excluding a continuous choice}
Suppose $k>0$ and $M\ne0$. For a based choice on $-\eta e_z$ at
any fixed $T$, the reversed controls tend to zero in $L^1$ as
$\eta\downarrow0$.
The positive scale \eqref{eq:peak} varies continuously and tends
to zero by \eqref{eq:straight}--\eqref{eq:peak}. In particular
it would take the values
\begin{equation}\label{eq:excluded}
                a_j=\frac{\Lambda}{2j-\Lambda\chi}
\end{equation}
for arbitrarily large integers $j$, at parameters tending to zero.
For example, apply the intermediate value theorem on successively
shorter initial parameter intervals. The model bases tend
uniformly to zero by \eqref{eq:modelerr} since $\|r\|_\infty\to0$.
For all sufficiently small $\eta>0$, \eqref{eq:heightineq}
gives \eqref{eq:costweak}. The exact
endpoint $-\eta e_z$ together with \eqref{eq:modelerr} and
\eqref{eq:heightineq} gives \eqref{eq:terminal}. Thus
Proposition~\ref{prop:count} applies. At \eqref{eq:excluded}
the distance in \eqref{eq:oddgap} is one, a contradiction.
This proves the exclusion in Theorem~\ref{thm:family}(2).

\subsection{Moving the gaps at fixed mean displacement}
Both terms in $\chi$ in \eqref{eq:K} can occur while $M$ stays
fixed. In \eqref{eq:layers}--\eqref{eq:family} take $k=1$,
$g=0$, $\Phi=r^5+h^4$ and keep $Q=Q_*$ fixed. Thus we replace
$Q_*^2$ in \eqref{eq:prototype} by $F^2$, varying only the
higher weighted terms of $F$. Write $\Delta=9h_0^2-11y_0r_0$ and
$Q_r=\partial_R Q_*(r_0,h_0,y_0)$. By \eqref{eq:AB},
\[
 A=h_0(\rho_\xi-r_0)/\Delta,\qquad B(0,\theta)=1/P,
\]
where $\rho_\xi$ is evaluated on the unit orbit.

First take $F=Q_*-h^{43}$. The new monomial has weight $387$.
Thus $l_1=0$, $U=0$ and $M$ is unchanged by \eqref{eq:plane}.
The coefficient of $\xi^2$ in $\rho_\xi$ is $h_0^{43}/Q_r$,
so $l_2=P h_0^{44}/(Q_r\Delta)$ and $\bar f>0$.

Next take $F=Q_*+r^5h^{39}$, with added weight $386$.
Under $\theta\mapsto1-\theta$, $h_0$ is unchanged while $y_0$
and $\rho_\xi$ change sign. Thus $A$ changes sign and $B$ is
unchanged by \eqref{eq:AB}. Both $l_1$ and $l_2$ have integral
zero over $[0,1]$, and $\int_0^1 2Ul_1=[U^2]_0^1=0$. Now
$\bar f=0$, but
\[
 U(1/2)=\int_0^{1/2}l_1(\theta)\ud\theta>0,\qquad
 l_1=-P r_0^5 h_0^{40}/(Q_r\Delta).
\]
Here $V(1-\theta)=V(\theta)$, and the contribution to $g_1$ from
$\rho_\xi^5/B$ is odd under the same reflection. Hence the mean
of $m$ is still $\int_0^P H_0^4\ud s$.

\section{Which scales give actual negative motions?}\label{sec:construct}

When $k>0$ and $M\ne0$, Proposition~\ref{prop:count} restricts
the peak scales of small motions ending on the open negative
$z$-axis. To find attainable scales throughout the family, we
choose two compatible ends of a constrained arc and join them
to rest without losing the negative height gained between them.
Assume $\ord g\ge300$ in Definition~\ref{def:family}. A \emph{base loop} starts at zero
and ends with every coordinate except height equal to zero.
We construct such loops in the model and use
\eqref{eq:modelerr} for the possible errors in the actual system.

\subsection{Matching the two ends of the constrained arc}
Use $a$ in \eqref{eq:scaling} as a free parameter again.
The duration of the central arc determines the exponent of its
height gain. Set
\begin{equation}\label{eq:p}
 q=\begin{cases}
 4051,& k>0,\ M\ne0,\\
 4052,& k=0\text{ or }(k>0,\ M=0).
 \end{cases}
\end{equation}
In particular $q=4052$ in dimension four.

\begin{lemma}\label{lem:central}
There exist central arcs satisfying $F=0$ and
\eqref{eq:scaledbase}, with bounded scaled coordinates, such that
at each end
\begin{equation}\label{eq:joins}
       |H|\le C a^2,\qquad |Y|\asymp1,\qquad
                          Y^{37}=X^{11}\quad\text{if } k>0 .
\end{equation}
Their physical duration is comparable to $a^{q-4050}$,
$\|\dot r\|_\infty=O(a^5)$ and their height increment lies
between $-C a^q$ and $-c a^q$ for some $c,C>0$.
For $q=4051$ such an arc exists at some $a=a_N\asymp 1/N$
for every sufficiently large odd $N$. For $q=4052$ the arcs can be
chosen smoothly in $a$ for all sufficiently small $a>0$, after
rescaling to a common time interval.
\end{lemma}
\begin{proof}
Use the exact equations \eqref{eq:exactpolar} starting at an integer
$j$ with $\lambda=1$ and $X=d=(-1)^j$ when $x$ is present.
For $0\le\theta-j\le C_1/a$ one has
\begin{equation}\label{eq:central}
 \lambda=1+O(a),\qquad
 Z(\theta)=d+aM(\theta-j)+O(a).
\end{equation}
Indeed on $1/2\le\lambda\le2$, \eqref{eq:normal} gives
$b=b(j)+O(a)$, preventing exit. The formula for $Z$ follows by
integrating $m$ with its mean removed and using
$b^{38}=1+O(a)$. Since $V$ is bounded, $X$ is bounded as well.

\par\noindent\textbf{Case 1. $k>0$ and $M\ne0$.}
Choose $d=-\sgn M$ and a large odd $N$. Let $a$ vary with
$\Lambda/2\le aN\le 2\Lambda$. Since $V(j+N)=0$,
\eqref{eq:central} at $\theta=j+N$ gives
\[
             X+d\lambda^{37}=2d+aNM+O(a).
\]
The right side has opposite signs at the ends of the indicated
interval of scales. By continuous dependence there is $a_N$
at which $X=-d\lambda^{37}$. Here $Y=-d\lambda^{11}$, so the
two ends satisfy \eqref{eq:joins}. The fast duration is comparable
to $N$, giving physical duration comparable to $a_N$.

\par\noindent\textbf{Case 2. $k=0$ or $M=0$.}
Start at $j=0$ and follow two half periods. If $k=0$, this already
gives \eqref{eq:joins}. If $k>0$ and $M=0$, then at $\theta=2$
\[
             \lambda=1+O(a^2),\qquad X=1+O(a^2).
\]
Indeed the first correction to $\lambda$ integrates to zero by
antiperiodicity of $l_1$, and $\int_0^2 m=0$ in \eqref{eq:normal}.
Thus $D_0=O(a^2)$. At $(a,\theta)=(0,2)$ the phase derivative
of $D_0$ is $-11g_0(2)\ne0$, since $Y_\theta=0$ there and
$r_0(2)\ne0$. By the implicit function theorem a smooth terminal
phase $2+O(a^2)$ gives $D_0=0$, with $H=O(a^2)$. The physical
duration is comparable to $a^2$.

In both cases the fast derivative of $R=\rho_a(H,Y)$ is
uniformly bounded, so $\dot r=O(a^5)$. Each complete half period
contains a phase subinterval of fixed length on which $|H|$ is
bounded below, and $\theta_s$ is bounded above and below by
positive constants. The same bound holds on an interior subinterval
when the last phase is slightly shifted. Since $S=0$,
\eqref{eq:scaledheight} reduces to $a^{10}R^{580}-H^{450}$.
Its integral is negative with magnitude comparable to the duration,
in the scaled height units. This proves the estimates.
\end{proof}

\subsection{Matching several moments on a short interval}\label{sec:moments}
The constrained arc begins away from rest. To join its end data
we must prescribe several integrals of one primitive $r$.
The same task will arise for chains of integrals in
Sections~\ref{sec:resonances} and~\ref{sec:finish}. We give the common
construction on a short interval called a cell. For chains we
keep $r,\dot r$ zero at both ends. For the turns we allow small
changes in the end values of $r$ and in the integrands.

The signs in the next construction cancel the moments through
degree $d_*-1$ of every odd power simultaneously,
while an even moment stays positive.

\begin{lemma}\label{lem:moment}
Let $\cJ$ be a nonempty finite set of positive odd integers,
$d_*\in\{2,3\}$, and $e$ a positive even integer. For all
sufficiently small data $(\mu_{j,l})_{j\in\cJ,\,0\le l<d_*}$
there is a profile $\psi\in C^1[0,1]$, depending smoothly on
the data, with $\psi=\psi'=0$ at both ends and
\begin{equation}\label{eq:moment}
 \int_0^1 t^l\psi(t)^j\dt=\mu_{j,l},\qquad
 \|\psi\|_{C^1}\le C,\qquad
 \int_0^1\psi(t)^e\dt\ge c_1>0 .
\end{equation}
\end{lemma}
\begin{proof}
Put $N_*=2^{d_*}$, $\beta(t)=16t^2(1-t)^2$, and let
$\sigma_i$ be the coefficients of
$\prod_{k=0}^{d_*-1}(1-X^{2^k})=\sum_{i=0}^{N_*-1}\sigma_i X^i$.
They are signs, given in order by $(+,-,-,+)$ or
$(+,-,-,+,-,+,+,-)$. Define
\[
               \phi((i+t)/N_*)=\sigma_i\beta(t),\qquad 0\le t\le1.
\]
The zero of order $d_*$ at $X=1$ gives
$\sum_i \sigma_i i^l=0$ for $0\le l<d_*$ by applying
$(X\partial_X)^l$. Hence all the prescribed moments vanish at
$\phi$ by the binomial formula.

Take variations $t^l\phi^{j+1}$. After division of row $(j,l)$
by $j$, the derivative of the moment map at zero parameters
is the Gram matrix of $t^l\phi^j$. A relation would give
$\sum_l t^l P_l(\phi(t))=0$ with the $P_l$ odd polynomials.
At the $N_*$ points $(i+s)/N_*$ for fixed $0<s<1$, divide by
$\sigma_i$. The same polynomial of degree at most $d_*-1$
then vanishes at $N_*$ points. Thus $P_l(\beta(s))=0$ for
all $s$ and all $l$, so the coefficients vanish. The inverse
function theorem gives profiles with the same endpoint
conditions. Continuity and $\int\phi^e>0$ give uniform bounds.
\end{proof}

On a cell $[t_0,t_0+d]$ use amplitude $\rho$ and set
\begin{equation}\label{eq:cell}
 \mu_{j,l}=\rho^{-j}\int_0^1 s^l\alpha_j(t_0+ds)\ud s,\qquad
                r(t_0+ds)=\rho\psi(s),\qquad u=\dot r .
\end{equation}
Here $\alpha_j$ is the reference forcing to be realized by $r^j$.
It suffices that $\|\alpha_j\|_\infty\le c_0\rho^j$ for a small
constant $c_0>0$. The control has amplitude at most $C\rho/d$.
The effect of the forcing after $i$ integrations at the right
endpoint has kernel $(t_0+d-t)^{i-1}/(i-1)!$. Thus every chain
of length at most $d_*$ agrees exactly with the reference at the
end of the cell if it agrees at the beginning. Within the cell
the error after $i$ integrations is at most $Cd^i\rho^j$.
These errors do not accumulate.

\subsection{Adapting the moments to a turn}
Here two linear moments control $h,y$ and, in five dimensions,
the fifth power controls the leading increment of $x$. Use
$d_*=2$ in Lemma~\ref{lem:moment}, so the profile is
\begin{equation}\label{eq:bump}
 \phi((i+s)/4)=\epsilon_i\,16s^2(1-s)^2,\qquad
       i=0,1,2,3,\qquad(\epsilon_i)=(1,-1,-1,1).
\end{equation}
The required map is
\begin{equation}\label{eq:moments}
        \mathcal P(\psi)=\left(\int_0^1\psi,\ \int_0^1(1-s)\psi(s)\ud s,\ \int_0^1\psi^5\right).
\end{equation}
In four dimensions we delete the third entry. Allowing a small
perturbation of the map will account for $\Phi-r^5$.

\begin{lemma}\label{lem:cell}
There are three fixed $C^1$ variations vanishing at the endpoints
on whose span $D\mathcal P(\phi)$ is invertible. The moments vanish
at $\phi$. We can therefore prescribe small values of the moments
and of $\psi(0),\psi(1)$ by profiles in a bounded set in $C^1$,
depending continuously on the data. This remains true for
sufficiently small $C^1$ perturbations of the moment map in the
variation parameters. The assertion with two moments uses two
variations.
\end{lemma}
\begin{proof}
Cancellation in Lemma~\ref{lem:moment} gives
$\mathcal P(\phi)=0$. Write $p=(1,1-s,5\phi^4)$.
The variations $s(1-s)p_j$ give its Gram matrix for the weight
$s(1-s)$. Independence follows since $\phi^4$ is nonzero and
vanishes at both ends. The leading two by two submatrix suffices
for the two-moment case. Before applying the variations add
the affine interpolant of the prescribed end values to $\phi$.
On a small closed coefficient ball the derivative differs from
the central matrix by less than half the reciprocal norm of
its inverse, also for sufficiently small perturbations. Iteration
with the fixed inverse contracts this ball into itself when the
data and the error at the center are small. The local solution
is unique and continuous in the data.
\end{proof}

\subsection{The two connecting arcs}
We can now connect either end $(R_\#,H_\#,Y_\#,X_\#)$ of the
central arc to rest. Parametrize from rest toward the end, with
$\varsigma=1$ for the initial end and $\varsigma=-1$ for the
terminal end. On $[0,L_a]$ with $L_a=a^{1/2}$, the equations
are $h'=\varsigma r$, $y'=\varsigma h$, $x'=\varsigma\Phi$.
The second arc will be read backwards. To keep the height
cost small we prescribe a reference along the curve of
compatible turning data and match it at successively closer
nodes.

Define $B_*(s)=s^2(3-2s)+d_*s^2(s-1)$, where
\[
    d_*=\frac{\varsigma a^{-3/2}H_\#}{11Y_\#}=O(a^{1/2}).
\]
Since $B_*(1)=1$ and $B_*'(1)=d_*$, the reference
\begin{equation}\label{eq:arm}
 \bar y=a^{11}Y_\# B_*(t/L_a)^{11},\qquad
 \bar h=\varsigma\bar y',\qquad
 \bar x=a^{37}X_\# B_*(t/L_a)^{37}
\end{equation}
matches the physical $y,h,x$ at both ends. If $k>0$,
$\bar y^{37}=\bar x^{11}$ throughout. Uniformly in $a$,
\begin{equation}\label{eq:access}
 |\bar y|\le C t^{22},\quad |\bar h|\le C t^{21},\quad
             |\bar y''|\le C t^{20},\quad |\bar x'|\le C t^{73}.
\end{equation}
For example $a^{11}=L_a^{22}$, and $B_*(s)=O(s^2)$, so the first two
derivatives of $B_*^{11}$ are $O(s^{21})$ and $O(s^{20})$.

We use infinitely many cells, accumulating only at rest. This
allows every node to vary continuously with $a$. In decreasing
order let
\begin{equation}\label{eq:cells}
        t_0=L_a,\quad t_{i+1}=t_i-t_i^{12},\quad
        d_i=t_i^{12},\quad \rho_i=C_* t_i^{14}\qquad(i\ge0).
\end{equation}
Then $t_i\downarrow0$. On $[t_{i+1},t_i]$ put
$r(t_{i+1}+d_i s)=\rho_i\psi(s)$. The end values of $r$ are
zero except at $t_0$, where we prescribe $a^7 R_\#$.
The normalized value $R_\#/C_*$ can be made small uniformly by
choosing $C_*$ large. The admissible scales are those with the
central data of Lemma~\ref{lem:central}. They include $a_N$ for
all large odd $N$ when $q=4051$, and all sufficiently small
$a>0$ when $q=4052$.

\begin{proposition}\label{prop:arcs}
For all small admissible $a$, the connecting arcs can be realized
exactly at every node in $h,y,x$ with the indicated $r$ values.
They satisfy $\|\dot r\|_\infty\le C a$, and their total absolute
height contribution $\int |L|\ud t$ is $o(a^{4052})$.
When the central data depend continuously on $a>0$, the corresponding
controls on the arcs, extended by zero, are continuous in $L^1$.
\end{proposition}
\begin{proof}
We first solve the moment equations on each cell, then estimate
the errors between nodes and justify continuity at the accumulation
point.

\par\noindent\textbf{Step 1. Node data.}
Write $\Delta$ for the increment from $t_{i+1}$ to $t_i$.
The first two prescribed moments in \eqref{eq:moments} are
\begin{equation}\label{eq:celltargets}
     \frac{\varsigma\Delta\bar h}{\rho_i d_i},\qquad
     \frac{\Delta\bar y-\varsigma d_i\bar h(t_{i+1})}{\rho_i d_i^2}.
\end{equation}
They are $O(t_i^6)$ by \eqref{eq:access}. Indeed integrating
$h'=\varsigma r$ and $y'=\varsigma h$ from the starting data gives exactly
these two requirements. For the third equation prescribe
\[
 \rho_i^{-5}\int_0^1\Phi(\rho_i\psi(s),h(t_{i+1}+d_i s),
                y(t_{i+1}+d_i s))\ud s
            =\frac{\varsigma\Delta\bar x}{d_i\rho_i^5}=O(t_i^3).
\]
On the left, $h,y$ are the integrals just described. They are
$O(t_i^{21})$, $O(t_i^{22})$ on the cell, with these same bounds
for their derivatives in the finitely many variation parameters.
Since $r=O(t_i^{14})$, the terms of weight at least $36$ in $\Phi$
are $O(t_i^{72})$ also in the $C^1$ norm in the parameters.
This follows by \eqref{eq:rescale} with scale $t_i^2$, since the
normalized arguments and their first derivatives are bounded.
After division by $\rho_i^5$ the perturbation of the last moment
is $O(t_i^2)$. Lemma~\ref{lem:cell} gives the profiles, and
$|r'|\le C\rho_i/d_i\le C a$.

\par\noindent\textbf{Step 2. The height along each arc.}
All node values tend to zero at the accumulation point and the
pieces of $r$ fit continuously. The uniform derivative bound
gives a Lipschitz primitive on the closed arc. The integrated
coordinates on consecutive cells agree at each node, and summing
the integral equations up to the limit gives the exact solution
from rest. Inside a cell the errors in $h,y,x$ are bounded by
$C t_i^{26},C t_i^{38},C t_i^{82}$, respectively. These estimates
use the forcing bounds $O(t_i^{14})$ and $O(t_i^{70})$ together
with \eqref{eq:access} and the matched starting data.
In the scaling \eqref{eq:scaling} the errors are therefore
$O(a^4),O(a^8),O(a^4)$. All scaled variables are bounded and
\[
     H=O(a^{3/2}),\qquad D_0=O(a^4)\quad(k>0).
\]
Here the estimate on $H$ follows from \eqref{eq:access}.
The absolute value of the right side in \eqref{eq:scaledheight}
is $O(a^8)$, since
\[
 -436+316\cdot\tfrac32=38,\qquad
 -3280+11\cdot300=20,\qquad -24+8\cdot4=8 .
\]
The length $a^{1/2}$ gives the claimed height estimate.

\par\noindent\textbf{Step 3. Dependence on the scale.}
Each fixed finite set of cells varies continuously in $L^1$
for the differentiated primitives, by Lemma~\ref{lem:cell} and
continuity of translation and positive dilation in $L^1(\R)$.
The latter follows by approximation by continuous functions of
compact support. For $L_a$ bounded above by a small fixed $L$,
the $t_i$ are bounded by the iterates of $t\mapsto t-t^{12}$
from $L$, since this map is increasing near zero. The omitted
tail thus has uniformly vanishing $L^1$ norm by the derivative
bound. Reflection of the terminal arc and translation for
concatenation preserve continuity.
\end{proof}

\subsection{The error after returning to the base}
Combining Proposition~\ref{prop:arcs} with Lemma~\ref{lem:central}
gives model base loops satisfying
\begin{equation}\label{eq:raw}
  |r|\le C a^7,\quad \|\dot r\|_\infty\le C a,\quad
  \text{duration}\le C a^{1/2},\qquad
             -C a^q\le z_{\rm end}\le-c a^q .
\end{equation}
Every component is $O(a^7)$ by \eqref{eq:modelerr}. Prescribe the
same primitive in \eqref{eq:straight}. Since $7\cdot581=4067$,
the endpoint error is $O(a^{4067})$. Thus \eqref{eq:raw} holds
with changed constants and the base endpoint is $O(a^{4067})$,
with $r=0$ exactly. The feedback term $-\mathcal R_r(w)$ in
the control is also $O(a^{4067})$. When $q=4052$ the integrated
primitives converge uniformly under changes of scale. Continuous
dependence for the transverse equation therefore gives $L^1$
continuity also for the actual controls of varying duration.

\section{Filling a ball and selecting controls}\label{sec:inversion}

The scale in \eqref{eq:raw} gives a negative endpoint, with
a small error in the base for perturbed fields. As in
Section~\ref{sec:sign-upper}, we match its actual height to a
positive correction and invert for all terminal coordinates
simultaneously. This will prove Theorems~\ref{thm:family}
and~\ref{thm:five}. We give the correction also for the
modifications in Section~\ref{sec:integrability}, where the
leading positive height term changes.

\subsection{Two scalings for the correction}
In the first case use Definition~\ref{def:family} with
$\ord g\ge300$. In the second use the exact polynomial
\eqref{eq:prototype} with $r^{580}$ replaced by zero or by
$-r^E$, $E=580$ or $E\ge708$ even. Write $t=\tau s$ on the
correction, $0\le s\le1$, and divide the coordinates by powers
of $\tau$ with the exponents below. The last column gives
the limiting height velocity.
\begin{equation}\label{eq:correction}
\begin{array}{lccccc@{\qquad}c}
 \toprule
 \text{System}&r&h&y&x&z& z'_{\rm lim}\\ \midrule
 \text{Definition~\ref{def:family}, }\ord g\ge300
       &2&3&4&11&1161&r^{580}\\
 \text{replacements in Theorem~\ref{thm:cost}}
       &3&4&5&16&1595&h^{316}r^{110}\\
 \bottomrule
\end{array}
\end{equation}
In both rows the limiting base equations, in variables denoted for
the moment by the same letters, are $h'=r$, $y'=h$, $x'=r^5$ with
$r$ prescribed and primes denoting derivatives in $s$.

In the first row the new weight of each monomial in $r,h,y$
is at least $2/7$ times the old one. Thus $F$ has new weight at
least $110$, and $\Phi-r^5$ has weight greater than $10$.
The three coefficients $h^{316},g(y),D^8$ have respective
weight bounds $948,1200,968$. Adding $220$ gives more than
$1160$ in every case. The negative term has weight $1350$ and
the order-$581$ transverse remainders have weight at least
$1162$. In the second row $Q_*$ has leading term $r^{55}$ of
weight $165$, $D$ has weight $176$, and
\[
 316\cdot4+2\cdot165=1594
       <\min(8\cdot176+2\cdot165,\ 450\cdot4,\ 580\cdot3).
\]
Also $h^4$ has weight $16>15$. Thus on bounded sets the scaled
equations extend analytically to $\tau=0$ in either case.

The same finite-dimensional inverse works in either row.
It allows perturbations of both the starting point and the
target in the scaled coordinates.

\begin{lemma}\label{lem:inverse}
Use either row of \eqref{eq:correction}, and write $d_r,d_z$ for
its first and last weights. Let $H_+>0$ be the limiting final height
from zero with primitive $\phi$ in \eqref{eq:bump}. There are
neighborhoods of $-H_+e_z$ and $0$ in scaled variables such that,
for every small $\tau>0$, any initial point in the first can be
steered exactly to any point in the second in physical time $\tau$.
The control has amplitude at most $C\tau^{d_r-1}$. It depends
continuously in $L^1$ after extension by zero on the data and
on $\tau>0$.
\end{lemma}
\begin{proof}
In the limiting system, $\phi$ returns the base to zero by
\eqref{eq:moments}. The limiting height integral is positive in
both rows. In the second, both $\phi$ and its first primitive are
positive inside the first bump. Thus the limiting motion from
$-H_+e_z$ ends at zero.

To vary the primitive add the initial scaled $r$ times $1-s$
and allow the directions of Lemma~\ref{lem:cell}, the direction
$s$, and the direction $\phi$. The first directions give an
isomorphism onto the final $h,y,x$ coordinates with $r(1)$
fixed. The direction $s$ changes $r(1)$ with derivative one.
Dilation of $\phi$ leaves the limiting base endpoint zero
and has height derivative $580H_+$ or $426H_+$, respectively.
This gives full rank, with $x$ omitted in dimension four.

The scaled endpoint on this finite-dimensional family is $C^1$
through $\tau=0$, by the convergent expansions just proved and
differentiation of the integral equation along the bounded limiting
trajectory. The implicit function theorem gives the required
neighborhoods and continuous coefficients. The normalized primitives
are bounded in $C^1$. Rescaling and, in \eqref{eq:straight},
subtracting $\mathcal R_r(w)$ give the amplitude estimate.
Continuity follows by the same time changes as in
Proposition~\ref{prop:arcs}.
\end{proof}

For an endpoint $w^-$ of height $z^-<0$ just before correction,
choose
\begin{equation}\label{eq:tau}
                       \tau=(-z^-/H_+)^{1/d_z}.
\end{equation}
If its base coordinates are $o(\tau^{d_i})$ for the respective
weights $d_i$, the rescaled starting point tends to $-H_+e_z$.
Since $d_z$ is the largest weight, Lemma~\ref{lem:inverse}
gives every target of norm at most $c|z^-|$ for uniform small
$c>0$. This only requires the actual value $z^-$ and avoids
inverting the height as a function of scale.

\subsection{Discrete and continuous choices of the scale}
The two cases of Lemma~\ref{lem:central} permit the same
pointwise guarantee. Only the second gives a continuously
varying scale, and we have seen in Section~\ref{sec:count}
why the distinction is necessary.

\begin{proof}[Proof of Theorem~\ref{thm:family}]
\textbf{(1).} For sufficiently small $T$ the crossing argument
in Section~\ref{sec:est} excludes the open negative $z$-axis
for reversed controls with $\|u\|_1\le T$.

\par\noindent\textbf{(2).}
For $\ord g\ge300$ use \eqref{eq:raw} in \eqref{eq:straight}
and the first row of \eqref{eq:correction}. Then
$\tau\asymp a^{q/1161}$ by \eqref{eq:tau}. The base error
$O(a^{4067})$ is $o(a^q)$, so the correction reaches every
target of norm at most $c a^q$. Its duration and amplitude are
$O(\tau)$, with $q/1161>1$. The map $\Psi$ and its inverse are
locally Lipschitz, so we obtain the same conclusion in the original
coordinates with a smaller $c$.

The complete duration is at most $C a^{1/2}$ and the amplitude
at most $C a$. Choose $a\asymp T^2$ so both are at most $T$.
In the discrete case take the least odd integer above
$C'T^{-2}$ with $C'$ large, using $c_1/N\le a_N\le c_2/N$.
In the continuous case take $a=c'T^2$ with $c'$ small.
Since $2q\le8104$, initial waiting and reversal give
\eqref{eq:ball}. For $k>0$ and $M\ne0$ a based choice on the
negative $z$-axis would violate \eqref{eq:oddgap} at the
scales \eqref{eq:excluded}, as proved in Section~\ref{sec:count}.

\par\noindent\textbf{(3).}
Here $q=4052$. For an original target $w_*\ne0$ take
$a=C_1|w_*|^{1/q}$ for $C_1$ large enough to include the target
in the preceding ball. All parts of the construction depend
continuously on $a>0$ and the terminal data, in $L^1$ after
extension. In particular the choice of terminal phase in
Lemma~\ref{lem:central} uses one fixed local implicit function.
The duration of the concatenation is continuous as well.
After shrinking the neighborhood for each $T$, initial waiting
and reversal give a continuous choice off zero. At zero set it
equal to zero. The bounds $C a$ and $C a^{1/2}$ on amplitude
and duration prove continuity at zero and the two claimed rates.
The computation of $M$ was completed in Section~\ref{sec:polar}.
\end{proof}

We now specialize to the counterexample of the introduction.

\begin{proof}[Proof of Theorem~\ref{thm:five}]
In \eqref{eq:family} take $Q=Q_*$, $F=Q$, $k=1$, $g=0$ and
$\Phi=r^5+h^4$. By \eqref{eq:plane},
$M=\int_0^P H_0^4\ud s>0$, so Theorem~\ref{thm:family}(2)
applies to all the specified jets.
\end{proof}

For this example $l_1=l_2=0$, so $\chi=0$ in \eqref{eq:oddgap}.
At an exact central motion with $N$ odd we can use
$a=2/(NM)$, start at $(H,Y,X)=(0,-1,-1)$, and end at
$(0,1,1)$. Thus the half-period count in the necessary
condition has the same leading constant as in the construction.

\section{When the cost of a continuous choice changes}\label{sec:integrability}

The term $r^{580}$ in \eqref{eq:prototype} absorbed the errors
of the fields in \eqref{eq:heightineq}. We now remove it or
give a pure power the opposite sign. The oscillatory motions
still reach a ball with small amplitude. With a negative coefficient on an even
power one can also lower the height by a single pulse. Its
duration determines the cost of a continuous choice.

\begin{main}\label{thm:cost}
In \eqref{eq:prototype} replace $r^{580}$ in $L_+$ by $0$, or by
$-r^E$ where $E=580$ or $E\ge708$ is even. Keep the same sign
of the null drift $f_0=-\cD$ for the resulting vector $\cD$ and keep
$f_1=e_r$. All these systems satisfy \eqref{eq:ball}.
\begin{enumerate}
\item With the zero replacement the exclusion on $-\lambda e_z$
in Theorem~\ref{thm:five} still holds. With $-r^{580}$ one has
$\mathsf S_\infty$.
\item With $-r^E$ for even $E\ge708$ one has
\begin{equation}\label{eq:pstar}
 \Sp\quad\Longleftrightarrow\quad
          1\le p<p_E,\qquad p_E=1+\frac{88}{E-638}.
\end{equation}
At $p=p_E$ there is a based $L^1$-continuous choice with bounded
$L^{p_E}$ norm at every horizon. No such choice has vanishing
$L^{p_E}$ norm even on the negative $z$ ray. For $p>p_E$ every
based $L^1$-continuous choice on that ray has unbounded $L^p$ cost
near zero at every horizon.
\end{enumerate}
\end{main}

At the positive prototype $580$ is therefore the least jet
order guaranteeing failure of $\Sel$, even among systems with
\eqref{eq:ball}. The two signs of $r^{580}$ agree through
order $579$. At the zero replacement no finite jet guarantees
failure, since $E$ in \eqref{eq:pstar} can be arbitrarily large
and $p_E>1$. Section~\ref{sec:power} gives a sufficient jet
for the different property of admitting a choice with power
bounds. For tests of ordinary controllability with a fixed
control set see \cite[Theorem~1.1]{LuFour}.

The distinction between pointwise costs and the cost of a choice
is important here. For the two-input example of Agrachev and Lee
\cite[Proposition 2.1, p.~216]{AL}, the infimum of the quadratic
cost from zero in unit time stays bounded away from zero on an
open ray. Boarotto and Lerario
\cite[pp.~270--272, opening theorem and Example~1]{BL} discuss
this example in connection with lifting for endpoint maps.
Their fibration theorem assumes bracket generation by the
controlled fields, which fails for a single constant input
direction in dimension five. In Theorem~\ref{thm:cost} every
pointwise $L^p$ cost infimum tends to zero at the origin by
\eqref{eq:ball} and waiting. The threshold concerns the requirement
of making the choices continuously.

\subsection{The pointwise bound survives each replacement}
On the unchanged base loops \eqref{eq:raw} the absolute integral
of the terms changed in $L_+$ is $O(a^{4060+1/2})$, since
$|r|\le C a^7$ and $E\ge580$. Thus the height remains between
$-C a^{4051}$ and $-c a^{4051}$. The second row of
\eqref{eq:correction} applies with $\tau\asymp a^{4051/1595}$
and exactly zero starting base. Choosing the odd-index scale
$a_N\asymp T^2$ as in the proof of Theorem~\ref{thm:family}(2)
gives \eqref{eq:ball}.

With the zero replacement, a reversed motion from rest to
$-\eta e_z$, $\eta>0$, has $a>0$ and satisfies
$\int_0^T(h^{316}+D^8)Q_*^2\ud t\le\int_0^T h^{450}\ud t$.
Dividing by $a^{4050}$ gives \eqref{eq:costweak} for $g=0$, $k=1$.
The terminal base vanishes exactly, so \eqref{eq:terminal} holds.
Thus Proposition~\ref{prop:count} excludes a based choice on
this ray at any fixed horizon by the intermediate value argument
at \eqref{eq:excluded}.

\subsection{A pulse with continuously variable size}
For the negative replacements prescribe one pulse of primitive
size $b>0$ followed by the positive correction. Use duration
$L_b=c_0 b^d$ with
\begin{equation}\label{eq:pulsetime}
 d=\tfrac12\quad(E=580),\qquad
 d=\frac{E-550}{88}>1\quad(E\ge708).
\end{equation}
Take $0<c_0\le1$, to be fixed below. Write
$r(t)=b\,\psi(t/L_b)$ with zero values at both ends.
In unit time the scales of $h,y,x$ are $bL_b,bL_b^2,b^5L_b$.
The normalized $x$ velocity is
\[
        \psi^5+b^{-1}L_b^4\left(\int_0^s\psi(v)\ud v\right)^4 .
\]
The coefficient $b^{-1}L_b^4$ tends to zero.
By Lemma~\ref{lem:cell}, there are profiles converging in $C^1$
to $\phi$ and depending continuously on $b$ that close the
three base coordinates exactly. The profiles are uniformly bounded
for $0<c_0\le1$ and small $b$.

Since $d\ge1/2$, these scales give
\[
 |Q_*|\le C b^{55},\qquad
 |D|\le C c_0^{11} b^{55+11d}.
\]
For the first estimate the other exponents in $Q_*$ are
$43+42d$ and $35+70d$, both greater than $55$.
For the second, $37+74d>55+11d$. Consequently
\begin{equation}\label{eq:costcomp}
 h^{316}Q_*^2\le C b^{426+316d},\qquad
 D^8 Q_*^2\le C c_0^{88} b^{550+88d}.
\end{equation}
When $E=580$, the exponents are $584$ and $594$.
For $E\ge708$ the first exceeds $E$ and the second equals $E$.
In both cases $450(1+d)>E$.
The average of $r^E$ is at least $c_1 b^E$ by the positive even
moment of $\phi$. Choosing $c_0$ small and then $b$ small yields
\begin{equation}\label{eq:powerpulse}
       -z_{\rm end}\asymp b^{E+d},\qquad
       \|u\|_p\le C b L_b^{1/p-1}
             = C' b^{1-d(1-1/p)} .
\end{equation}
All constants may depend on $E$ and the fixed $c_0$.

For $w_*\ne0$ take $b=C_2|w_*|^{1/(E+d)}$ with $C_2$
sufficiently large. By \eqref{eq:tau} and the second row of
\eqref{eq:correction}, the correction varies continuously
in the nonzero data and has vanishing amplitude. Both durations
tend to zero. Waiting and reversal give a based $L^1$-continuous
choice at every fixed $T$. In \eqref{eq:powerpulse} even the
amplitude tends to zero for $E=580$. For $E\ge708$ the exponent
is positive below $p=d/(d-1)=p_E$ and zero at equality.
For subcritical finite $p$ the choices are also continuous in
$L^p$, by translation and dilation of the profiles.

\subsection{The cost of a choice on the negative height axis}
To apply Proposition~\ref{prop:count} on this axis, we need
\eqref{eq:costweak} despite the negative term $-r^E$.
For even $E\ge708$ and small $a>0$, on $|r|>a^{4050/E}/2$
the derivative of $x-\sgn(y)|y|^{37/11}$ has the sign of $r$
and magnitude at least $c|r|^5$ by \eqref{eq:dom}. For $p\ge p_E$,
the $L^p$ bound gives a minimum length for a component of
$\{|r|>R/2\}$ reaching level $R\ge a^{4050/E}$. Pairing its two
halves will bound the integral of $D^8Q_*^2$ from below
independently of the number of changes of sign.

\begin{lemma}\label{lem:dyadic}
Let $E\ge708$ be even, $p_E\le p\le\infty$,
$\nu=1-1/p$, and fix $T>0$. For any motion of the polynomial
base from rest with $B_p=\|u\|_p<\infty$, $a>0$ as in
\eqref{eq:peak} sufficiently small, and $b=\|r\|_\infty$, one has
\begin{equation}\label{eq:dyadic}
 \int_0^T |r|^E\ud t
 \le T a^{4050}
   +C_{T,E,p} B_p^{88/\nu} b^{E-550-88/\nu}
                              \int_0^T D^8 Q_*^2\ud t .
\end{equation}
\end{lemma}
\begin{proof}
Put $R_*=a^{4050/E}$. Below $R_*$ the first term on the right
suffices. On $|r|>R_*/2$ we have
\begin{equation}\label{eq:dom}
 |Q_*|\ge c |r|^{55},\qquad
 \sgn(r)\frac{\ud}{\ud t}\big(x-\zeta(y)\big)\ge c |r|^5,
 \qquad \zeta(y)=\sgn(y)|y|^{37/11}.
\end{equation}
Indeed $|h|\le H_* a^9$ and $|y|\le T H_* a^9$.
The two terms $r^{55}$ and $rh^{42}$ have the same sign.
The remaining term $y^{35}$ is $O_T(a^{315})$.
In the second inequality $\dot x=r^5+h^4$,
$h^4=O(a^{36})$, and $|\zeta'(y)h|\le C_T a^{333/11}$.
Both estimates follow since
\[
      55\cdot4050/E<315,\qquad 5\cdot4050/E<333/11<36 .
\]
Also $|D|\ge2^{-10}|x-\zeta(y)|^{11}$, by the odd power
inequality $|s^{11}-t^{11}|\ge2^{-10}|s-t|^{11}$.
For opposite signs the latter follows by convexity, and for
equal signs by the binomial theorem.

At a dyadic level $R=2^jR_*$, $j\ge0$, $R\le b$, use each
component $I$ of $\{|r|>R/2\}$ meeting $\{|r|\ge R\}$. Its
length $l$ satisfies
\begin{equation}\label{eq:componentlength}
                          l\ge (R/(2B_p))^{1/\nu}.
\end{equation}
Indeed $r(0)=0$, and from the left endpoint the change of $r$ is
bounded by $B_p l^\nu$. On $I$ the sign of $r$ is fixed.
By \eqref{eq:dom}, two points in $I$ at distance $l/2$ give
values of $x-\zeta(y)$ differing by at least $c R^5 l$.
The larger absolute value is at least half this difference.
Pairing the two halves of $I$ by translation therefore gives
\begin{equation}\label{eq:Dlower}
                    \int_I D^8\ud t\ge c R^{440}l^{89}.
\end{equation}
Figure~\ref{fig:shell} illustrates the use of the entire component.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
 \begin{scope}[shift={(.4,0)},x=.91cm,y=1.02cm]
  \fill[curve!10] (0,1) rectangle (6.2,2);
  \foreach \y/\t in {.5/{R/2},1/{R},2/{2R}}{
    \draw[guide,dashed] (0,\y) node[left]{$\t$}--(6.2,\y);}
  \draw[guide,->] (0,0)--(6.45,0) node[right]{$t$};
  \draw[guide,->] (0,0)--(0,2.72)node[above]{$|r|$};
  \draw[curve,very thick] (0,0)--(.78,.5)--(1.8,1.7)--(2.65,.74)--(3.85,2.42)--(5.66,.5)--(6.2,.28);
  \foreach \x in {.78,5.66} \draw[phase,densely dotted,thick] (\x,-.18)--(\x,.5);
  \draw[phase,<->] (.78,-.18)--(5.66,-.18) node[midway,fill=white,inner sep=1pt]{$l$};
 \end{scope}
 \begin{scope}[shift={(8.0,0)},x=.94cm]
  \draw[guide,->] (-.26,1.15)--(5.34,1.15) node[right]{$t$};
  \draw[guide,->] (0,-.1)--(0,2.69);
  \node[anchor=west] at (0,2.95) {$\sgn(r)(x-\zeta(y))$};
  \draw[curve,very thick] (0,0)--(1,.38)--(3.44,1.80)--(4.88,2.46);
  \draw[phase,dashed] (1,.38)--(1,2.48) (3.44,1.80)--(3.44,2.48);
  \draw[phase,<->] (1,2.43)--(3.44,2.43)node[midway,fill=white,inner sep=1pt]{$l/2$};
  \draw[guide,densely dotted] (1,.38)--(4.5,.38) (3.44,1.80)--(4.5,1.80);
  \fill[phase] (1,.38)circle(1.9pt) (3.44,1.80)circle(1.9pt);
  \draw[phase,<->] (4.35,.38)--(4.35,1.80);
  \node[anchor=west,fill=white,inner sep=1pt] at (4.49,1.47) {$\ge c R^5 l$};
 \end{scope}
\end{tikzpicture}
\caption{Schematic for \eqref{eq:Dlower}. The strip on the left
can meet one component several times. The right panel pairs two
points half a component length apart.}
\label{fig:shell}
\end{figure}

By \eqref{eq:componentlength} and \eqref{eq:Dlower},
\begin{align*}
 \int_{I\cap\{R\le |r|<2R\}} |r|^E\ud t
 &\le (2R)^E l\\
 &\le C B_p^{88/\nu} R^{E-550-88/\nu} R^{110}\int_I D^8\ud t .
\end{align*}
Since $E-550-88/\nu\ge0$, we may bound that power of $R$
by the corresponding power of $b$. At each time the sum of
$R^{110}$ over the components counted at that time is at most
$\sum_{R<2|r|}R^{110}\le C |r|^{110}$ by the geometric sequence
of levels. Summing the shell bounds and using
$|r|^{110}\le C Q_*^2$ from \eqref{eq:dom} on these components
proves \eqref{eq:dyadic}.
\end{proof}

The power of $b$ in \eqref{eq:dyadic} vanishes at the critical
exponent. This accounts for the different cost hypotheses in
the two exclusions.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:cost}]
\textbf{(1).} The zero replacement satisfies the hypotheses of
Proposition~\ref{prop:count} on the open negative axis by
\eqref{eq:terminal} and \eqref{eq:costweak} as verified for this
replacement. For $-r^{580}$ the pulse \eqref{eq:powerpulse} at
$E=580$ and Lemma~\ref{lem:inverse} give $\mathsf S_\infty$.

\par\noindent\textbf{(2).} The pulse construction gives the choices
below and at $p_E$. Suppose a based choice on the negative ray had
vanishing $L^{p_E}$ norm, or locally bounded $L^p$ norm with
$p>p_E$. Upon reversal, $b\le\|u\|_1\to0$ and $a\to0$.
The coefficient of the last integral in \eqref{eq:dyadic} tends
to zero, at equality by the cost limit and above it by the strict
positivity of $E-550-88/\nu$. Since the terminal height is negative,
absorption gives
\[
   \int_0^T (h^{316}+\tfrac12 D^8)Q_*^2\ud t
       \le T a^{4050}+\int_0^T h^{450}\ud t
       \le C_T a^{4050}.
\]
This implies \eqref{eq:costweak}. For every positive ray
parameter we have $a>0$ and the zero terminal base gives
\eqref{eq:terminal}. Now \eqref{eq:oddgap} contradicts the
continuity of the peak as at \eqref{eq:excluded}.
This proves all the exclusions.
\end{proof}

\subsection{Additional states driven by the same input}
Projection preserves the obstruction for extra coordinates
that do not affect the first five equations. To keep exact
steering we choose odd powers of the primitive whose integrals
vanish on each central half period.

\begin{corollary}\label{cor:higher}
Let $\cJ$ be a nonempty finite set of odd integers $j\ge3$
excluding $5$. Put
\[
 m_*=\max\cJ,\qquad J_*=\max(580,m_*),\qquad
 \kappa=\max\left(1,\frac{2m_*+1}{1161},\frac{3m_*+1}{1595}\right).
\]
Adjoin the equations $\dot v_j=-r^j$, $j\in\cJ$, to the
null systems of Theorems~\ref{thm:five} and~\ref{thm:cost}.
Their conclusions hold with exponent $8104\kappa$ in
\eqref{eq:ball} and with matching $J_*$-jets in
Theorem~\ref{thm:five}. In particular the original exponent
and jet order work for $\cJ=\{3\}$ and $\{3,7\}$.
Hence there are counterexamples in every dimension $n\ge5$.
\end{corollary}
\begin{proof}
We check first the transfer of the obstruction, then the
enlarged moments and the weights of the correction.

\par\noindent\textbf{Step 1. Exclusions.}
Reversal gives $\dot v_j=r^j$. For the exact models, a based
choice on the enlarged system restricts to one on the original
system by setting the added initial coordinates to zero. This transfers
all exclusions. For the matching jets of Theorem~\ref{thm:five},
take the reversed endpoint $-\eta e_z$, $\eta>0$, with all
added coordinates zero. Equations \eqref{eq:straight} and
\eqref{eq:modelerr} apply in the larger space with $581$
replaced by $J_*+1$. Again $a>0$ by uniqueness for $r=0$.
Since $J_*\ge580$, the same absorption
gives \eqref{eq:heightineq} and hence \eqref{eq:costweak}.
The zero terminal base and \eqref{eq:modelerr} then give
\eqref{eq:terminal} in the first five model coordinates.
Thus Proposition~\ref{prop:count} still applies.

\par\noindent\textbf{Step 2. Returning the additional coordinates to zero.}
Enlarge \eqref{eq:moments} by $\int_0^1\psi^j$ for
$j\in\cJ$. These moments vanish at $\phi$. The functions
$1,1-s,5\phi^4$ together with $j\phi^{j-1}$ are linearly
independent. Evaluation at the two endpoints first removes
the affine part of any relation. The remaining polynomial vanishes
on the range of the first bump and has distinct powers.
The same weighted Gram matrix argument proves Lemma~\ref{lem:cell}
for the enlarged map.

Prescribe zero additional moments in every connecting cell and
in the pulse used in \eqref{eq:powerpulse}. The height estimates are unchanged.
On the central arcs of the prototype, $r_0(1-\theta)=-r_0(\theta)$
and antiperiodicity give zero additional moments on each complete
half period. Thus all extra base endpoints vanish exactly in the
model. In the jet perturbations the base error before correction
is $O(a^{7(J_*+1)})$ by \eqref{eq:modelerr}.

\par\noindent\textbf{Step 3. The larger terminal map.}
Add weights $2j+1$ and $3j+1$ respectively to the two rows
of \eqref{eq:correction}. The new limiting equations are $v_j'=r^j$.
In the first row all remainders have weight at least $2(J_*+1)$,
greater than every endpoint weight in that row. Moreover
\[
 7(J_*+1)>\frac{4051}{1161}(2J_*+1)
\]
so even the largest first-row weight admits the stated base error
when $\tau\asymp a^{4051/1161}$. Lemma~\ref{lem:inverse} applies
by the enlarged moments and the same height dilation. Each weight
is at most $\kappa d_z$ in its row. Hence \eqref{eq:tau} gives
every target of norm at most $c|z^-|^\kappa$.
This proves the ball estimate since $a\asymp T^2$ and
$|z^-|\asymp a^{4051}$ for the oscillatory construction.
For the continuous choices from \eqref{eq:powerpulse} take
$b=C|w_*|^{1/(\kappa(E+d))}$ with $C$ sufficiently large.
The signs of the cost exponents in $b$ are unchanged.
\end{proof}

\section{Regular returns for several inputs}\label{sec:rank}

The ball estimate \eqref{eq:ball} already implies the existence
of continuous local choices at each fixed time if we leave the
control at the equilibrium free. What distinguishes these choices
from those required in \eqref{eq:selection}? We return to \eqref{eq:system} with
$m\ge1$ inputs, $C^1$ fields and any fixed $1\le p\le\infty$.
We use the original drift $f_0$ and write $y$ for the initial
state and $x(t)$ for its trajectory.

A \emph{return} is a control $b$ with $E_T(b)=0$. A control is
\emph{regular} if $D E_T(b):L^1(0,T;\R^m)\to\R^n$ is onto.
A regular return yields a local choice through $b$ by the
return method \cite[\S1, (1.3)--(1.4)]{Return}. In fact the
pointwise hypothesis already supplies these returns.

\begin{main}\label{thm:point}
For \eqref{eq:system} with $C^1$ fields, $\Np$ is equivalent to the
existence, for every $T,\eta>0$, of a regular return at time $T$
with $\|b\|_p<\eta$. Under $\Np$ there is, for each $T,\eta$, a
continuous local null-control choice of cost less than $\eta$,
with no prescribed value at zero.
\end{main}

For real analytic fields and one scalar input, Lu
\cite[(1.1), Definition~1.1 and Lemma~9.1]{LuLie} constructs
regular returns with smooth compactly supported controls under
the following forward controllability assumption. For every
integer $k\ge0$ and every $T,\rho>0$, a neighborhood of zero
is reachable from zero at time $T$ by controls
$u\in W^{k,\infty}_0(0,T)$ with
$\sum_{j=0}^k\|u^{(j)}\|_\infty\le\rho$.
The return controls can be taken arbitrarily small in each
prescribed norm of this form.

We prove Theorem~\ref{thm:point} directly for $C^1$ fields with
any number of inputs. We vary the control on a fixed time
interval to compute the rank. In Lemma~\ref{lem:rank} we varied
the lengths of arcs.

\subsection{Estimates uniform in the horizon}
Work in a closed ball about zero in the domain of the fields.
For $T\le H$, $\|u\|_1\le H$, and $H,|y|$ sufficiently small,
the integral equation maps the corresponding ball of continuous
paths into itself, with Lipschitz constant at most $C(T+\|u\|_1)$.
This contraction keeps the solution in the interior. Since
$f_0(0)=0$, for two such data pairs we have
\begin{equation}\label{eq:flow}
 \|x\|_\infty\le C(|y|+\|u\|_1),\qquad
 \|x-\tilde x\|_\infty\le C(|y-\tilde y|+\|u-\tilde u\|_1)
\end{equation}
and, by integration of the difference with the same control,
\begin{equation}\label{eq:additive}
 |\cE_T(y,u)-\cE_T(\tilde y,u)-(y-\tilde y)|
       \le C(T+\|u\|_1)|y-\tilde y|.
\end{equation}
For $T\le1$ we use $\|u\|_1\le T^{1-1/p}\|u\|_p\le\|u\|_p$.

Let $\Phi(t,s)$ solve the linearized state equation from the identity
at $s$, with coefficient
\[
 A(t)=Df_0(x(t))+\sum_i u_i(t)Df_i(x(t)).
\]
Solving also backwards gives $\Phi(t,s)^{-1}=\Phi(s,t)$.
The integral equation and Gronwall's inequality yield
$\|\Phi(t,s)-I\|\le C(T+\|u\|_1)$. The endpoint is $C^1$ on
an open neighborhood of the small data in $\R^n\times L^1$, with
\begin{equation}\label{eq:derivative}
 D_y\cE_T(y,u)=\Phi(T,0),\qquad
 D_u\cE_T(y,u)v=\sum_{i=1}^m\int_0^T
          \Phi(T,t) f_i(x(t))v_i(t)\dt .
\end{equation}
Indeed let $\delta=|\Delta y|+\|\Delta u\|_1$ and let $\omega$
be a common modulus of continuity for the first derivatives on
the ball. Subtracting the linearized equation leaves an
integrated remainder bounded by
\[
 C(T+\|u\|_1)\delta\,\omega(C\delta)+C\delta^2.
\]
The first term follows by expanding the fields along the
state increment in \eqref{eq:flow}. Terms with $\Delta u$ account
for the second. Gronwall's inequality gives
the Fr\'echet derivative \eqref{eq:derivative}. The $L^1$
change in $A$ is at most $C(\delta+\omega(C\delta))$.
Subtracting the evolution equations gives the same bound,
up to a constant, for the uniform change in $\Phi$. The two
derivatives in \eqref{eq:derivative} thus have a common
modulus independent of $T\le H$, linear for $C^2$ fields.
Near any existing trajectory the same differentiability follows
by dividing the interval into finitely many pieces of small
duration and small integral cost, using compact balls in the
domain and composing the local maps.

\subsection{Why the derivative also contains the drift}
The derivative in \eqref{eq:derivative} displays only the
controlled fields. To use invariance of a patch of endpoints
we also need tangency of the drift. On a trajectory from zero
the transported fields
\[
              K_i(t)=\Phi(T,t)f_i(x(t)),\qquad 0\le i\le m ,
\]
are absolutely continuous. The image $S$ of $D E_T(u)$ is precisely
the span of $K_i(t)$ for $i\ge1$, $0\le t\le T$. Indeed
\eqref{eq:derivative} gives one inclusion. Smooth bumps of integral
one supported inside $(0,T)$ and concentrating at $t$ give the
other since the image is finite dimensional. The same image is
obtained using only directions in $\sm(0,T;\R^m)$.

\begin{lemma}\label{lem:drift}
For every such motion, $f_i(E_T(u))\in S$ for $0\le i\le m$.
\end{lemma}
\begin{proof}
The assertion for $i\ge1$ follows at $t=T$. Write $u_0=1$.
For almost every $t$,
\[
 K_i'=\Phi(T,t)(Df_i(x)\dot x-A f_i(x)),\qquad
   \sum_{i=0}^m u_i K_i'=\Phi(T,t)(A\dot x-A\dot x)=0 .
\]
Since $K_i'\in S$ almost everywhere for $i\ge1$, also $K_0'\in S$
almost everywhere. The cancellation is pointwise. Only $K_0'$ needs
to be integrated, so products of two $L^1$ controls require no
integrability assumption. Now $K_0(0)=0$ and $K_0(T)=f_0(E_T(u))$.
\end{proof}

\subsection{Closing a motion of maximal rank}
We close a motion by a short terminal control. Its state
derivative transports all the independent variations of the
prefix. At maximal rank this gives a patch through zero whose
dimension cannot be smaller than $n$.

\begin{proof}[Proof of Theorem~\ref{thm:point}]
\textbf{From $\Np$ to regular returns.}
The maximal rank of $D E_t(u)$ over $0<t<h$, $\|u\|_p<h$
is integer valued and monotone in $h$. Hence it is constant,
say $r$, at all sufficiently small $h$. Fix one such $h$.
Choose a motion of rank $r$ with time and cost below $h/3$
whose endpoint is in the null neighborhood for time $h/3$.
This is possible by stabilization of the rank and \eqref{eq:flow}.
Append a null control of cost at most $h/3$. The resulting
return $b$ has time $t_0<h$ and cost less than $h$. Its rank
is at least $r$ by invertibility of the state derivative of
the suffix, hence equal to $r$.

Choose $r$ smooth directions with independent endpoint variations
at $b$. On a small open ball of coefficients the controls still have
cost below $h$. A projection onto $r$ coordinates of their endpoints
has invertible derivative at the center. By the inverse function
theorem, after restriction the endpoints form a $C^1$ graph $M$
through zero. The tangent space at every point equals the full
image of the control derivative, since the slice has rank $r$ and
the rank bound still applies. Lemma~\ref{lem:drift} gives tangency
of all fields on $M$.

If $r<n$, all short motions from zero for
$-f_0+\sum u_i f_i$ with $\|u\|_p\le t$ in time $t$ stay on $M$.
Indeed in the graph coordinates the projected fields composed
with the graph are $C^1$. Their solutions stay in a smaller chart
for $t$ small by the bound $C(t+\|u\|_1)$ on the displacement.
Tangency implies that their lifts solve the full equation, so
uniqueness proves the assertion. For $r=0$ the fields all vanish at
zero and the same conclusion holds. Reversing the null trajectories
in $\Np$ by the isometry $u(t)\mapsto-u(T-t)$ would give an open
neighborhood in $M$, which is impossible. Thus $r=n$. Waiting at rest
extends the return to any prescribed $T$, preserving rank by
\eqref{eq:derivative}. We can take $h<\min(T,\eta)$.

\par\noindent\textbf{Local choices and the converse.}
At a regular return of cost less than $\eta$ take $n$ smooth
directions with independent images. The implicit function
theorem in the initial state and their coefficients gives a
$C^1$ choice through the return. Shrinking its domain keeps
the cost below $\eta$. Taking $\eta=T$ proves $\Np$.
\end{proof}

Fixing the initial state at zero and varying the target in
the same argument gives a choice from rest. Thus $\Np$ is
unchanged by reversing the drift. This statement uses the
availability of such controls at every time. A particular
motion from zero reverses to a null motion for the opposite
drift.

\section{The component of zero among small returns}\label{sec:returns}

To impose $U_T(0)=0$ we must move the center of the local
choice to the zero control. At a small time $h$ consider
\begin{equation}\label{eq:fiber}
 \Bh=\{u\in L^p(0,h;\R^m):\|u\|_p\le h\},\qquad
 \Zh=\{u\in\Bh:E_h(u)=0\}.
\end{equation}
The topology remains that of $L^1$, including for $p=\infty$.
We will pass from connectedness to a path of regular returns
and, at the same time, improve the regularity of the choices.

\begin{main}\label{thm:path}
For \eqref{eq:system} with $C^1$ fields the following are equivalent.
\begin{enumerate}
\item $\Sp$ holds.
\item For every sufficiently small $h>0$ there is a continuous path
$c:[0,1]\to\Zh$ with $c(0)=0$ and $c(s)$ regular for $s>0$.
\item For every sufficiently small $h>0$ the connected component of
zero in $\Zh$ contains a regular return.
\item For every sufficiently small $h>0$ some regular $b\in\Zh$
satisfies
\begin{equation}\label{eq:barrier}
  \inf_{\substack{\gamma\in C([0,1],\Bh)\\
                   \gamma(0)=0,\ \gamma(1)=b}}
        \max_{0\le s\le1}|E_h(\gamma(s))|=0 .
\end{equation}
\end{enumerate}
The choices in \eqref{eq:selection} may then be made continuous in
$L^p$, with values in $\sm(0,T;\R^m)$. Away from zero they can be
taken $C^1$ into every $C^k$ space. They can reach zero and stay
there after a time tending to zero with $|w_*|$.
\end{main}

Even (4) suffices because we can correct the endpoint error
of a path on one interval while keeping a regular control on
an adjacent interval. We first prove a quantitative form in
which the last control of the path may depend on the accuracy.

\subsection{Approximate paths with a bound on inversion}
For $h$ small and $L\ge1$, consider the following condition. For
every $\delta>0$ there exist a continuous $\gamma:[0,1]\to\Bh$
and a linear $R:\R^n\to\sm(0,h;\R^m)$ such that
\begin{equation}\label{eq:test}
 \begin{gathered}
 \gamma(0)=0,\qquad \max_s |E_h(\gamma(s))|<\delta,\qquad
 \|R\|_{\R^n\to L^p}\le L,\\
            \|D E_h(\gamma(1))R-I\|<1/16 .
 \end{gathered}
\end{equation}
We can require $\gamma$ in \eqref{eq:test} to be a smooth path
in a finite-dimensional space of smooth compactly supported
controls. Start with a smaller error, sample on a fine partition
and approximate the samples in $L^1$ without increasing their
$p$-norms. Cut off near the ends and convolve the zero extension
with a nonnegative smooth kernel of integral one. This works
also for $p=\infty$, with the initial sample kept at zero.
Interpolate consecutive samples by convex combinations with a
smooth increasing scalar parameter flat at both ends.
Uniform continuity gives uniform approximation in $L^1$.
The strict inequalities persist by Section~\ref{sec:rank}
with the same $R$.

For a regular $b$ satisfying \eqref{eq:barrier} one can use
a fixed exact right inverse in smooth directions. In general
only its bound $L$ needs to be independent of $\delta$.

\begin{proposition}\label{prop:transfer}
Suppose that for every sufficiently small $h$ there is $L=L(h)$
for which \eqref{eq:test} holds at every accuracy. Then $\Sp$ and
all the additional conclusions of Theorem~\ref{thm:path} hold.
They can be realized by a single local choice on a fixed interval
$[0,H]$, restricted or extended by zero for any prescribed time
after shrinking its domain. If the fields are $C^2$ and
$L(h)\le C h^{-M}$ for some $M\ge0$, the cost and the time after
which the trajectory stays at zero can both be bounded by
$C'|w_*|^{1/(2M+1)}$.
\end{proposition}

\begin{proof}
We first transfer the correction between adjacent time intervals.
Next we choose radii of inversion independently of the path
accuracy. Finally we use the size of the initial state to choose
the intervals. All controls on subintervals are translated
there and extended by zero to $[0,H]$.

\smallskip
\noindent\textbf{Step 1. Adjacent intervals.}
Fix a small $H$ and let $h_j=2^{-j}H$, $j\ge1$.
The intervals $I_j=(h_j,2h_j)$ have length $h_j$. For each $j$
we use smooth data $\gamma_j,R_j$ from \eqref{eq:test} at $h_j$,
writing $b_j=\gamma_j(1)$, $L_j=L(h_j)$ and $\delta_j$ for the
accuracy. We specify all $\delta_j$ below before choosing the data.

For the pair $I_{j+1},I_j$, in that chronological order, vary a
control $a$ and a linear map $R$ through the following three stages,
each parametrized by $0\le s\le1$.
\begin{equation}\label{eq:stages}
\begin{array}{c|cc|c}
 & I_{j+1}& I_j & R\\ \hline
 1&\gamma_{j+1}(s)&b_j&R_j\\
 2&b_{j+1}&b_j&(1-s)R_j+sR_{j+1}\\
 3&b_{j+1}&\gamma_j(1-s)&R_{j+1}.
\end{array}
\end{equation}
Here $a$ is the sum of the two entries in its row, on their indicated
supports. We reparametrize each stage smoothly to be constant near
its ends and use $t\in[0,1]$ for the combined parameter.
Thus $a(t)$ and $R(t)$ go from $b_j,R_j$ to $b_{j+1},R_{j+1}$.
In Figure~\ref{fig:switch} the transfer of $R(t)v$ with both
uncorrected controls fixed takes place in stage~2 of
\eqref{eq:stages}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.75cm,font=\small,>=Stealth]
 \foreach \y/\name in {2/1,1/2,0/3}{
   \node[anchor=east] at (-.3,\y){Stage \name};
   \draw[guide] (0,\y-.36) rectangle (9,\y+.36);
   \draw[guide] (3,\y-.36)--(3,\y+.36);}
 \fill[curve!16] (.02,1.66) rectangle (2.98,2.34);
 \fill[curve!16] (3.02,-.34) rectangle (8.98,.34);
 \node[curve] at (1.5,2){$\gamma_{j+1}(s)$};
 \node[phase] at (6,2){$b_j+R_jv$};
 \node[phase] at (1.5,1){$b_{j+1}+sR_{j+1}v$};
 \node[phase] at (6,1){$b_j+(1-s)R_jv$};
 \node[phase] at (1.5,0){$b_{j+1}+R_{j+1}v$};
 \node[curve] at (6,0){$\gamma_j(1-s)$};
 \draw[guide,->] (-.15,-.68)--(9.5,-.68)node[right]{time};
 \foreach \x/\name in {0/{h_{j+1}},3/{h_j},9/{2h_j}}
    \draw[guide] (\x,-.61)--(\x,-.75)node[below]{$\name$};
 \node at (1.5,2.78){$I_{j+1}$};
 \node at (6,2.78){$I_j$};
\end{tikzpicture}
\caption{The correction moves from the later interval to the earlier
one while the uncorrected controls on the two intervals stay fixed.}\label{fig:switch}
\end{figure}

\noindent\textbf{Step 2. Uniform inversion on a pair.}
Put $B_j=\max(L_j,L_{j+1})$, $\Delta_j=\delta_j+\delta_{j+1}$ and
\[
                F_j(t,y,v)=\cE_H(y,a(t)+R(t)v).
\]
For $B_j|v|\le h_j$, $\|a+Rv\|_p\le 3h_j$. In particular all
estimates of Section~\ref{sec:rank} apply for $H$ sufficiently small,
decreasing $H$ relative to the fixed neighborhood in those estimates.
We have
\begin{equation}\label{eq:uniform}
\begin{aligned}
 |F_j(t,y,0)|&\le C(|y|+\Delta_j),\\
 \|D_vF_j(t,y,v)-I\|
 &\le 1/8+ C B_j\,\mu\big(C(|y|+\Delta_j+B_j|v|)\big),
\end{aligned}
\end{equation}
where $\mu$ is a nondecreasing modulus tending to zero at zero,
and $\mu(r)=r$ will do for $C^2$ fields, with a suitable $C$.

Each uncorrected interval from zero ends within $\delta_i$
of zero. Applying \eqref{eq:flow} successively gives the first
bound. For the second, whenever $R_i$ occurs, the uncorrected
control on its interval is $b_i$. The initial state on that
interval has size at most $C(|y|+\Delta_j+B_j|v|)$ by the same
estimates on the preceding intervals. The control on $I_i$
changes in $L^1$ by at most $B_j|v|$. Thus the change of its
derivative applied to $R_i$, relative to $D E_{h_i}(b_i)R_i$,
is bounded by the modulus term of \eqref{eq:uniform}. The state
derivative of the entire suffix, including waiting, is $I+O(H)$.
It multiplies a matrix already within $1/16$ of the identity
before adding the modulus error. Taking $H$ small gives $1/8$.
The middle stage uses a convex combination of the two estimates.
This avoids any requirement on $H B_j$.

Choose $\rho_j>0$ with $B_j\rho_j\le h_j$ and then $\eta_j>0$
so small that when $\Delta_j\le\eta_j$, $|y|\le\eta_j$ and
$|v|\le\rho_j$, the bounds on the right in \eqref{eq:uniform}
are at most $\rho_j/4$ and $1/2$, respectively. These choices use
only $h_j,B_j$ and the uniform estimates. Now choose all $\delta_i$
positive and small enough for both adjacent constraints and take
the data in Step~1. The map $v\mapsto v-F_j(t,y,v)$ is a contraction
of $\ob(0,\rho_j)$ into itself. Its fixed point $v_j(t,y)$ is
interior, unique there and $C^1$ in $(t,y)$ by the implicit function
theorem. At a joint of consecutive pairs the equations are identical
and the two balls are concentric. Both roots belong to the larger
ball, so they agree.

\smallskip
\noindent\textbf{Step 3. The choice near zero.}
Take strictly decreasing radii $r_j\downarrow0$ with $r_j<\eta_j$.
On $r_{j+1}\le|y|\le r_j$ let $t$ vary smoothly from $0$ at
$r_j$ to $1$ at $r_{j+1}$, constant near the two ends. Define
\[
       V(y)=a(t)+R(t)v_j(t,y),\qquad V(0)=0 .
\]
This is consistent across the spheres by Step~2. Locally away
from zero it is a $C^1$ combination of finitely many functions in
$\sm(0,H;\R^m)$. Its $p$-norm is at most $3h_j$ on the $j$th
annulus, so it is continuous into $L^p$ at zero as well.
The terminal state is zero. Since the control vanishes after $2h_j$,
backward uniqueness for the drift gives $x(t)=0$ from $2h_j$ on.
This proves the assertion for every fixed horizon by restriction
or extension.

If $B_j\le C_0 h_j^{-M}$ and $\mu(r)=r$, take
$\rho_j=c h_j^{2M+1}$ and $\eta_j=c'\rho_j$ for sufficiently small
positive $c,c'$. Indeed $B_j^2\rho_j\le C_0^2 c h_j$.
Taking $r_j=\eta_j/2$ now gives $h_j\le C'|y|^{1/(2M+1)}$ on
the $j$th annulus, as claimed.
\end{proof}

\subsection{Paths, components and arbitrarily small endpoint errors}
Apply the same construction at $y=0$. This extra step is needed
because a path to a regular return may initially consist of
singular controls.

\begin{proof}[Proof of Theorem~\ref{thm:path}]
\textbf{(1) $\Rightarrow$ (2).}
First $\Sp$ implies $\Np$ by shrinking each ball.
For small $h$ use a based choice in time $h/2$ of cost at most
$h/2$ near zero. By Theorem~\ref{thm:point} take a regular return
$b$ at time $h/2$ so small in $L^p$ that $\|b\|_p<h/2$ and all
$E_{h/2}(s b)$, $0\le s\le1$, lie in that neighborhood. This uses
\eqref{eq:flow}. The path
\begin{equation}\label{eq:pref}
            s b * U_{h/2}\big(E_{h/2}(s b)\big)
\end{equation}
joins zero in $\Zh$ to a regular return, by propagation of the
prefix variations. Thus \eqref{eq:test} holds at each small scale.

Use Proposition~\ref{prop:transfer} with $H=h/4$. At $y=0$ take
the paths $a(t)+R(t)v_j(t,0)$ of Steps~1 and~2. They are returns
and are regular by \eqref{eq:uniform} and the choice of the radii.
They agree at consecutive ends and their costs are bounded by
$3h_j$. Place the $j$th path, with $t$ increasing, from parameter
$2^{1-j}$ down to $2^{-j}$. The combined path extends continuously
to parameter zero with value zero. Waiting to time $h$ preserves
regularity and gives (2).

\smallskip
\noindent\textbf{(2) $\Rightarrow$ (3).}
The path image is connected and contains a regular return.

\smallskip
\noindent\textbf{(3) $\Rightarrow$ (4).}
Fix a regular $b$ in the component. For every $\sigma>0$ there
is a finite chain from zero to $b$ in $\Zh$ with successive $L^1$
distances less than $\sigma$. Indeed the equivalence classes under
such chains are open and have open complements in $\Zh$.
Linear interpolation stays in $\Bh$ and by \eqref{eq:flow} its
terminal error is at most $C\sigma$.

\smallskip
\noindent\textbf{(4) $\Rightarrow$ (1).}
Use a smooth right inverse at $b$ in \eqref{eq:test} and apply
Proposition~\ref{prop:transfer}, which also gives the regularity
assertions.
\end{proof}

\subsection{A separating function and reversal}
The peak gaps of Section~\ref{sec:count} gave a scalar
obstruction in a particular family. On the space of returns
one can always detect failure by a Lipschitz function with
a prescribed countable range.

\begin{corollary}\label{cor:gap}
The property $\Sp$ fails if and only if for arbitrarily small
$h>0$ there is a Lipschitz map
\[
   g:\Zh\longrightarrow\{0\}\cup\{2^{-k}:k=0,1,\ldots\}
\]
with $g(0)=0$ and $g(b)>0$ at every regular return in $\Zh$.
\end{corollary}
\begin{proof}
Under $\Sp$ the path \eqref{eq:pref} exists for every small $h$,
and $g$ must be constant on it. Conversely, by (4) in
Theorem~\ref{thm:path} choose arbitrarily small $h$ where no regular return satisfies
\eqref{eq:barrier}. Let $C_j$ be the class of zero under chains of
mesh less than $2^{-j}$ in $\Zh$, $j\ge1$. The $C_j$ decrease,
and their intersection contains no regular return by interpolation.
Take $g=\sum_{j\ge1}2^{-j}\mathbf1_{\Zh\setminus C_j}$.
If membership first differs at $j$, the distance is at least
$2^{-j}$ and the difference in values at most $2^{1-j}$.
\end{proof}

Reversal $u(t)\mapsto-u(h-t)$ maps $\Zh$ onto the corresponding
return set for the opposite drift. It preserves regularity.
Indeed the two state maps are local inverses, so differentiation
of their composition at a return relates the control derivatives
by the control isometry and an invertible state derivative.
Theorem~\ref{thm:path}(3) now shows that $\Sp$ is invariant under
drift reversal. Concatenate a null choice in time $T/2$ with
the reversal of one for the opposite drift. This gives a jointly
continuous choice steering any nearby $y$ to any nearby $z$
in time $T$, zero at $(0,0)$, with cost tending to zero there.

\section{A directional criterion for unrestricted controls}\label{sec:directions}

We can test for a based choice without first finding a return.
The relevant directions now come from connected families of
arbitrary controls. We measure
endpoints $E_h(u)$ from rest under the \emph{original} drift
$f_0$. A null choice on an initial ray therefore gives nearly
the opposite endpoint direction. This sign differs from the one
for $K$ in Definition~\ref{def:arc}. Write $d(v)=v/|v|$ for
$v\ne0$.

\begin{definition}\label{def:cone}
Let $\Cp$ contain zero. A nonzero $\xi$ belongs to $\Cp$ if for
every $\ep>0$ and every sufficiently small $h>0$ there is a compact
connected $\mathcal U\subset\Bh$ containing zero and at least one other control,
such that
\begin{equation}\label{eq:cone}
 u\in \mathcal U\setminus\{0\}\quad\Longrightarrow\quad
 E_h(u)\ne0,\qquad |d(E_h(u))-d(\xi)|<\ep .
\end{equation}
\end{definition}

The definition specifies neither a parametrization nor a distance
to be reached. Waiting at zero places a family from a shorter
horizon at the end of $[0,h]$. We call a set $\mathcal U$
as above a witness for the direction, time and tolerance.

\begin{main}\label{thm:cone}
For \eqref{eq:system} with $C^1$ fields, $\Cp$ is a closed convex
cone and
\[
                      \Sp\quad\Longleftrightarrow\quad \Cp=\R^n .
\]
In particular $\Sp$ holds if its requirements hold separately on
each ray in a finite family whose directions positively span $\R^n$.
Here a choice on a ray must be $L^1$-continuous, based and have
$p$-cost tending to zero at the origin.
If $\Sp$ fails, there is a unit vector $\ell$ such that
for every $\alpha>0$ and every sufficiently small $T>0$ no such
choice exists on any initial ray $\{\lambda v:\lambda\ge0\}$ with
$|v|=1$ and $\ell\cdot v\ge\alpha$, even locally at zero.
\end{main}

In particular the family of Theorem~\ref{thm:osc} with $e<d$
has $\mathcal C_1=\R^4$ and $K=\{z\ge0\}$. To prove the
criterion we must combine witnesses at matching radii and
then obtain a connected set of returns. The radii along
approximating paths need not vary monotonically.

\subsection{Connected sets of solutions}
We give the compactness argument used twice below. A sequence
of nonempty compact subsets of a compact metric space has a
subsequence converging in Hausdorff distance. The distance
functions are uniformly bounded and $1$-Lipschitz. A diagonal
argument on finite nets gives uniform convergence on a
subsequence. The zero set of the limit is nonempty by
compactness. Every point of it is approximated by the sets,
and every limit of points of the sets belongs to it. By
compactness this gives Hausdorff convergence. A separation
of the limit would give disjoint neighborhoods at positive
distance meeting and covering all late sets. Hence limits of
connected sets, or of finite chains of vanishing mesh, are
connected. The argument also applies in a complete metric
space to compact sets lying at uniformly vanishing distance
from a fixed compact set. Their union is totally bounded and
has compact closure.

We use the following box form of Browder's continuation theorem
\cite[Theorem~1.1]{Browder}. We include the fixed point and
connectedness arguments for the strict face conditions used
here.

\begin{lemma}\label{lem:box}
Let $D=\prod_{i=1}^d[a_i,b_i]$ with $a_i<b_i$ and let
$G:[0,1]\times D\to\R^d$ be continuous. Suppose $G_i<0$ on
$x_i=a_i$ and $G_i>0$ on $x_i=b_i$ for all values of the other
coordinates and of the parameter $s$. Then $G^{-1}(0)$ contains
a compact connected set meeting both $s=0$ and $s=1$.
\end{lemma}
\begin{proof}
We recall the fixed point argument for a box. For a simplex in
barycentric coordinates and a continuous self-map $F$, label each
vertex $v$ of a triangulation by an index $i$ with $v_i>F_i(v)$,
unless it is already fixed. Such labels belong to the face containing
$v$. There are an odd number of fully labelled small simplices.
Indeed in dimension $d$ count incidences with facets carrying
$0,\ldots,d-1$. Interior facets count twice, and the boundary count
is odd by induction on the face opposite $d$, starting with a point.
Each small simplex contributes one if fully labelled, two if it has
exactly the first $d$ labels, and zero otherwise. Repeated barycentric
subdivision has mesh tending to zero, since barycenters of nested faces
are at distance at most $d/(d+1)$ times the diameter. A limit of
fully labelled simplices thus gives $v_i\ge F_i(v)$ for all $i$,
hence equality. For a box, compose a self-map with coordinatewise
projection from a containing simplex to the box and apply this argument.

For each fixed $s$, a fixed point of $x\mapsto P_D(x-G(s,x))$,
where $P_D$ clips to the box, is a zero by the strict face signs.
Write $Z=G^{-1}(0)$. If no connected compact subset joins the two
end faces, for some $\sigma>0$ no finite $\sigma$-chain in $Z$
joins them, by the compactness argument above. Partition $Z$ into
the union $Z_0$ of chain classes meeting $s=0$ and its complement
$Z_1$. Both are compact and nonempty. The continuous function
\[
             g=\dist(\,\cdot\,,Z_1)-\dist(\,\cdot\,,Z_0)
\]
is positive on $Z_0$ and negative on $Z_1$. A fixed point of
\[
 (s,x)\longmapsto
 \big(P_{[0,1]}(s+g(s,x)),\,P_D(x-G(s,x))\big)
\]
must lie in $Z$. Its first coordinate can be neither interior nor
at either end, a contradiction.
\end{proof}

\subsection{Matching radii and adding directions}
For a witness $\mathcal U$ of \eqref{eq:cone} fix $w\in \mathcal U\setminus\{0\}$
and $0<R<|E_h(w)|$. The chain argument in the proof of
Theorem~\ref{thm:path} gives polygonal paths from zero to $w$
in $\Bh$ lying within $\sigma$ of $\mathcal U$. Stop at the first time the
endpoint norm reaches $R$ and reparametrize on $[0,1]$. For such
a path $u(s)$,
\begin{equation}\label{eq:truncate}
 \begin{gathered}
 u(0)=0,\qquad r(s)=|E_h(u(s))|\le R,\qquad r(1)=R,\\
 |E_h(u(s))-r(s)d(\xi)|\le \ep r(s)+C\sigma .
 \end{gathered}
\end{equation}
The last estimate follows from \eqref{eq:flow} by comparison
with a nearby member of $\mathcal U$, including zero. Any limit in $\mathcal U$
of controls with vanishing endpoint must be zero itself.

Positive scaling is immediate in Definition~\ref{def:cone},
and the triangle inequality on the unit sphere gives closedness.
For addition take nonzero $\xi,\zeta\in\Cp$ with $\xi+\zeta\ne0$.
Fix a small $h$ and two witnesses in $B_p(h/2)$ at tolerance
$\ep$. For $R>0$ small truncate their paths by
\eqref{eq:truncate} at $R|\xi|$ and $R|\zeta|$. Call the
controls $u(s),v(t)$ and their endpoint norms $r(s),q(t)$.
Apply Lemma~\ref{lem:box} with free parameter $s$ and variable
$t$ to
\[
 \frac{q(t)}{|\zeta|}-
       \left((1-2\lambda)\frac{r(s)}{|\xi|}+\lambda R\right),
                        \qquad 0<\lambda<1/2 .
\]
The strict signs hold at $t=0,1$ uniformly in $s$. Map the
connected set to $(s,u(s),v(t))$ and take a Hausdorff limit
as $\lambda,\sigma\downarrow0$. The two compact witnesses
justify this limit in $[0,1]\times L^1\times L^1$ by the
preceding compactness argument. The projection onto the
controls is compact and connected in the product of the
witnesses, with $r/|\xi|=q/|\zeta|=\rho$ say. At $s=0$
uniqueness of zero in each witness gives $(0,0)$, and at
$s=1$ we have a pair with $\rho=R$.

Concatenation is continuous in $L^1$ and respects the total budget.
By \eqref{eq:additive},
\begin{equation}\label{eq:conc}
 |E_h(u*v)-\rho(\xi+\zeta)|
     \le \rho\big(\ep(|\xi|+|\zeta|)+Ch|\xi|\big).
\end{equation}
For any desired angular tolerance, take $\ep$ and then $h$ small
enough relative to $|\xi+\zeta|/(|\xi|+|\zeta|)$. Since
$|d(v)-d(w)|\le2|v-w|/|w|$ for $v,w\ne0$, \eqref{eq:conc}
gives \eqref{eq:cone} for $\xi+\zeta$ whenever $\rho>0$.
The only remaining pair is $(0,0)$. This proves convexity.

\subsection{Reserving time for a regular prefix}
To get a component of returns we use each coordinate direction
once and leave the first half of the interval free. The bound
on the inverse of the prefix will matter for the quantitative
criterion in Section~\ref{sec:power}.

\begin{proposition}\label{prop:box}
Fix $\ep_0=1/(16n)$ and $d_0=h/(2n)$. Suppose that for each
$\pm e_i$ there is a witness of \eqref{eq:cone} at time $d_0$,
with tolerance $\ep_0$, reaching a norm greater than $R>0$.
For all sufficiently small $h$, with smallness independent of $R$
and of the witnesses, the following hold.
\begin{enumerate}
\item Every $|y|<R/8$ can be steered to zero in time $h/2$ with
cost at most $h/2$.
\item Let $\beta\in B_p(h/2)$ be regular and satisfy
$\max_{0\le s\le1}|E_{h/2}(s\beta)|\le R/8$. The component of zero
in $\Zh$ contains a return with prefix $\beta$. If
$D E_{h/2}(\beta)$ has a right inverse of norm $L$ into $L^p$
in smooth compactly supported directions, the return has such an
inverse of norm at most $2L$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textbf{(1).}
For each sign and index take paths as in \eqref{eq:truncate}
with radius $R$ and mesh $\sigma$. For $\theta\in[-1,1]^n$ use in
slot $i$ the path for the sign of $\theta_i$ at parameter
$|\theta_i|$, using zero at $\theta_i=0$. Denote the control
by $u_i$ and its endpoint from rest by $z_i$, of norm $r_i$.
The concatenation $u_1*\cdots*u_n$ depends continuously on
$\theta$. Its endpoint $G(y,\theta)$ from $y$ satisfies
\begin{equation}\label{eq:box}
 \left|G(y,\theta)-y-\sum_i z_i\right|
            \le Ch\left(|y|+\sum_i r_i\right).
\end{equation}
In fact each successive state has norm at most
$(1+C d_0)$ times the preceding norm plus $r_i$, by
\eqref{eq:additive}. Iteration and summation of the errors give
\eqref{eq:box}. By \eqref{eq:truncate},
\[
 \left|\sum_i z_i-\sum_i\sgn(\theta_i)r_i e_i\right|
                \le\ep_0\sum_i r_i+Cn\sigma .
\]
On the face $\theta_i=\pm1$ we have $r_i=R$. Choose $h$ so small
that $Ch(n+1)\le1/8$ in \eqref{eq:box}, then take $\sigma$ small
enough that $Cn\sigma<R/8$. For $|y|\le R/8$ we obtain
$\pm G_i(y,\theta)>0$ on those faces. Lemma~\ref{lem:box}, with a
constant dependence on its free parameter, gives the desired zero.

\smallskip
\noindent\textbf{(2).}
Set $y=E_{h/2}(s\beta)$, with $s\in[0,1]$ the free parameter.
The face signs still hold. Lemma~\ref{lem:box} gives a compact
connected set of solutions meeting both $s$-faces. Map it to
$(s,u_1,\ldots,u_n)$. Each $u_i$ is within $\sigma$ of the
union of the original two compact witnesses for its coordinate.
As $\sigma\to0$ take a subsequential compact connected limit
in the product meeting both faces. By \eqref{eq:flow} each
limit tuple gives an exact return
\[
                      s\beta*u_1*\cdots*u_n
\]
with each $u_i$ in the corresponding union. At $s=0$ write
$M=\max_i r_i$. Comparing a coordinate with $r_i=M$ in
\eqref{eq:box} with its signed axis vector gives
\[
                      M\le n(\ep_0+Ch)M .
\]
Thus $M=0$. By \eqref{eq:cone} all $u_i$ vanish, so the family of
returns contains zero. On the opposite face the prefix is regular.
Its derivative is multiplied by the state derivative of the suffix,
whose inverse has norm at most two. Composing the prefix right
inverse with this inverse matrix and extending its values by zero
proves the claim.
\end{proof}

\subsection{Fullness and separation}
We next convert between initial rays and endpoint directions.
The estimate below is uniform in the chosen ray, which will
also exclude a sector of rays when $\Sp$ fails.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:cone}]
If $\Cp=\R^n$, Proposition~\ref{prop:box}(1) gives $\Np$, since
one can take a common positive $R$ for the finitely many witnesses
at each small $h$. Theorem~\ref{thm:point} gives a regular prefix
of arbitrarily small cost at time $h/2$. By \eqref{eq:flow} it
can be chosen to satisfy Proposition~\ref{prop:box}(2). Thus
Theorem~\ref{thm:path}(3) gives $\Sp$.

Conversely suppose a based choice with the cost limit exists on
a ray $\lambda v$, $|v|=1$, at a small time $h$. Restrict the
choice to a nontrivial compact initial segment on which its cost is
at most $h$. For the chosen control $u_\lambda$, \eqref{eq:additive}
gives
\begin{equation}\label{eq:ray}
                |E_h(u_\lambda)+\lambda v|\le Ch\lambda .
\end{equation}
Hence for $h$ small the image of this segment satisfies
\eqref{eq:cone} for $-v$ with angular error at most $2Ch$.
In particular choices at every small time imply $-v\in\Cp$.
Taking all rays proves necessity, and taking a finite positively
spanning family suffices by convexity.

If the cone is proper, choose a unit separating vector $\ell$
with $\ell\cdot\xi\ge0$ on $\Cp$. For example take the normalized
difference between the nearest point of the closed convex cone to
an exterior point and that exterior point. The projection inequality,
tested also at zero and twice the nearest point, gives the asserted
sign. If the ray conclusion failed for some $\alpha>0$, there would
be $h_k\downarrow0$ and unit $v_k\to v$ after extraction, with
$\ell\cdot v_k\ge\alpha$ and choices on the indicated rays.
By \eqref{eq:ray} the resulting compact connected sets witness
$-v\in\Cp$. Indeed for any small $h$ and tolerance we can take $k$
large with $h_k<h$ and wait initially at rest. This contradicts
$\ell\cdot v\ge\alpha$.
\end{proof}

\section{Power bounds and continuous variations}\label{sec:power}

A polynomial lower bound on the radius of the ordinary reachable
set can coexist with the gaps of Section~\ref{sec:count}.
What matters for a quantitative choice is the distance attained
by connected families from the zero control. We return to
analytic fields, still allowing $m\ge1$ inputs and any fixed
cost exponent $p$.

\subsection{Three equivalent forms of a power bound}
Following \cite[Definitions~4.4 and 4.18]{Marbach}, a continuous
variation of integer order $q\ge1$ in direction $\xi$ consists
of controls $u_t$ for all small $t>0$, continuous in $t$ in
$L^1(0,\infty;\R^m)$ after zero extension, with
\begin{equation}\label{eq:var}
             \|u_t\|_p\le t,\qquad E_t(u_t)=t^q\xi+O(t^{q+1}).
\end{equation}
Here the case of one input and $p=1$ uses exactly the integral
cost of \cite{Marbach}. Unlike Definition~\ref{def:arc}, this
definition requires only continuous dependence on duration.

\begin{theorem}\label{thm:power}
For analytic \eqref{eq:system} and fixed $p$, the following are
equivalent.
\begin{enumerate}
\item On some fixed horizon $H>0$ there is a based $L^1$-continuous
local null choice $V$ and constants $\alpha,C>0$ such that
\[
 \|V(y)\|_p\le C|y|^\alpha,\qquad
   V(y)=0\ \text{a.e.\ after time } C|y|^\alpha .
\]
\item There is a common order $q$ for which every $\xi\in\R^n$
admits a continuous variation \eqref{eq:var}.
\item There are $c>0$ and an integer $N\ge1$ such that for every
small $h>0$ and each $\pm e_i$ a compact connected family as in
\eqref{eq:cone} with $\ep=1/(16n)$ reaches an endpoint of norm
at least $ch^N$.
\end{enumerate}
If these properties hold, some finite jet of the fields at zero
guarantees all three properties for every analytic system with that
jet. In (1) one may impose all the regularity conclusions of
Theorem~\ref{thm:path}.
\end{theorem}

The bound in (1) concerns the base point. It gives no specified
modulus for the difference of two controls at nonzero states.
The jet assertion is a sufficient order of agreement for systems
having the stated property.

\subsection{Controlling the cost of a regular prefix}
Analyticity supplies a bound for the inverse of an endpoint
derivative under simultaneous rescaling of time and amplitude.

\begin{lemma}\label{lem:prefix}
Under $\Np$ there are $t_*>0$, $C>0$ and an integer $k\ge0$
such that for every small $\lambda>0$ a control $\beta_\lambda$
in time $\lambda t_*$ satisfies
\[
 \|\beta_\lambda\|_p+\max_{0\le s\le1}
             |E_{\lambda t_*}(s\beta_\lambda)|\le C\lambda .
\]
Its endpoint derivative has a right inverse in smooth compactly
supported directions of $L^p$ operator norm at most $C\lambda^{-k}$.
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:point} take a regular control $b$ with $t_*$
and $\|b\|_p$ small. Fix smooth compactly supported directions
$v_1,\ldots,v_n$ with independent images. For $0<\lambda\le1$
use $\beta_\lambda(t)=\lambda b(t/\lambda)$ and
$v_{i,\lambda}(t)=v_i(t/\lambda)$. The cost and displacement
estimates follow from scaling and \eqref{eq:flow}. The endpoint
for $\beta_\lambda+\sum_i a_i v_{i,\lambda}$ is, after changing
time, the endpoint on $[0,t_*]$ of
\[
 \dot x=\lambda f_0(x)+\lambda\sum_{\ell=1}^m
    \left(\lambda b_\ell+\sum_i a_i(v_i)_\ell\right)f_\ell(x).
\]
The endpoint is analytic near $[0,1]\times\{0\}$ in
$(\lambda,a)$. Extend the field series to a small complex ball.
For $|\lambda|<2$ and $|a|$ sufficiently small the integral
equation on that ball of paths is a uniform contraction by
smallness of $t_*,\|b\|_1$. Picard iterates are holomorphic by
integration with an integrable majorant and converge locally
uniformly. At $a=0$ the determinant in the $a$ directions is
nonzero for $\lambda=1$, hence has finite order $k$ at zero.
Its absolute value is at least $c\lambda^k$ for small positive
$\lambda$. The adjugate entries and the $L^p$ norms of the
rescaled directions stay bounded, giving the claim by inversion.
\end{proof}

The prefix carries quantitative information into the correction
on adjacent intervals. This also determines how much jet
agreement is sufficient.

\begin{proof}[Proof of Theorem~\ref{thm:power}]
\textbf{(1) $\Rightarrow$ (2).}
Choose $q$ with $q\alpha>1$. For fixed $\xi$ use $V(-t^q\xi)$
restricted to $[0,t]$. For $t$ small the discarded part vanishes,
the cost is at most $t$ and the trajectory is already at zero at
time $t$ by backward uniqueness. The extended controls depend
continuously on $t$. Equation~\eqref{eq:additive} gives
\eqref{eq:var}.

\smallskip
\noindent\textbf{(2) $\Rightarrow$ (3).}
For each signed axis use the controls with $0<t\le h$ in
\eqref{eq:var}, followed by zero until $h$. This gives a continuous
path including zero at $t=0$. The final drift changes the endpoint
by $O(h t^q)$ by \eqref{eq:additive}. Thus the error relative to
$t^q$ is $O(h)$ throughout the path and at $t=h$ the norm is at
least $h^q/2$.

\smallskip
\noindent\textbf{(3) $\Rightarrow$ (1).}
Use Proposition~\ref{prop:box} with $R=c(h/(2n))^N/2$. Its first
part gives $\Np$. Apply Lemma~\ref{lem:prefix} with
$\lambda=\kappa h^N$ for a fixed sufficiently small $\kappa>0$.
Waiting at rest before the prefix fills time $h/2$ and preserves
its endpoint derivative on the translated directions. The bounds
of Proposition~\ref{prop:box}(2) hold by the choice of $\kappa$.
Consequently the component of zero contains a return with a right
inverse bounded by $C h^{-M}$, $M=Nk$. Interpolation along chains
as in Theorem~\ref{thm:path} gives \eqref{eq:test} with this bound.
Proposition~\ref{prop:transfer} proves (1), with the stated extra
regularity.

\smallskip
\noindent\textbf{Jet stability.}
Keep $M$ from this proof and choose an integer $J>2M$.
For fields agreeing through degree $J$, write $\widetilde E_h$
for the new endpoint. Uniformly on $\Bh$,
\begin{equation}\label{eq:jets}
 |\widetilde E_h(u)-E_h(u)|=O(h^{J+2}),\qquad
 \|D\widetilde E_h(u)-D E_h(u)\|_{L^1\to\R^n}=O(h^{J+1}).
\end{equation}
Indeed both trajectories are $O(h)$ by \eqref{eq:flow}.
The field differences are $O(h^{J+1})$ there and their derivatives
$O(h^J)$. The integrated weight $1+|u|$ is $O(h)$, giving the
state estimate by Gronwall's inequality. The difference in the
linearized coefficients has $L^1$ norm $O(h^{J+1})$, including
the change of trajectory. Apply \eqref{eq:derivative} to obtain
the second estimate.

Use the smooth data of \eqref{eq:test} for the original system at
accuracy $h^{J+2}$, starting with an exact right inverse at the
regular return. We can keep the final derivative error below $1/32$
by the smooth approximation. In the new system it is below $1/16$
for small $h$, since $h^{J+1} h^{-M}\to0$. The terminal errors
along the paths are $O(h^{J+2})=o(h^{2M+1})$ by \eqref{eq:jets}.
These particular accuracies suffice in Step~2 of
Proposition~\ref{prop:transfer} since for consecutive dyadic scales
their sum is less than $\eta_j=c'c h_j^{2M+1}$ for small enough $H$.
The construction therefore proves (1) for the new system as well.
\end{proof}

Continuous variations for just the $2n$ vectors $\pm r e_i$ with $r>0$ and
one common order already give (3), as in the implication
from (2). Compare \cite[Theorem~4.22]{Marbach}.
Theorem~\ref{thm:power} uses a fixed angular tolerance on
merely connected families, and gives the converse starting
from a choice with the two power bounds. It gives no rate
for an arbitrary based choice. The ordinary ball condition in
\cite[Theorem~C]{Boarotto} concerns the set of attainable
points, which contains polynomial balls even for
Theorem~\ref{thm:five}.

\subsection{The role of the cost in low dimensions}\label{sec:low}
In one and two dimensions the first two signed directions from
Section~\ref{sec:reduction} can be constructed with vanishing
amplitude. We spell out the criterion with the original drift.

\begin{corollary}\label{cor:low}
For analytic scalar-input systems in dimensions at most two, $\Np$
implies all conclusions of Theorem~\ref{thm:power} for every fixed
$p$. In dimension two, if $f_1(0)\ne0$, write the system in analytic
coordinates as
\[
       \dot r=F(r,a)+u,\qquad \dot a=G(r,a).
\]
Then $\Np$ holds exactly when $G(r,0)$ has finite odd order at zero.
\end{corollary}
\begin{proof}
If $f_1(0)=0$ both fields vanish there, precluding $\Np$.
Otherwise use the analytic flow chart of
Section~\ref{sec:reduction} for $f_1$, keeping the drift $F$
in the first equation. Omit the second equation in dimension
one. Under $\Np$ a neighborhood is attainable from zero for
the original drift at every small time with cost at most that
time, by the target inversion following the proof of
Theorem~\ref{thm:point}.
These motions remain in the chart. In dimension two, if $G(r,0)$ vanishes
identically or has even order, variation of constants in
$\dot a=G(r,0)+c(t)a$ with bounded $c(t)$ from the mean value
formula confines the endpoints to a closed half-plane.

For the converse prescribe $r$ and use $u=\dot r-F(r,a)$.
Ramps to $\pm c t^2$ in time $t$ give the two $r$ directions,
since $a=O(t^3)$ by Gronwall's inequality. In dimension two let
$G(r,0)=b r^d+O(r^{d+1})$ with $b\ne0$ and $d$ odd.
Take $r(s)=\pm c t^2\phi(s/t)$, with $\phi$ smooth, nonnegative,
nonzero and supported inside $(0,1)$. The endpoint is
\[
        r(t)=0,\qquad
        a(t)=\pm b c^d t^{2d+1}\int_0^1\phi(s)^d\ud s
                      +O(t^{2d+2})
\]
by the same variation of constants formula. In all these families
the amplitude is at most $t$ for small fixed $c>0$ and small $t$,
since $F=O(t^2)$ along the motion. Dependence on $t>0$ in $L^1$
follows by changing time to $[0,1]$ and using continuous dependence
on parameters, and the norms tend to zero. Padding initially to
$h$ for $0<t\le h$ gives the families in Theorem~\ref{thm:power}(3)
for the signed axes of the flow chart, also in dimension one.
The resulting choice in part~(1) transfers back by local
equivalence of the state norms.
\end{proof}

In dimension three Theorem~\ref{thm:polycone} gives the
integral cost and time bounds in \eqref{eq:bounded}. Its
construction allows short transitions of large amplitude.
Section~\ref{sec:polynomial} illustrates the distinction between
integral and amplitude budgets in dimension four.
The reachable-ball theorem
\cite[Definition~1.1 and Theorem~1.2]{LuThree} uses a fixed cube.

\begin{theorem}\label{thm:lowdim}
For a real analytic single-input system in dimension three,
$\mathsf N_1$ implies the three equivalent power properties of
Theorem~\ref{thm:power} with $p=1$. In particular it implies
$\mathsf S_1$.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:polycone}(1) the polynomial cone is full.
The construction for part~(2) gives \eqref{eq:bounded} with
controls zero after arrival. On any one fixed horizon this is
Theorem~\ref{thm:power}(1) with $p=1$.
\end{proof}

Appendix~\ref{sec:lowdim} gives the direct construction of
the connected families for the original drift. Its scalar
comparison estimates also apply along a graph whose
definability is unknown. The estimates give a scalar argument
without the Puiseux regularity of Theorem~\ref{thm:ode}.

\section{Two measurements of a rotating pair}\label{sec:eight}

The cone $\Cp$ allows a small error in direction. Can we choose
exact null controls continuously through zero along an initial
ray? We study two systems in which every sufficiently small
initial state admits an exact null control and the cone is a
half-space. At each horizon a based choice on an initial ray
$\R_+v$ exists exactly when the height component $v_z$ is positive
(Theorem~\ref{thm:rays}), although there are continuous tangent
variations in every boundary direction.

\begin{main}\label{thm:example}
For each of the two triples
\[
                (n,d,N)=(8,144,7100),\qquad (11,376,24826),
\]
there is a polynomial system \eqref{eq:system} on $\R^n$ with
drift of degree $d$ and one constant input direction such that
the following hold.
\begin{enumerate}
\item For some $c,T_0>0$, every $0<T\le T_0$ and every
$|w_*|<cT^N$, there exists a control with
$\|u\|_\infty\le T$ and $\cE_T(w_*,u)=0$. In particular
$\Np$ holds for every $1\le p\le\infty$.
\item There is a unit vector $e_z$ such that for every $T>0$
and every $\delta>0$ there is no continuous $U:[0,\delta)\to L^1(0,T)$
with $U(0)=0$ and $\cE_T(-\lambda e_z,U(\lambda))=0$
for all $0\le\lambda<\delta$.
\end{enumerate}
Both assertions also hold for a system with globally bounded,
globally Lipschitz real analytic fields.
\end{main}

For the negative $z$-axis in Theorem~\ref{thm:five}, we inferred
an odd number of half periods from the displacement between
turns. We used \eqref{eq:oddgap} to locate gaps in the possible maxima.
The two systems here share a phase obstruction with the first
example of He \cite[\S2, (2)--(9)]{He}. There, odd powers of
one primitive drive seven position--velocity pairs. For a null
control from $r e_{16}$, $r>0$, at $T=1$ with $\|u\|_1\le1$,
the first position $q_1$ has maximum $M>0$. For small $M$ an
internal clock crosses $1/3$ and $2/3$ in that order. One
oscillator component vanishes at both crossings. As $M\downarrow0$
the intervening phase is $M^{-1/202}/3+o(1)$ and has distance
$o(1)$ from $\pi\Z$. A based choice would satisfy the cost bound
near zero and, by continuity of the maximum, attain forbidden peaks.

As in \cite[Appendices~A and~B.1]{He}, we match moments at
resonant scales for pointwise steering. Here we measure the
phase at two crossings of a relation between $a$ and the clock
$b$. In eleven dimensions two second-order equations carry the
phase and the drift has degree $376$. In eight dimensions a
single third-order chain suffices and the degree is $144$.
For both systems the frequency grows as the actual peak of
$x$ decreases. Compare the use of an actual maximum in
\cite[Theorem~1.1 and \S1.2]{Lu} and the rotations with an
external frequency parameter in the study of semialgebraicity
in \cite[Theorem~1 and Lemmas~5--6]{DA}.

For both dimensions we use the signs of \eqref{eq:null}.
We give the equations from rest for the base $\eta$ and
height $z$. Thus $w=(\eta,z)$ and the original drift is $-\cD$,
where $\cD$ is the stated right-hand side at $u=0$.
Successive integration gives global solutions
for either sign of the polynomial drift and any integrable
input. For each model we divide each base coordinate of weight
$w_0$ by $\ep^{w_0}$, $\ep>0$, and denote the quotient by the corresponding
capital letter. In these calculations $m=\max x$, $K$ is
the scaled coordinate for $k$, and the $F_i$ denote polynomials
whose squares enter the height.

\subsection{An independent velocity for the clock}\label{sec:model}
Let $v$ be the velocity of $b$ and $k,h$ the velocities
of the two positions $q,p$. With
$\eta=(r,a,b,v,x,g,q,k,p,h)$ we use the base equations
\begin{equation}\label{eq:base}
\begin{aligned}
 \dot r&=u, & \dot a&=r, & \dot b&=v, & \dot v&=r^3, & \dot x&=r^7,\\
 \dot g&=r^9, & \dot q&=k, & \dot k&=r^{17}, &
 \dot p&=h, & \dot h&=r^{19}.
\end{aligned}
\end{equation}
The last equation is
\begin{equation}\label{eq:height}
 \dot z=r^{376}+a^{366}+v^{110}+\sum_{i=1}^6 F_i^2-x^{33}r^{138},
\end{equation}
where the six polynomials in $\eta$ are
\begin{equation}\label{eq:factors}
\begin{aligned}
 F_1&=x^{25}(x+b^2-a^7),\\
 F_2&=x^9a^5(v^{34}-a^{114}),\\
 F_3&=x^{20}a^4(p^2+a^4q^2-a^{38}),\\
 F_4&=x^{23}a^4\bigl(q-a(b^2-a^7/4)g\bigr),\\
 F_5&=x^7v^{26}(a^{27}h+v^8a^2q),\\
 F_6&=x^7v^{26}(a^{29}k-v^8p).
\end{aligned}
\end{equation}
The resulting $\cD$ vanishes at zero and has degree $376$.

We take the following weights, so for instance $b=\ep^{119}B$
and $x=\ep^{238}X$.
\begin{equation}\label{eq:weights}
\begin{array}{c@{\quad}ccccccccc}
 r&a&b&v&x&g&q&k&p&h\\
 33&34&119&114&238&306&578&572&646&640
\end{array}
\end{equation}
Let $\widehat F_i$ be the expression in \eqref{eq:factors}
with capital letters. Each $F_i=\ep^{6188}\widehat F_i$.
In particular
\begin{equation}\label{eq:scaled}
 \ep^{-12408}\dot z
   =R^{376}+\ep^{36}A^{366}+\ep^{132}V^{110}
       +\ep^{-32}\sum_{i=1}^6\widehat F_i^2-X^{33}R^{138}.
\end{equation}
For instance the two terms inside the parentheses in $F_5$ have
weight $27\cdot34+640=8\cdot114+2\cdot34+578=1558$.
The factor $x^7v^{26}$ adds $4630$.
There are $32$ powers of $\ep$ between the two orders $12408$
and $2\cdot6188$. With the normalization $\max X=1$ a final
height $z(T)\le0$ will give $\|\widehat F_i\|_2=O(\ep^{16})$.
Conversely, in Section~\ref{sec:resonances} we will approximate
a reference with $\widehat F_i=0$ to within $O(\ep^{17})$
in each factor.

The two time scales are visible in the identities
\begin{equation}\label{eq:three}
    \dot B=\ep^{-5}V,\qquad
    \dot P=\ep^{-6}H,\qquad \dot Q=\ep^{-6}K .
\end{equation}
If $A=V=1$ and $B=s$ for $-1\le s\le1$ with $\dt=\ep^5\ud s$,
we can set $\widehat F_1=\widehat F_2=0$ by taking $X=1-s^2$.
The rotation
\begin{equation}\label{eq:reference}
 P+\ii Q=\exp\big(\ii(s+1/2)/\ep\big),\qquad
 H=-Q,\quad K=P
\end{equation}
gives \eqref{eq:three} and $\widehat F_3=\widehat F_5=\widehat F_6=0$.
The remaining relation in the interior is
\begin{equation}\label{eq:line}
                         Q=(s^2-1/4)G .
\end{equation}
Thus $Q$ must vanish at $s=\pm1/2$. Since the angle changes
by $1/\ep$ between the two measurements, $G$ is smooth across
both roots precisely for $1/\ep\in\pi\Z$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=5cm,y=1.14cm,>=Stealth,font=\small]
 \foreach \x in {-0.5,0.5}
    \draw[guide,densely dashed] (\x,-1.32)--(\x,2.75);
 \draw[->,guide] (-1.08,1.48)--(1.11,1.48) node[right] {$s$};
 \draw[->,guide] (-1.04,1.39)--(-1.04,2.74) node[left] {$X$};
 \draw[curve,very thick] (-1,1.48) .. controls ({-1/3},{1.48+4/3}) and ({1/3},{1.48+4/3}) .. (1,1.48);
 \node[curve,anchor=south] at (0,2.51) {$1-s^2$};
 \foreach \x/\t in {-1/{-1},-0.5/{-\frac12},0.5/{\frac12},1/1}
    \draw[guide] (\x,1.53)--(\x,1.43) node[below,fill=white,inner sep=1.6pt] {$\t$};
 \draw[->,guide] (-1.08,0)--(1.11,0) node[right] {$s$};
 \draw[->,guide] (-1.04,-1.08)--(-1.04,1.04) node[left] {$Q$};
 \draw[phase,very thick] plot[domain=-1:1,samples=241] (\x,{sin(540*(\x+0.5))});
 \foreach \x in {-0.5,0.5}{
   \fill[curve] (\x,2.23) circle[radius=2pt];
   \draw[phase,fill=white,line width=1pt] (\x,0) circle[radius=2.4pt];}
 \draw[<->,guide] (-0.5,-1.38)--(0.5,-1.38)
       node[midway,fill=white,inner sep=2pt] {angle change $3\pi$};
\end{tikzpicture}
\caption{Reference profiles at $\ep=1/(3\pi)$. The dashed lines
mark the two required zeros of $Q$.}\label{fig:phase}
\end{figure}

Figure~\ref{fig:phase} shows $X$ and $Q$ at one such scale.
We used $241$ equally spaced samples of $Q$ in
\eqref{eq:reference}. These functions prescribe a reference
for the base. Even $A=1$ is incompatible with varying $X$ in
the base equations, since constant $a$ requires $r=0$.
The realization in Section~\ref{sec:resonances} will use rapidly
varying $r$.

\subsection{A third-order chain in eight dimensions}
We can use $a$ itself as the clock velocity.
For $\eta=(r,a,b,x,g,k,h)$ the last three coordinates
form the chain driven by $r^5$. The equations are
\begin{equation}\label{eq:eightbase}
\begin{aligned}
 \dot r&=u,&\dot a&=r,&\dot b&=a,&\dot x&=r^3,\\
 \dot g&=k,&\dot k&=h,&\dot h&=r^5 .
\end{aligned}
\end{equation}
Use the polynomials
\begin{equation}\label{eq:eightmodel}
\begin{aligned}
 S&=a^{10}-b^8,\qquad D=b^8-a^{10}/256,\qquad q=Dg,\\
 p_1&=Dk+8ab^7g,\qquad p_2=Dh+16ab^7k+56a^2b^6g,\\
 F_1&=x^{18}(x^3-S),\\
 F_2&=x^5a^8\big(a^{14}p_1^2+x^4(q^2-a^{32})\big),\\
 F_3&=x^8a^4\big(S(a^{14}p_2+x^4q)+(16/3)a^{15}b^7p_1\big).
\end{aligned}
\end{equation}
The last equation is
\begin{equation}\label{eq:eightheight}
 \dot z=r^{144}+x^{14}g^{16}+x^{12}a^{12}k^{16}
              +\sum_{i=1}^3 F_i^2-x^{27}r^{52}.
\end{equation}
This drift has degree $144$. The factor $D$ in $q=Dg$ imposes
the two measurements without a separate state $q$. If $a$ were
fixed, $p_1$ and $p_2$ would equal the first two derivatives
of $q$. For varying $a$ we will only differentiate $q,p_1$.
The errors then involve $\dot a=r$, for which the sign of the
height gives an integral bound even when $\dot r=u$ has large
spikes.

The weights for this shorter chain are
\begin{equation}\label{eq:eightweights}
\begin{array}{c@{\qquad}cccccc}
 r&a&b&x&g&k&h\\
 45/46&1&5/4&10/3&6&17/3&16/3 .
\end{array}
\end{equation}
Write $\lambda=\ep^{1/12}$, $S_0=A^{10}-B^8$ and
$D_0=B^8-A^{10}/256$. The scaled forms of $q,p_1,p_2$ of
weights $16,16-1/3,16-2/3$ are
\begin{equation}\label{eq:scaledq}
\begin{aligned}
 Q&=D_0G,\qquad P_1=D_0 K+8\lambda AB^7G,\\
 P_2&=D_0 H+16\lambda AB^7K+56\lambda^2 A^2B^6G .
\end{aligned}
\end{equation}
To obtain $\widehat F_i=\ep^{-70} F_i$, replace all variables by
their scaled forms and multiply the last term inside the parentheses
of $F_3$ by $\lambda$. With $E=3240/23$ this gives
\begin{equation}\label{eq:eightenergy}
 \ep^{-E}\dot z=R^{144}+\ep^{124/69}
   (X^{14}G^{16}+X^{12}A^{12}K^{16})
   +\ep^{-20/23}\sum_{i=1}^3\widehat F_i^2-X^{27}R^{52}.
\end{equation}
In the scaled variables,
\begin{equation}\label{eq:eightdots}
\begin{aligned}
 \dot A&=\ep^{-1/46}R,& \dot B&=\ep^{-1/4} A,&
 \dot X&=\ep^{-55/138} R^3,\\
 \dot G&=\ep^{-1/3} K,& \dot K&=\ep^{-1/3} H .
\end{aligned}
\end{equation}
When $|A|$ is close to one the clock $B$ changes on scale $\ep^{1/4}$,
while the equations for $G,K$ have scale $\ep^{1/3}$. The
phase accumulated over a passage will thus be of order
$\ep^{-1/12}$. We use terminating decimals in exponents for
exact rationals.

\section{Restrictions on the peak at nonpositive height}\label{sec:obstruction}

Fix $T>0$. For a nonzero $u\in L^1(0,T)$ with $z(T)\le0$,
normalize by the actual maximum $m=\max_{[0,T]}x$ so that
$\max X=1$. In either model $m=0$ would give $\dot z\ge r^d$
and then $r=0$, contrary to $u\ne0$. We will use two estimates
at different stages. A bound for $|z(T)|$ in terms of $m$
holds without restricting the terminal base. To locate both
measurements we need the passage containing a maximum to reach
$X=1/2$ on either side. It suffices that $x(T)\le m/2$,
which will also allow errors in a tangent approximation.

\subsection{The speed on the passage in eleven dimensions}
Here $\ep=m^{1/238}$. We have to estimate $v$ as well as the
clock $b$ to justify the calculation of the phase in
Section~\ref{sec:model}.

\begin{proposition}\label{prop:gap}
Fix $T>0$. Consider the model motion from zero under any
nonzero $u\in L^1(0,T)$. Let $m=\max_{[0,T]} x$. If $z(T)\le0$,
then $m>0$ and $|z(T)|\le C_T m^{12408/238}$. If also
$x(T)\le m/2$, then $\ep=m^{1/238}$ satisfies
\begin{equation}\label{eq:gap}
   \dist(1/\ep,\pi\Z)\le C_T\ep
             \qquad (0<\ep<\ep_T).
\end{equation}
The constants $C_T,\ep_T>0$ are independent of the control.
\end{proposition}

We first bound $A$ and $V$ on the entire interval. Local
averaging will then determine $B$ up to orientation near
the maximum.

\par\noindent\textbf{Integral and uniform bounds.}
With \eqref{eq:weights} and $\max X=1$ we have $X^{33}\le1$
even on excursions where $x$ is negative. Since
$|R|^{138}\le \frac12|R|^{376}+C$, integration of
\eqref{eq:scaled} gives
\begin{equation}\label{eq:energy}
 \int_0^T\left(|R|^{376}+\ep^{36}|A|^{366}
       +\ep^{132}|V|^{110}
       +\ep^{-32}\sum_{i=1}^6|\widehat F_i|^2\right)\dt\le C_T .
\end{equation}
The same lower bound on the integrand of \eqref{eq:scaled} gives
$z(T)\ge-C_T\ep^{12408}$. In particular the height estimate uses
only its sign. We have $\|\widehat F_i\|_2=O(\ep^{16})$ even if
the motion contains many excursions with $x<0$.

By H\"older's inequality on any interval $J\subset[0,T]$,
for $1\le j\le376$ we have
\begin{equation}\label{eq:holder}
    \int_J |R|^j\dt\le C_T |J|^{1-j/376}.
\end{equation}
By \eqref{eq:base} and \eqref{eq:weights},
\begin{equation}\label{eq:slow}
   \dot A=\ep^{-1}R,\quad \dot V=\ep^{-15}R^3,\quad
   \dot X=\ep^{-7}R^7,\quad \dot G=\ep^{-9}R^9 .
\end{equation}
We first deduce global bounds
\begin{equation}\label{eq:global}
 \|A\|_\infty=O(\ep^{-1/8}),\quad
 \|V\|_\infty=O(\ep^{-2}),\quad
 \|B\|_\infty=O(\ep^{-7}),\quad
 \|G\|_\infty=O(\ep^{-9}).
\end{equation}
Indeed, on an interval of length $\ep^2$ containing any given point,
some value of $|A|$ is at most $C_T\ep^{-38/366}$ by
\eqref{eq:energy}. Its oscillation there is at most
$C_T\ep^{-1+2(1-1/376)}$ by \eqref{eq:holder}--\eqref{eq:slow}.
For $|V|$ use length $\ep^{20}$, an attained bound
$C_T\ep^{-152/110}$ and oscillation at most
$C_T\ep^{-15+20(1-3/376)}$. These intervals fit for small $\ep$,
also at either endpoint. Integrating $\dot B$ in \eqref{eq:three}
and $\dot G$ in \eqref{eq:slow} gives the other bounds.

\par\noindent\textbf{Estimates where $X\ge1/2$.}
On every interval $J$ of length $\ep^{20}$ we have
\begin{equation}\label{eq:osc}
 \osc_J X=O(\ep^{12}),\quad \osc_J A=O(\ep^{18}),\quad
 \osc_J V=O(\ep^4),\quad \osc_J B=O(\ep^{13}).
\end{equation}
Here $\osc_J$ denotes maximum minus minimum.
For $X,A,V$ the exponents before rounding down in
\eqref{eq:holder}--\eqref{eq:slow} are, respectively,
$-7+20(1-7/376)$, $-1+20(1-1/376)$ and $-15+20(1-3/376)$.
The last estimate uses \eqref{eq:global}. Moreover $J$ contains a
point $t_J$ with
\begin{equation}\label{eq:sample}
             \max_{1\le i\le6}|\widehat F_i(t_J)|=O(\ep^6),
\end{equation}
by averaging the sum of squares in \eqref{eq:energy}.

Fix $t$ with $X(t)\ge1/2$ and take such a $J$ containing $t$.
Then $X\ge1/4$ there. At $t_J$, the bound on $\widehat F_1$ gives
$X+B^2=A^7+O(\ep^6)$, so $A\ge c>0$.
The bound on $\widehat F_2$ then gives
$V^{34}=A^{114}+O(\ep^6)$. Since $A$ is bounded below, taking
the positive $34$th root gives
$|V|=A^{57/17}+O(\ep^6)$. These estimates transfer to $t$ with
\begin{equation}\label{eq:large}
 A\ge c,\qquad X+B^2=A^7+O(\ep^4),\qquad
                        |V|=A^{57/17}+O(\ep^4)
        \qquad(X\ge1/2).
\end{equation}
In fact $\osc_J B^2=O(\ep^6)$ by
\eqref{eq:global}--\eqref{eq:osc}, and the oscillations of
$A^7$ and $A^{57/17}$ are $O(\ep^{18-6/8})$ or smaller.

\par\noindent\textbf{Orientation and length of the passage.}
Assume now $x(T)\le m/2$. Let $I$ be the closure of the component of
$\{X>1/2\}$ containing a point of maximum. Both ends have
$X=1/2$ because $X(0)=0$ and $X(T)\le1/2$. On $I$ the continuous $V$ has
constant sign and $|V|\ge c$. Thus $B$ is strictly monotone.
By \eqref{eq:large} and \eqref{eq:global},
$|B|\le C_T\ep^{-7/16}$ there. Hence
\begin{equation}\label{eq:short}
 |I|\le C_T\ep^{5-7/16},\qquad
 \osc_I A^7\le C_T\ep^{-6/8-1}|I|^{1-1/376}=O(\ep^2).
\end{equation}
The last exponent is $-6/8-1+(73/16)(375/376)>2$.

The values of $B^2$ at both ends exceed its value at the maximum
of $X$ by $1/2+O(\ep^2)$. By monotonicity, $B$ must cross zero.
At the crossing $A^7\le1+O(\ep^4)$, while at the maximum
$A^7\ge1-O(\ep^4)$. Using \eqref{eq:short} again, we obtain
throughout $I$
\begin{equation}\label{eq:profile}
   A=1+O(\ep^2),\qquad |V|=1+O(\ep^2),\qquad
   X=1-B^2+O(\ep^2).
\end{equation}
In particular the two endpoint values of $B$ are
$\pm1/\sqrt{2}+O(\ep^2)$ in some order, and $|I|=O(\ep^5)$.

\subsection{The two zeros and the phase in eleven dimensions}
It is essential to sample near zeros of $B^2-A^7/4$ itself.
Replacing $A$ by $1$ would cost $O(\ep^2)$ before
multiplication by the possibly large $G$ in $\widehat F_4$.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:gap}]
On either side of the zero of $B$ in $I$, there is a zero of
$B^2-A^7/4$ by \eqref{eq:profile}. Choose one on each side, in
time order. At these points $B$ takes the values
$\pm1/2+O(\ep^2)$ in some order. Both points are at distance at
least $c\ep^5$ from the ends of $I$ and from each other, since
$|\dot B|\le C_T\ep^{-5}$. On intervals of length $\ep^{20}$
about them choose times $t_1<t_2$ satisfying \eqref{eq:sample}.
By \eqref{eq:profile} and \eqref{eq:three},
\begin{equation}\label{eq:duration}
             t_2-t_1=\ep^5(1+O(\ep^2)).
\end{equation}
Indeed the change in $B$ has absolute value $1+O(\ep^2)$
and $V$ has constant sign.

At both sample times, $B^2-A^7/4=O(\ep^{15})$ by
\eqref{eq:osc} for $A$ and the sharper bound
$|\dot B|\le C_T\ep^{-5}$ on $I$. By \eqref{eq:global} the product
with $G$ is $O(\ep^6)$. As $X,A$ are bounded below on $I$, we
can use $\widehat F_4$ and then $\widehat F_3$ in \eqref{eq:sample}
to obtain
\[
 Q(t_j)=O(\ep^6),\qquad
 P(t_j)^2=A(t_j)^{38}+O(\ep^6)=1+O(\ep^2)\qquad(j=1,2).
\]
Thus for $W=P+\ii A^2 Q$ there are signs $\sigma_j\in\{-1,1\}$
with $W(t_j)=\sigma_j+O(\ep^2)$.

By \eqref{eq:factors} and \eqref{eq:three}, the exact equation on
$[t_1,t_2]$ is
\begin{equation}\label{eq:complex}
 \dot W=\ii\ep^{-6}\frac{V^8}{A^{27}}W
      +2\ii A\dot A Q+
      \ep^{-6}\frac{\widehat F_5+\ii\widehat F_6}{X^7 V^{26}A^{27}} .
\end{equation}
The last term has $L^1$ norm $O(\ep^{10})$ by \eqref{eq:energy}
and \eqref{eq:profile}. For the other error,
$|2A\dot A Q|\le C|\dot A||W|$ and
\[
 \int_I|\dot A|\dt\le C_T \ep^{-1}|I|^{1-1/376}=O(\ep^3).
\]
Multiplying \eqref{eq:complex} by the integrating factor of modulus
one and applying Gronwall's inequality gives $\sup_{[t_1,t_2]}|W|\le C_T$.
Integrating once more gives
\[
 W(t_2)=e^{\ii\theta}W(t_1)+O(\ep^3),\qquad
 \theta=\ep^{-6}\int_{t_1}^{t_2} V^8 A^{-27}\dt
             =1/\ep+O(\ep)
\]
by \eqref{eq:duration} and \eqref{eq:profile}.
Consequently $|\sin\theta|=O(\ep^2)$. Since
$\dist(\theta,\pi\Z)\le(\pi/2)|\sin\theta|$, this proves
\eqref{eq:gap}.
\end{proof}

\subsection{The phase for a third-order chain}
In dimension eight the velocity $a$ may have either sign,
and $q$ is a product. We must estimate the variation of $a$
in the product rule. The limiting angle now involves
\begin{equation}\label{eq:theta}
                \Theta=\int_{-1/2}^{1/2}(1-s^8)^{2/3}\ud s>0 .
\end{equation}
\begin{proposition}\label{prop:eightgap}
Fix $T>0$ and a nonzero $u\in L^1(0,T)$ giving $z(T)\le0$
in \eqref{eq:eightbase}--\eqref{eq:eightheight}. Then
$m=\max_{[0,T]}x>0$ and $|z(T)|\le C_T m^{972/23}$.
Put $\ep=m^{3/10}$. For all sufficiently small $\ep$,
with thresholds independent of the control, we have
\begin{equation}\label{eq:eightgap}
\begin{aligned}
 x(t)\ge m/2 &\ \Longrightarrow\ |a(t)|\ge c_T\ep,\\
 x(T)\le m/2 &\ \Longrightarrow\
    \dist(\Theta\ep^{-1/12},\pi\Z)\le C_T\ep^{1/50}.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
We first identify the passage and the two measurements.
For the transport between them we will normalize $P_1$
by the instantaneous angular speed in scaled time.

\smallskip
\noindent\textbf{Step 1. Integral bounds.}
With $\ep=m^{3/10}$ we have $\max X=1$.
Since $X^{27}R^{52}\le |R|^{144}/2+C$, \eqref{eq:eightenergy}
gives $z(T)\ge-C_T\ep^E$ and
\begin{equation}\label{eq:eightintegral}
 \|R\|_{144}\le C_T,\qquad
 \|\widehat F_i\|_2\le C_T\ep^{10/23},\qquad
 \int_0^T(X^{14}G^{16}+X^{12}A^{12}K^{16})\dt
       \le C_T\ep^{-124/69}.
\end{equation}
The height estimate follows since $3E/10=972/23$.
By \eqref{eq:eightdots}, $\|A\|_\infty\le C_T\ep^{-1/46}$.

\smallskip
\noindent\textbf{Step 2. The relation near the peak.}
Take any $t$ with $X(t)\ge1/2$ and an interval $J\subset[0,T]$
of length $\ep^{0.64}$ containing it. From \eqref{eq:eightdots},
\eqref{eq:eightintegral} and H\"older's inequality we obtain
\begin{equation}\label{eq:eightosc}
 \osc_J X=O(\ep^{0.22}),\quad
 \osc_J A=O(\ep^{0.61}),\quad
 \osc_J B=O(\ep^{0.36}).
\end{equation}
The respective exponents before rounding down are
$0.64(141/144)-55/138$, $0.64(143/144)-1/46$ and
$0.64-1/4-1/46$. In particular $1/4\le X\le1$ throughout $J$.
At a point of $J$ the sum of $|\widehat F_i|$ is
$O(\ep^{10/23-0.32})$ by averaging. There $X^3=S_0+O(\ep^{0.11})$,
so $|A|\ge c$ and $|B|\le C\ep^{-5/184}$. The bounds transfer
to $J$ by \eqref{eq:eightosc}, with possibly different constants.
The changes of $A^{10}$ and $B^8$ on $J$ are respectively
$O(\ep^{0.61-9/46})$ and $O(\ep^{0.36-35/184})$. Hence
\begin{equation}\label{eq:eightpass}
  |A|\ge c,\qquad |B|\le C\ep^{-5/184},\qquad
   X^3+B^8=A^{10}+O(\ep^{0.11})\qquad(X\ge1/2).
\end{equation}

\smallskip
\noindent\textbf{Step 3. The scale of the clock.}
Assume $x(T)\le m/2$. Let $I$ be the closure of the component
of $\{X>1/2\}$ containing a maximum point. Both ends have $X=1/2$.
By \eqref{eq:eightpass}, $A$ has constant sign on $I$ and $B$
is strictly monotone. Thus
\[
 |I|\le C\ep^{1/4-5/184},\qquad
 \osc_I A^{10}\le C\ep^{-10/46}|I|^{143/144}=o(1),
\]
where $(1/4-5/184)143/144-10/46>0$. The values of $B^8$ at both
ends exceed the value at the maximum of $X$ by $7/8+o(1)$.
Therefore $B$ crosses zero. At that crossing $A^{10}\le1+O(\ep^{0.11})$,
whereas at the maximum $A^{10}\ge1-O(\ep^{0.11})$.
It follows that $|A|=1+o(1)$ and $|B|=O(1)$ on $I$.
Now $|I|=O(\ep^{1/4})$ and
$\osc_I A^{10}=O(\ep^{143/576-1/46})$ by the boundedness of $A$.
We conclude that on $I$
\begin{equation}\label{eq:eightprofile}
     |A|=1+O(\ep^{0.11}),\qquad X^3=1-B^8+O(\ep^{0.11}),
     \qquad S_0\ge1/16 .
\end{equation}

\smallskip
\noindent\textbf{Step 4. Two measurements.}
On either side of the zero of $B$ there is a zero of $D_0$,
since $B^8=7/8+O(\ep^{0.11})$ at the ends. Choose one on each
side. There $B$ equals $\pm1/2+O(\ep^{0.11})$ in some order.
The two points are separated from each other and the ends by
at least $c\ep^{1/4}$ in time by \eqref{eq:eightdots}. On $I$,
\eqref{eq:eightintegral} gives
\begin{equation}\label{eq:eightGK}
       \|G\|_{L^{16}(I)}+\|K\|_{L^{16}(I)}\le C\ep^{-31/276}.
\end{equation}
In intervals of length $\ep^{0.64}$ about the two zeros, choose
$t_1<t_2$ with
\[
 |\widehat F_2(t_j)|=O(\ep^{0.11}),\qquad |G(t_j)|=O(\ep^{-0.16}).
\]
Indeed we can average
$\ep^{-20/23}|\widehat F_2|^2+\ep^{124/69}|G|^{16}$, whose
integral on $I$ is bounded. Since $A$ is bounded, the oscillation
of $B$ on either interval is $O(\ep^{0.39})$.
By \eqref{eq:eightosc} this gives $D_0(t_j)=O(\ep^{0.39})$,
so $Q(t_j)=O(\ep^{0.23})$. Set
\[
              \Omega=S_0^{2/3}/|A|^7,\qquad W=P_1/\Omega+\ii Q .
\]
On $I$ both $\Omega$ and its reciprocal are bounded. At the two
samples \eqref{eq:eightmodel} and \eqref{eq:eightprofile} give
\[
 \frac{P_1^2}{\Omega^2}
  =\frac{X^4}{S_0^{4/3}}(A^{32}-Q^2)+O(\ep^{0.11})
  =1+O(\ep^{0.11}).
\]
Thus $W(t_j)=\sigma_j+O(\ep^{0.11})$ with $\sigma_j\in\{-1,1\}$.

\smallskip
\noindent\textbf{Step 5. Transport of the phase.}
Write $D_A=-10 A^9/256$. Differentiating \eqref{eq:scaledq}
using \eqref{eq:eightdots} gives
\begin{equation}\label{eq:eightdiff}
\begin{aligned}
 \dot Q&=\ep^{-1/3}P_1+D_A\dot A G,\\
 \dot P_1&=\ep^{-1/3}P_2+\dot A(D_AK+8\lambda B^7G),\\
 \dot\Omega/\Omega&=-(16/3)\ep^{-1/4}AB^7/S_0+
        \left((20/3)A^9/S_0-7/A\right)\dot A .
\end{aligned}
\end{equation}
In the derivative of $P_1/\Omega$ the term in $AB^7P_1$
cancels the corresponding term obtained by solving for $P_2$
in $\widehat F_3$. Put $L=(20/3)A^9/S_0-7/A$. Then
\begin{equation}\label{eq:eightrot}
\begin{aligned}
 \dot W-\ii\ep^{-1/3}\Omega W
 &=\frac{\ep^{-1/3}}{\Omega}
  \left[\frac{\widehat F_3}{X^8 A^{18} S_0}
      +\frac{S_0^{4/3}-X^4}{A^{14}} Q\right]\\
 &\quad+\dot A\left(\frac{D_A K+8\lambda B^7 G-L P_1}{\Omega}
                       +\ii D_A G\right).
\end{aligned}
\end{equation}
The first error involving $\widehat F_3$ has integral in absolute
value $O(\ep^{10/23+1/8-1/3})$. The coefficient of $Q$ has $L^1$
norm $O(\ep^{0.11-1/12})$ by \eqref{eq:eightpass}.
Finally $|P_1|\le C(|G|+|K|)$ on $I$, and by
\eqref{eq:eightGK} the last line has $L^1$ norm at most
\[
 C\ep^{-1/46-31/276}|I|^{1-1/144-1/16}=O(\ep^{0.09}).
\]
Multiplying by the integrating factor of modulus one and using
$|Q|\le|W|$ gives $\sup_{[t_1,t_2]}|W|\le C$ by absorption for
small $\ep$. Integrating \eqref{eq:eightrot} now gives
\[
 W(t_2)=e^{\ii\theta}W(t_1)+O(\ep^{0.02}),\qquad
        \theta=\ep^{-1/3}\int_{t_1}^{t_2}\Omega\dt .
\]
Changing variable to the monotone $B$ gives
\[
 \theta=\ep^{-1/12}
   \int_{\min_j B(t_j)}^{\max_j B(t_j)}
      \frac{(A^{10}-B^8)^{2/3}}{|A|^8}\ud B
  =\ep^{-1/12}\big(\Theta+O(\ep^{0.11})\big).
\]
Here \eqref{eq:eightprofile} applies throughout, and the integration
limits differ from $-1/2,1/2$ by $O(\ep^{0.11})$.
The two measurements imply $|\sin\theta|\le C\ep^{0.02}$.
Since $\dist(\theta,\pi\Z)\le(\pi/2)|\sin\theta|$ and
$0.11-1/12>0.02$, this proves \eqref{eq:eightgap}.
\end{proof}

\subsection{Disconnected values of the maximum}\label{sec:nopath}
Fix $T>0$ and suppose $z(T)\le0$ and $x(T)\le m/2$.
By \eqref{eq:eightgap} and \eqref{eq:gap} we have $m\ne m_j$
for all sufficiently large integers $j$, where
\begin{align}
 n=8\qquad &m_j=\left(\frac{\Theta}{(j+1/2)\pi}\right)^{40},
                   \label{eq:eightforbid}\\
 n=11\qquad &m_j=\big((j+1/2)\pi\big)^{-238}.
                   \label{eq:forbidden}
\end{align}
Indeed the predicted angles are then $(j+1/2)\pi$. In
dimension eleven, writing $\nu=m^{-1/238}/\pi$, we have
$\dist(\nu,\Z)\le C_T/(\pi^2\nu)<1/4$ for large $\nu$
(Figure~\ref{fig:gaps}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.1cm,y=3.9cm,>=Stealth,font=\small]
 \foreach \x in {0,1,2,3}
   \fill[curve!13] (\x-0.25,0) rectangle (\x+0.25,0.25);
 \draw[guide,->] (-0.47,0)--(3.54,0) node[right] {$\nu$};
 \draw[guide,->] (-0.42,-.035)--(-0.42,.62);
 \draw[guide,dashed] (-.42,.25)--(3.42,.25);
 \node[left] at (-.42,.25) {$1/4$};
 \node[left] at (-.42,.5) {$1/2$};
 \draw[curve,very thick] (-.4,.4)--(0,0)--(.5,.5)--(1,0)--(1.5,.5)--(2,0)--(2.5,.5)--(3,0)--(3.4,.4);
 \foreach \x/\lab in {0/j,1/{j+1},2/{j+2},3/{j+3}}{
  \draw[guide] (\x,.016)--(\x,-.016) node[below] {$\lab$};}
 \foreach \x in {0.5,1.5,2.5}{
   \draw[phase,very thick] (\x-.032,.475)--(\x+.032,.525) (\x-.032,.525)--(\x+.032,.475);}
 \node[anchor=west,curve] at (-.34,.61) {$\dist(\nu,\Z)$};
\end{tikzpicture}
\caption{For large $\nu$, the necessary bound
$\dist(\nu,\Z)<1/4$ confines $\nu$ to the shaded intervals.
Crosses mark the excluded half integers in \eqref{eq:forbidden}.}
\label{fig:gaps}
\end{figure}

In both cases $u\mapsto m$ is continuous in $L^1$, since
$r(t)=\int_0^t u$ and hence the integrals of $r^3,r^7$ vary
uniformly. A connected family containing zero and a nonzero
control under the two terminal inequalities would give an
interval of maxima containing every sufficiently small $m_j$.
Thus the only connected family satisfying the inequalities and
containing zero is the singleton. In particular the
component of zero among returns is a singleton for either
time direction. At zero the linearization moves only
$r,a,b$ in dimension eight and $r,a$ in dimension eleven,
so this return is singular.

\section{Negative loops at the permitted scales}\label{sec:resonances}

We now prescribe $\ep$ independently of the trajectory.
For a given angle change $\pi J$ between the two measurements
on the reference motion, the scales are
\begin{align}
 n=8\qquad &\ep=\left(\frac{\Theta}{\pi J}\right)^{12},
                   \label{eq:eightres}\\
 n=11\qquad &\ep=\frac1{\pi J},\qquad J=1,2,\ldots .
                   \label{eq:resonant}
\end{align}
For each model we prescribe independent forcings $\alpha_j$ in
place of $r^j$. On short cells we realize the required moments
by Lemma~\ref{lem:moment} with the data
\[
\begin{array}{c|ccc}
 n&\cJ&d_*&e\\ \hline
 8&\{1,3,5\}&3&52\\
 11&\{1,3,7,9,17,19\}&2&138 .
\end{array}
\]
We match all $d_*$ moments even for the shorter chains.
By \eqref{eq:cell} the base agrees exactly at each division
point, and the positive even moment gives a lower bound for
the gain from the negative term of the height equation.
A base loop here has both base endpoints at zero.

\subsection{Reference for the two second-order equations}\label{sec:realization}
In eleven dimensions we extend the profiles of
Figure~\ref{fig:phase} by smooth cutoffs for the rotating
coordinates and by linear ramps for $a$.
Use two intervals of length $\ep^{1/2}$ on either side of a
central interval of length $4\ep^5$. On the first interval
raise $a$ linearly from $0$ to $\ep^{34}$. Keep it fixed centrally
and reverse the ramp on the last interval. On the ramps all reference
coordinates other than $a$ are zero. We prescribe no reference $r$.

On the central interval write $s=(t-t_c)/\ep^5$, where $t_c$ is its
midpoint. Choose a fixed smooth cutoff $\chi$ supported in $(-2,2)$
and equal to $1$ on $[-1,1]$. Use bars for reference values.
In the normalization \eqref{eq:weights} prescribe
\begin{equation}\label{eq:bar}
\begin{aligned}
  \bar A&=1, & \bar B&=s\chi(s), & \bar X&=(1-s^2)_+,\\
  \bar P+\ii\bar Q&=\chi(s)\exp\big(\ii(s+1/2)/\ep\big),&
  \bar G&=\frac{\bar Q}{s^2-1/4}.
\end{aligned}
\end{equation}
The remaining normalized reference variables are
$\bar V=\partial_s\bar B$, $\bar H=\ep\partial_s\bar P$ and
$\bar K=\ep\partial_s\bar Q$, as required by \eqref{eq:three}.
The quotient is smooth at both roots by \eqref{eq:resonant}. Moreover
\begin{equation}\label{eq:G}
       \|\bar G\|_\infty\le C\ep^{-1},\qquad
       \|\partial_s\bar G\|_\infty\le C\ep^{-2}.
\end{equation}
To estimate such quotients in both models we use
\begin{equation}\label{eq:division}
 \frac{f(s)}{s-s_0}=\int_0^1 f'(s_0+\theta(s-s_0))\ud\theta
                      \qquad(f(s_0)=0).
\end{equation}
Near either root the other linear factor is bounded away
from zero. Since $\|\partial_s^j\bar Q\|_\infty=O(\ep^{-j})$
for $j=1,2$, differentiation under the integral gives
\eqref{eq:G}. All other normalized reference coordinates are
bounded independently of $J$.

Every $\widehat F_i$ vanishes on the reference. On $[-1,1]$
this follows from \eqref{eq:reference}--\eqref{eq:line}, and outside
that interval every polynomial contains $\bar X$ as a factor.
The reference variables other than $a$ start and end the central
interval at zero.

\subsection{Realization and error in the six factors}
We can track these data by matching the increments of
positions and velocities. We must also keep the cost of
the squares in \eqref{eq:scaled} below the gain on a
central interval of length comparable to $\ep^5$.

\begin{proposition}\label{prop:negative}
For every sufficiently large $J$ in \eqref{eq:resonant}, there
exists a base loop of duration $2\ep^{1/2}+4\ep^5$ with
$\|u\|_\infty\le C\ep$ and final height at most $-c\ep^{12413}$,
where $C,c>0$ are independent of $J$.
\end{proposition}
\begin{proof}
We estimate the forcings, the error in the factors and the
height in that order.

\smallskip
\noindent\textbf{Step 1. Matching the prescribed integrals.}
Partition each of the three intervals separately into cells of
length $d$ between $\ep^{32}/2$ and $\ep^{32}$. For instance divide
an interval of length $L$ into $\lceil L/\ep^{32}\rceil$ equal
parts. The reference data in physical time are
\begin{equation}\label{eq:forces}
    (\alpha_1,\alpha_3,\alpha_7,\alpha_9,\alpha_{17},\alpha_{19})=
   (\dot{\bar a},\ddot{\bar b},\dot{\bar x},
         \dot{\bar g},\ddot{\bar q},\ddot{\bar p}).
\end{equation}
The derivatives in \eqref{eq:forces} are taken almost everywhere.
In particular $\bar x$ is Lipschitz at $s=\pm1$, which suffices
for matching its increments. The ramp data are zero
except for $|\alpha_1|=\ep^{34-1/2}$. Use $\rho=\ep^{33+1/4}$ there.
On the central interval let $\rho=\gamma\ep^{33}$ with a fixed
$0<\gamma\le1$ to be chosen. Here $\alpha_1=0$, and
\eqref{eq:bar}--\eqref{eq:G} give
\begin{equation}\label{eq:forcingpowers}
\begin{array}{c|ccccc}
 j &3&7&9&17&19\\ \hline
 d_j\text{ in }\|\alpha_j\|_\infty=O(\ep^{d_j})
    &119-10&238-5&306-7&578-12&646-12\\
 33j &99&231&297&561&627
\end{array}
\end{equation}
Indeed a physical derivative costs five powers of $\ep$ in the
change of time, and differentiating the phase in $s$ costs one more.
The exponent $306-7$ includes the second bound in \eqref{eq:G}.
In every column of \eqref{eq:forcingpowers}, $d_j>33j$. The ratio
$|\alpha_1|/\rho$ on the ramps is $\ep^{1/4}$. Hence for each fixed $\gamma$ and all
small enough $\ep$ we may apply \eqref{eq:cell} on every cell.
The cells give an exact base loop and $\|u\|_\infty\le C\ep$.

\smallskip
\noindent\textbf{Step 2. Errors in the squares.}
In normalized coordinates, the following row lists exponents
$\ell$ for which the uniform error is $O(\ep^\ell)$ on the
entire loop.
\begin{equation}\label{eq:ripples}
\begin{array}{c|rrrrrrrrr}
   & A & B & V & X & G & Q & K & P & H\\ \hline
 \ell &31&44&17&25&23&47&21&45&19
\end{array}
\end{equation}
For a variable of weight $w_0$ obtained by integrating $r^j$ once,
the bound after \eqref{eq:cell} gives $32+33j-w_0$. For $B,Q,P$ it
gives $64+33j-w_0$. In particular the smallest exponent is
$32+99-114=17$.

On the central interval the only potentially unbounded normalized
variable in the factors is $G$. It occurs only in $\widehat F_4$,
linearly with coefficient depending on $X,A,B$. Their errors are
$O(\ep^{25})$ or smaller, so even after multiplication by $\bar G$
their contribution is $O(\ep^{24})$. Using the vanishing on the
reference and \eqref{eq:ripples}, we obtain
\[
     \widehat F_i=O(\ep^{17})\quad\text{centrally},\qquad
     \widehat F_i=O(\ep^{175})\quad\text{on the ramps}.
\]
For the second estimate all variables in the factors are bounded
and $X=O(\ep^{25})$ with at least seven powers in each factor.
Thus the integrals of the six squared terms in \eqref{eq:scaled}
are $O(\ep^{5+34-32})+O(\ep^{1/2+350-32})=o(\ep^5)$.

\smallskip
\noindent\textbf{Step 3. Negative displacement.}
In \eqref{eq:scaled} the integrals involving $A^{366}$ and
$V^{110}$ are $o(\ep^5)$ by boundedness. On the ramps,
$|R|\le C\ep^{1/4}$, so $\int |R|^{376}\dt=o(\ep^5)$ there.
On the central interval $|R|\le C\gamma$, giving
$\int |R|^{376}\dt\le C'\gamma^{376}\ep^5$.

For $|s|\le1/2$ we have $\bar X\ge3/4$, hence $X\ge1/2$ for
small $\ep$. Whole cells contained there have combined length
at least $\ep^5-2\ep^{32}$. On each one,
$\int R^{138}\dt\ge c_1\gamma^{138}d$ by \eqref{eq:moment}.
Wherever $X<0$, its absolute value is $O(\ep^{25})$ by
\eqref{eq:ripples} and $\bar X\ge0$. Consequently
\[
    \int X^{33}R^{138}\dt\ge
               c_2\gamma^{138}\ep^5-o(\ep^5)
\]
with $c_2>0$ independent of $\gamma$. Combining these estimates
gives the upper bound on final height
\[
  \ep^{12408+5}
       \big(C'\gamma^{376}-c_2\gamma^{138}+o(1)\big).
\]
Choose $\gamma$ so that $C'\gamma^{376}<c_2\gamma^{138}/2$, and
then take $J$ large. This proves the proposition.
\end{proof}

\subsection{Reference for the single chain}\label{sec:realizeeight}
For the eight-state model the desired profile is
$X^3=1-B^8$ where $X>0$. The loss of smoothness near
$|B|=1$ matters because the forcing of $g$ involves three
derivatives. We cut off $X$ near the two ends and estimate
the resulting error in $\widehat F_1,\widehat F_3$.

At scale \eqref{eq:eightres} use a central interval with
$s=(t-t_c)/\ep^{1/4}$ running from $-2$ to $2$, where $t_c$
is the midpoint. Add a ramp of length $\ep^{1/50}$ on each
side. Centrally take $\bar A=1,\ \bar B=s$ in the weights
\eqref{eq:eightweights}. Put $\nu=\ep^{1/5}$ and take a smooth
cutoff $\zeta_\nu$ between zero and one, equal to one for
$|s|\le1-2\nu$, vanishing for $|s|\ge1-\nu$, with derivatives
of order $j$ bounded by $C_j\nu^{-j}$. This follows by
rescaling and translating a fixed cutoff. With $\chi$ as in
\eqref{eq:bar} and $\lambda=\ep^{1/12}$ take
\begin{equation}\label{eq:eightref}
\begin{aligned}
 \bar X(s)&=\zeta_\nu(s)(1-s^8)_+^{1/3},&
 \varphi(s)&=\lambda^{-1}\int_{-1/2}^s \bar X(\sigma)^2\ud\sigma,\\
 \bar G(s)&=\frac{\chi(s)\sin\varphi(s)}{s^8-1/256},&
 \bar K&=\lambda\bar G',\qquad \bar H=\lambda^2\bar G'' .
\end{aligned}
\end{equation}
Primes in \eqref{eq:eightref} refer to $s$. At the two simple roots
of the denominator the phase equals $0$ and $\pi J$, respectively,
for $J$ large. Hence the quotient is smooth. The scales of the
derivatives agree with \eqref{eq:eightdots}. On each ramp take
$\bar x=\bar g=\bar k=\bar h=0$ and interpolate $\bar b$ by a cubic
matching its value and derivative at the central interval and zero
value and derivative at the outer endpoint. Put $\bar a=\dot{\bar b}$.
In particular on the ramps
\begin{equation}\label{eq:ramps}
 |\ddot{\bar b}|\le C\ep^{0.98},\qquad
           |\bar A|\le C,\qquad |\bar B|\le C\ep^{-0.23},
\end{equation}
by rescaling the cubic with inner data $(\pm 2\ep^{5/4},\ep)$.

On fixed small neighborhoods of the two roots the derivatives
of order $j\le4$ of $\sin\varphi$ are $O(\lambda^{-j})$ since
$\bar X$ is smooth there independently of $\nu$.
Division by $s-s_0$ at the root $s_0$ costs one derivative
by \eqref{eq:division}.
Away from the two roots,
\[
  |\bar X'|\le C\nu^{-2/3},\qquad
  |(\bar X^2)'|\le C\nu^{-1/3},\qquad
  |(\bar X^2)''|\le C\nu^{-4/3}.
\]
These follow by differentiating the cutoff and the fractional
powers separately. In particular the third derivative of the
sine is bounded by
$C(\lambda^{-3}+\lambda^{-2}\nu^{-1/3}+\lambda^{-1}\nu^{-4/3})$.
The resulting uniform estimates are
\begin{equation}\label{eq:eightder}
 \|\bar G^{(3)}\|_\infty\le C\ep^{-7/20},\qquad
 |\bar G|+|\bar K|+|\bar H|\le C\lambda^{-1}.
\end{equation}
For the first estimate the loss near the roots is
$\lambda^{-4}=\ep^{-1/3}$. For the second, all three quantities
are $O(1)$ outside the root neighborhoods, since
$\lambda\nu^{-1/3}\le1$.

At the reference values, $\bar Q=\chi\sin\varphi$,
$\bar P_1=\lambda\bar Q'$ and $\bar P_2=\lambda^2\bar Q''$.
All three are uniformly bounded. For $|s|\le1$,
\[
       \bar P_1=\bar X^2\cos\varphi,\qquad
       \bar P_2=-\bar X^4\sin\varphi+\lambda(\bar X^2)'\cos\varphi .
\]
Hence $\widehat F_2$ vanishes. Where $\bar X^3=1-s^8$ in the
interior, $\widehat F_1$ and $\widehat F_3$ vanish too, since
$(1-s^8)(\bar X^2)'=-(16/3)s^7\bar X^2$.
Where $\bar X=0$ all three $\widehat F_i$ vanish. On the remaining strips
$\bar X=O(\nu^{1/3})$ and $1-s^8=O(\nu)$. Thus on the entire reference
\begin{equation}\label{eq:eightresidual}
    \widehat F_1=O(\nu^7),\qquad \widehat F_2=0,\qquad
                       \widehat F_3=O(\nu^{8/3}).
\end{equation}

\subsection{Realization and error in the three factors}
We now control the additional errors from matching
$\ddot{\bar b},\dot{\bar x},\bar g^{(3)}$ on cells. Recall
$E=3240/23$ from \eqref{eq:eightenergy}.

\begin{proposition}\label{prop:eightneg}
At each sufficiently small scale \eqref{eq:eightres} a base loop
of duration $2\ep^{1/50}+4\ep^{1/4}$ has amplitude at most
$C\ep^{1/50}$ and terminal height at most $-c\ep^{E+1/4}$.
\end{proposition}
\begin{proof}
We first match the base data, then estimate the tracking errors
and integrate the height equation.

\smallskip
\noindent\textbf{Step 1. Matching.}
Partition each of the three intervals into cells of length $d$
between $\ep^{0.95}/2$ and $\ep^{0.95}$ by rounding up the number
of equal cells. Use \eqref{eq:cell} for
\[
         (\alpha_1,\alpha_3,\alpha_5)
            =(\ddot{\bar b},\dot{\bar x},\bar g^{(3)}).
\]
On the ramps take $\rho=C_0\ep^{0.98}$ with $C_0$ large by
\eqref{eq:ramps}. Centrally take $\rho=\gamma\ep^{45/46}$ for
a fixed $0<\gamma\le1$. Here $\alpha_1=0$, and
\[
  |\alpha_3|\le C\ep^{10/3-1/4-2/15}=C\ep^{2.95},\qquad
  |\alpha_5|\le C\ep^{6-3/4-7/20}=C\ep^{4.9}.
\]
These exponents exceed $3(45/46)$ and $5(45/46)$, respectively.
For each fixed $\gamma$, the required data are small for all
sufficiently large $J$. The resulting base loop is exact, with
amplitude $O(\ep^{45/46-0.95})=O(\ep^{1/50})$.

\smallskip
\noindent\textbf{Step 2. Tracking errors.}
For a variable of weight $w_0$ obtained after $i$ integrations
of $r^j$, the normalized error is $O(\ep^{0.95i+j\alpha-w_0})$
when $\rho$ has exponent $\alpha$. Thus the following entries
are lower bounds on the exponents.
\begin{equation}\label{eq:eighttrack}
\begin{array}{c|rrrrrr}
    & A&B&X&G&K&H\\ \hline
 \text{central}&0.92&1.62&0.55&1.74&1.12&0.50\\
 \text{ramps}&0.92&1.62&0.55&1.74&1.12&0.51
\end{array}
\end{equation}
On the central interval all of $A,B,X$ are bounded.
An error in $A,B$ in \eqref{eq:scaledq} can be multiplied by
$O(\lambda^{-1})$ by \eqref{eq:eightder}. Since $0.92-1/12>0.50$,
the changes in $Q,P_1,P_2$ are still $O(\ep^{0.50})$.
These quantities were bounded on the reference. By
\eqref{eq:eightresidual} and $8/15>0.50$ we obtain
$\widehat F_i=O(\ep^{0.50})$ for all three factors.

On the ramps $\bar G=\bar K=\bar H=\bar X=0$.
From \eqref{eq:ramps} and \eqref{eq:eighttrack},
$|D_0|+|S_0|\le C\ep^{-1.84}$ and
\[
 Q=O(\ep^{-0.10}),\qquad
 P_1=O(\ep^{-0.72}),\qquad P_2=O(\ep^{-1.33}).
\]
In the last two bounds the terms with $B^7$ and $B^6$ are smaller
by \eqref{eq:scaledq}. Consequently $\widehat F_i=O(\ep)$
on the ramps. Indeed the three exponents are bounded below by
$18(0.55)-1.84$, $5(0.55)-2(0.72)$ and
$8(0.55)-1.84-1.33$, all greater than one.

\smallskip
\noindent\textbf{Step 3. Integrating \eqref{eq:eightenergy}.}
The scaled squares contribute at most
$C\ep^{-20/23}(\ep^{1/4+1}+\ep^{1/50+2})=o(\ep^{1/4})$.
Since $A,X$ are bounded and $G,K=O(\ep^{-1/12})$, the additional
two positive terms contribute $O(\ep^{124/69-16/12})=o(\ep^{1/4})$.
The ramp contribution of $R^{144}$ is
$O(\ep^{1/50+144(0.98-45/46)})=o(\ep^{1/4})$.
The central contribution is at most $C\gamma^{144}\ep^{1/4}$.

For $|s|\le1/2$, $X\ge1/2$ for large $J$. The whole cells contained
there have total length at least $\ep^{1/4}-2\ep^{0.95}$. By
\eqref{eq:moment} with $e=52$ they contribute at least
$c\gamma^{52}\ep^{1/4}$ to $\int X^{27}R^{52}\dt$. Wherever $X<0$,
$|X|=O(\ep^{0.55})$ since $\bar X\ge0$. As $R$ is bounded, the
loss there is $o(\ep^{1/4})$. The constants $c,C$ in the two
central contributions are independent of $\gamma$. Choosing
$\gamma$ small enough that $C\gamma^{144}<c\gamma^{52}/2$ and
then $J$ large proves the assertion.
\end{proof}

\section{Exact steering at all small times}\label{sec:finish}

In both systems $z$ occurs in no right-hand side, and the
loops of Section~\ref{sec:resonances} close exactly in the base.
We can therefore compute the height change of a terminal
correction before choosing the loop that will precede it.
For the perturbations in Lemma~\ref{lem:inverse} the two
choices had to be made together.

Here are the exponents used in both dimensions. A positive
loop of duration $\tau$ gives at least $c\tau^b$ in height.
At a resonant scale $\ep$ we fill a height interval of radius
$c\ep^l$. The base correction costs $O(\ep^a)$ in amplitude
and changes height by $O(\ep^k)$. The full duration is
$O(\ep^{1/s})$, giving ball exponent $N=sl$ and tangent
order $j_*=N+1$ in Section~\ref{sec:examples}.
\begin{equation}\label{eq:table}
\begin{array}{c|rrrrrr}
 n& b&l&a&k&s&j_*\\ \hline
 8&289&142&7&240&50&7101\\
 11&753&12413&399&16000&2&24827
\end{array}
\end{equation}
Here the letters $a,b,k$ in the table denote exponents only.

\subsection{An interval of attainable heights}
We need to balance the two signs at the same time scale.
For $0\le t\le\tau$ take $r(t)=\tau^2\phi(t/\tau)$ with the
profile of Lemma~\ref{lem:moment}, using $d_*=3$ in dimension
eight and $d_*=2$ in dimension eleven. All required odd moments
vanish. We obtain a base loop with $\|u\|_\infty=O(\tau)$.
Write $H(\tau)$ for its height. Rescaling $t=\tau s'$ and
integrating successively shows that $H$ is polynomial in
$\tau$ with $H(0)=0$. The positive contribution
$\int_0^\tau r^d\dt=\tau^{2d+1}\int_0^1\phi^d$ dominates
the only possible loss, since
\[
\begin{aligned}
 n=8 &\qquad \|x\|_\infty=O(\tau^7),&
 \int_0^\tau |x|^{27}r^{52}\dt&=O(\tau^{294}),\\
 n=11 &\qquad \|x\|_\infty=O(\tau^{15}),&
 \int_0^\tau |x|^{33}r^{138}\dt&=O(\tau^{772}).
\end{aligned}
\]
Since $2d+1=b$ in each row, $H(\tau)\ge c\tau^b$ for small $\tau>0$.

Now let $\ep$ satisfy \eqref{eq:eightres} or \eqref{eq:resonant},
respectively. To obtain a positive height at least $c\ep^l$, take
\begin{equation}\label{eq:loopduration}
 \tau=\begin{cases}
 \ep^{142/289}& n=8,\\
 \ep & n=11 .
 \end{cases}
\end{equation}
Then $\tau^b\ge\ep^l$ and $\tau\le\ep^{1/s}$ for $0<\ep<1$,
since $142/289>1/50$ and $753<12413$. In particular the positive
loop fits the time and amplitude bounds at this scale.
By Propositions~\ref{prop:eightneg} and~\ref{prop:negative} the
corresponding negative loops have heights at most
$-c\ep^{3240/23+1/4}$ and $-c\ep^{12413}$. In particular
$3240/23+1/4<142$. Replacing $r$ by $\sigma r$ for
$0\le\sigma\le1$ multiplies each chain driven by $r^j$ by
$\sigma^j$ and preserves the zero base endpoint. The height
varies continuously, starting at zero. Applying the intermediate
value theorem to each of the two loops shows that all heights in
\begin{equation}\label{eq:heightinterval}
              [-c_3\ep^l,c_3\ep^l]
\end{equation}
are attained for some $c_3>0$. The duration and amplitude are
$O(\ep^{1/s})$, with the stronger amplitude $O(\ep)$ in dimension
eleven. This argument gives the range of heights at each
fixed scale. The gaps proved in Section~\ref{sec:nopath}
exclude a continuous choice of negative loops through zero.

\subsection{A small correction for the base}
For any sufficiently small $\ep>0$, without imposing resonance,
let $|\eta_*|\le\ep^l$. We claim that in time $2\ep$ we can
reach $\eta_*$ from zero in the base, with
\begin{align}
 n=8:\quad &
 \|r\|_\infty\le C\ep^8,\quad
 \|u\|_\infty\le C\ep^7,\quad |\Delta z|\le C\ep^{240},
 \label{eq:eightcorr}\\
 n=11:\quad &
 \|r\|_\infty\le C\ep^{400},\quad
 \|u\|_\infty\le C\ep^{399},\quad |\Delta z|\le C\ep^{16000}.
 \label{eq:basecost}
\end{align}

On the second interval of length $\ep$ prescribe a linear ramp
from zero to the required $r_*$. Backward integration from the
terminal data determines the other base values at the join.
All are $O(\ep^l)$, since $|r_*|\le\ep^l$ and the remaining base
equations integrate positive powers of $r$ successively.

On the first interval use Lemma~\ref{lem:moment} with cell length
$\ep$, amplitude $\rho=\ep^{a+1}$ and the odd powers for the
corresponding model. If $c_{j,i}$ is the required value after
$i$ integrations of $r^j$, the moment equations are
\begin{equation}\label{eq:eightmom}
 \sum_{\ell=0}^{i-1}(-1)^\ell\binom{i-1}{\ell}\mu_{j,\ell}
          =\frac{(i-1)!\,c_{j,i}}{\ep^i\rho^j}.
\end{equation}
Indeed the left side is the moment with kernel $(1-t)^{i-1}$
in unit time. Each chain has its own power $j$. Its matrix is
triangular with diagonal entries $\pm1$ and we set the unused
moments to zero. For example a position and velocity $(b_1,v_1)$
with acceleration $r^j$ require
\[
 \mu_{j,0}=\frac{v_1}{\ep\rho^j},\qquad
 \mu_{j,1}=\mu_{j,0}-\frac{b_1}{\ep^2\rho^j}.
\]
The right sides of \eqref{eq:eightmom} are
$O(\ep^{142-3-8\cdot5})$ and $O(\ep^{12413-2-400\cdot19})$,
respectively. Both tend to zero. The profiles thus depend
continuously on the data and satisfy the claimed bounds on $r,u$.
Every base coordinate is $O(\rho)$. All monomials in the height
velocity have degree at least $30$ in \eqref{eq:eightheight}
and at least $40$ in \eqref{eq:height}. This gives the two bounds
on $\Delta z$.

\subsection{The choice of scale and the bounded fields}\label{sec:clock}
The resonant scales are sufficiently close to give the same
power bound at every small time. The forbidden peaks in
\eqref{eq:eightforbid} and \eqref{eq:forbidden} still preclude
a based choice on the negative $z$-axis.

\begin{proof}[Proof of Theorem~\ref{thm:example}]
\textbf{(1)}
At a resonant scale take $w_*=(\eta_*,z_*)$ with
$|w_*|\le c_4\ep^l$, $0<c_4<\min(1,c_3/2)$.
Compute $\Delta z$ for the terminal correction to $\eta_*$.
Since $k>l$, the height $z_*-\Delta z$ belongs to
\eqref{eq:heightinterval} for small $\ep$. Preceding the correction
by a base loop of this height gives exactly $w_*$. Both duration
and amplitude are at most $C_0\ep^{1/s}$ with $C_0\ge1$.

For small $T$ we take the largest resonant scale at most
$(T/C_0)^s$. Successive scales in decreasing order have ratio at
least $\nu_8=2^{-12}$ and $\nu_{11}=1/2$, respectively. Thus
\[
      \nu_n(T/C_0)^s\le\ep\le(T/C_0)^s,\qquad
      c_4\ep^l\ge c_4(\nu_n C_0^{-s})^l T^{sl}.
\]
In particular for $n=11$ this is the choice
$J=\lceil C_0^2/(\pi T^2)\rceil$, $\ep=1/(\pi J)$.
Initial waiting and reversal give the stated null controls for
$N=7100$ and $N=24826$. For $T\le1$ the amplitude bound gives
$\|u\|_1\le T^2$ and $\|u\|_p\le T$ for all $p$. For larger horizons
we use a shorter motion and wait at zero.

\par\noindent\textbf{(2)}
Reversal of a based choice for $-\lambda e_z$ would give a
continuous path from zero in the controls of the model,
with $x(T)=0$ and $z(T)\le0$. This contradicts
Section~\ref{sec:nopath}.

\par\noindent\textbf{The bounded variants.}
For each triple $(n,d,N)$ put $\omega(w)=(1+|w|^{2d})^{-1}$ and replace the drift in
the null equation of \eqref{eq:null} by $-\omega\cD$. Both fields are real analytic
and bounded, with bounded first derivatives by the degree of $\cD$.
In particular all solutions with integrable controls exist on the
entire prescribed interval.
For a trajectory of the modified system the clock
\[
        s(t)=\int_0^t \omega(w(\xi))\,\mathrm d\xi
\]
has positive continuous derivative, bounded away from zero on
the trajectory. In this clock we recover the polynomial null equation
with control $\tilde u(s(t))=u(t)/\omega(w(t))$, so
$\|\tilde u\|_1=\|u\|_1$ and $s(T)\le T$. Any null motion of the
modified system can therefore be reversed and padded at zero
to give a model motion of duration $T$ with the same peak.
For the modified system the peak still varies continuously under
convergence of initial states and controls, by the trajectory
estimate in Section~\ref{sec:rank}. The forbidden values
\eqref{eq:eightforbid} or \eqref{eq:forbidden} give the very same contradiction.

Conversely, apply the polynomial construction with horizon $T/2$.
The trajectories converge uniformly to zero as $T\to0$, by the
successive integrations and the amplitude bound. Thus
$\omega\ge1/2$ on them for small $T$. The inverse change of clock
takes time at most $T$, multiplies the instantaneous control by
$\omega\le1$ and leaves the endpoints unchanged. Padding after
arrival gives part (1) with a smaller constant $c$.
\end{proof}

\section{Continuous variations and exact initial rays}\label{sec:examples}

For the examples of Theorem~\ref{thm:example} we can locate
the obstruction to selection more precisely. We first consider
a continuous choice whose value at zero is free but is required
to vary continuously with time. We then compare continuous
tangent variations with based choices of exact controls on
initial rays at fixed time.

\subsection{The value at zero as the horizon varies}
Consider either polynomial model with compact control set
$[-1,1]$, as in \cite[Theorem~A and \S11, question~(8)]{Boarotto}.
For every $T>0$ the endpoint from zero has an $L^1$-continuous
local right inverse $V_T$ near target zero with
$\|V_T(y)\|_\infty\le1$. Indeed Theorem~\ref{thm:example}(1)
gives $\mathsf N_\infty$ for the null system. Reverse the
unbased choice of Theorem~\ref{thm:point} with $p=\infty$
and $\eta=1$.

Every such inverse has $V_T(0)\ne0$ by
Theorem~\ref{thm:example}(2). For no $T_*>0$ can
$T\mapsto V_T(0)$ be continuous on $(0,T_*]$ in $L^1(0,T_*)$
after extension by zero. The extended controls are returns of
duration $T_*$ with $L^1$ norms at most $T$. They would extend
continuously to zero at $T=0$, contrary to
Section~\ref{sec:nopath}. The radii of the domains of the
right inverses can shrink arbitrarily fast in this argument.

\subsection{Pointwise and continuous tangent directions}
We return to the original direction of time to compare
\cite[Definitions~4.4 and 4.18]{Marbach}. Write
$E_T^\pm(u)$ for the endpoint from zero with control $u$ and
drift $\pm\cD$ or, for the bounded system, $\pm\omega\cD$.
For $j\ge1$ let $K_j$ consist of the $\xi\in\R^n$ for which
there are controls $u_T$ satisfying, for all sufficiently small $T>0$,
\begin{equation}\label{eq:tangent}
       \|u_T\|_1\le T,\qquad E_T^-(u_T)=T^j\xi+O(T^{j+1}).
\end{equation}
For $K_j^{\rm cont}$ we require in addition continuity of $T\mapsto u_T$
in $L^1(0,\infty)$ after extension by zero. For integer $j$ this
is \eqref{eq:var} with $p=1$ and drift $-\cD$ or $-\omega\cD$.
It suffices to give this
family on $(0,T_1]$ since one can keep the same extended control
for $T\ge T_1$.

\begin{proposition}\label{prop:tangents}
For each polynomial null system constructed for
Theorem~\ref{thm:example} and its bounded variant, with $j_*=N+1$,
\[
    K_{j_*}=\R^n,\qquad
    K_{j_*}^{\rm cont}=\bigcup_{j\ge1} K_j^{\rm cont}
                       =\{\xi\in\R^n:\xi_z\le0\}.
\]
\end{proposition}

\begin{proof}
\textbf{Pointwise variations.}
For $\check u(t)=-u(T-t)$ and $\|u\|_1\le T$ we have
\begin{equation}\label{eq:tangent-reversal}
   |E_T^-(u)+E_T^+(\check u)|
     \le CT\min\big\{|E_T^-(u)|,|E_T^+(\check u)|\big\}
     \qquad(0<T\ll1).
\end{equation}
Indeed the motion with positive drift from $E_T^-(u)$ under
$\check u$ ends at zero. Comparing its endpoint with that from
zero by \eqref{eq:additive} gives the first bound. Interchanging
the signs gives the second.
For any fixed $\xi$, Theorem~\ref{thm:example}(1) and reversal
give $E_T^+(\check u_T)=-T^{j_*}\xi$ for small $T$ with
$\|u_T\|_1\le T$. Thus \eqref{eq:tangent-reversal} gives $K_{j_*}=\R^n$.

\par\noindent\textbf{Exclusion for continuous variations.}
Suppose next that $\xi\in K_j^{\rm cont}$ with $\xi_z>0$.
By \eqref{eq:tangent-reversal} the reversed controls give
$E_T^+(\check u_T)=-T^j\xi+O(T^{j+1})$. Pad initially at zero to
time $1$ for $T<1$. The padded controls are the negatives of the
reflections on $[0,1]$ of the extended $u_T$. They vary continuously
and tend to zero in $L^1$. Thus the peak $m(T)$ is continuous and
tends to zero. In the bounded case the clock change in
Section~\ref{sec:clock} also applies with positive drift and
preserves this peak and the endpoint. Consequently
Proposition~\ref{prop:eightgap} or \ref{prop:gap} at horizon $1$ gives
\begin{equation}\label{eq:heightpeak}
    c T^j\le |z(1)|\le C m(T)^{\kappa},\qquad
    \kappa=\begin{cases}972/23& n=8,\\12408/238& n=11.\end{cases}
\end{equation}
In particular $|x(1)|=O(T^j)=o(m(T))$. Thus $m(T)>0$ cannot
approach zero continuously, by \eqref{eq:eightforbid} or
\eqref{eq:forbidden}.

\par\noindent\textbf{Continuous variations on the closed half-space.}
Finally fix $\xi_z\le0$ and use the polynomial model first.
In the notation of \eqref{eq:table}, let $H(\tau)$ be the height
of the positive loop of duration $\tau$ and set $\ep=T^s$.
Since $H(0)=0$ and its first nonzero coefficient is positive,
$H$ is strictly increasing near $0$ on the right. Choose
\[
   \tau=H^{-1}(-T^{j_*}\xi_z)=O(T^{j_*/b})=o(T),
\]
omitting this loop if $\tau=0$. Follow it by the base correction
\eqref{eq:eightcorr} or \eqref{eq:basecost} with
$\eta_*=-T^{j_*}\xi_{\rm b}$, where $\xi_{\rm b}$ is the
projection onto the base.
No resonance condition enters this correction. Its hypothesis holds
for small $T$ since $j_*=sl+1$, and $sk>j_*+1$.
The motion fits in time $T$ with initial padding and has amplitude
$O(\tau+T^{sa})=o(T)$.

These controls and their time reversals with sign change vary
continuously in $L^1$ after extension by zero. Indeed the prescribed
moments in the correction depend continuously on $T>0$, and
Lemma~\ref{lem:moment} gives continuous dependence of the profiles
in $C^1$. We use the continuity of translation and dilation
as in Proposition~\ref{prop:arcs}. The same controls work for the bounded system. Their
$L^1$ norms are $O(\tau^2+T^{s(a+1)})=O(T^v)$ with $v=49$
in dimension eight and $v=65$ in dimension eleven. The states
are $O(T^v)$ by \eqref{eq:flow}. Since $1-\omega(w)\le|w|^{2d}$,
the change in the endpoint is $O(T^{1+2dv})$ by Gronwall's
inequality, with $2dv>j_*$. Thus the endpoint for positive
drift in either system is $-T^{j_*}\xi+O(T^{j_*+1})$. By
\eqref{eq:tangent-reversal} the reversed controls satisfy \eqref{eq:tangent}
with $j=j_*$.
\end{proof}

\subsection{The behavior on the boundary}\label{sec:boundary}
Theorem~\ref{thm:example}(1) gives pointwise exact steering near
zero on every ray. The estimate for $a$ when $x\ge m/2$ will
exclude a based choice on each boundary ray, even though
Proposition~\ref{prop:tangents} gives continuous tangent
variations in every boundary direction.

\begin{theorem}\label{thm:rays}
For each polynomial null system constructed for
Theorem~\ref{thm:example} and its bounded variant, for every
$1\le p\le\infty$,
\begin{equation}\label{eq:halfspace}
                        \Cp=\{\xi:\xi_z\le0\}.
\end{equation}
For each $T>0$ and every unit vector $v$, a local $L^1$-continuous
choice of exact null controls on the initial ray $\lambda v$,
$\lambda\ge0$, with value zero at $\lambda=0$, exists if and only
if $v_z>0$. On the excluded rays the impossibility holds without
any norm bound. With $k,l$ as in \eqref{eq:table}, a single choice works on
\begin{equation}\label{eq:cusp}
     \{0\}\ \cup\
      \{w=(\eta,z):0<|w|<\delta_T,\ z>C|w|^{k/l}\}
\end{equation}
with amplitude tending to zero at the origin.
\end{theorem}

\begin{proof}
\textbf{The endpoint cone.}
The variations for $\xi_z\le0$ in Proposition~\ref{prop:tangents}
have amplitude $O(\tau+T^{sa})=o(T)$. Padding at the end, as
in the proof of Theorem~\ref{thm:power} $(2)\Rightarrow(3)$,
gives \eqref{eq:cone} for every $p$ and every nonzero such $\xi$.

If $\xi_z>0$, choose the tolerance in \eqref{eq:cone} so that
each nonzero member of a witness has an endpoint with
$z$-component at least a fixed positive fraction of its norm.
By \eqref{eq:tangent-reversal}, for small $h$ the reversal of
each such member has endpoint with $z<0$ and $|x|\le C|z|$.
The zero control has zero endpoint and zero peak. For the
bounded systems, the clock change of Section~\ref{sec:clock}
preserves the endpoint and peak of every motion. Pad the
resulting reversed motions initially to
time $1$. By Propositions~\ref{prop:eightgap} and~\ref{prop:gap},
with $\kappa$ as in \eqref{eq:heightpeak},
\[
                    |x|\le C|z|\le C' m^{\kappa}.
\]
All peaks tend uniformly to zero with $h$ by \eqref{eq:flow}, so
$x\le m/2$ for all these motions when $h$ is small. The peak is
continuous on the original family since reversal is an isometry
and the clock does not change the maximum. A connected family
containing zero and a nonzero control would have to attain the
forbidden peaks at horizon $1$. This proves \eqref{eq:halfspace}.

\smallskip
\noindent\textbf{Exclusion on initial rays.}
Fix $T$ and suppose $v_z\le0$. Reversing a based choice on
$\lambda v$ gives motions from zero with
$(a(T),x(T),z(T))=\lambda(v_a,v_x,v_z)$ and peaks $m(\lambda)$
continuous at and near zero, tending to zero. For the bounded
system use the polynomial clock and initial padding to $T$,
as above. For $\lambda>0$ each control is nonzero by uniqueness,
so $m(\lambda)>0$. If $x(T)>m/2$ along a sequence $\lambda\downarrow0$,
then $v_x>0$ and $\lambda\le m/v_x$. By
\eqref{eq:eightgap} or \eqref{eq:large}, both valid without an
upper bound on $x(T)$ relative to $m$ for this estimate, we have
\[
      c m^\rho\le |a(T)|=\lambda |v_a|\le m |v_a|/v_x,\qquad
      \rho=\begin{cases}3/10&n=8,\\34/238&n=11.\end{cases}
\]
This is impossible for small $m$. Thus $x(T)\le m/2$ for all
sufficiently small $\lambda$, contradicting \eqref{eq:eightforbid}
or \eqref{eq:forbidden}.
This includes the entire boundary $v_z=0$.

\smallskip
\noindent\textbf{Construction on \eqref{eq:cusp}.}
Use the reversed equation. Put $\ep=|w|^{1/l}$ for $w\ne0$
and take the base correction \eqref{eq:eightcorr} or
\eqref{eq:basecost} for $\eta$. Its
height satisfies $|\Delta z|\le C_1|w|^{k/l}$. For
$C>2C_1$ in \eqref{eq:cusp}, precede this correction by the
positive loop of duration $H^{-1}(z-\Delta z)$ from the proof of
Proposition~\ref{prop:tangents}. The endpoint is exactly $w$.
The duration and the amplitude tend to zero. The base correction
depends continuously on $w\ne0$ in $L^1$ after extension, by
Lemma~\ref{lem:moment} and continuity of translation and dilation.
So does the positive loop, since its duration is continuous.
Padding and reversal give the desired choice.

For the bounded system first fit the polynomial motions into
$T/2$ with initial padding. On decreasing $\delta_T$ we have
$1/2\le\omega\le1$. Change the clock by
$t(s)=\int_0^s\omega(w(\sigma))^{-1}\ud\sigma$ and pad
initially to $T$. Under $L^1$ convergence of the controls
the trajectories converge uniformly, so the new time
functions converge in $C^1$ and their inverses uniformly
on common ranges. Here the new input at $t(s)$ is
$\omega(w(s))u(s)$. With fixed trajectory the weighted change
of variables is an $L^1$ isometry. Thus the approximation
argument in Section~\ref{sec:bothclocks} applies, including
zero extension and translation for padding. Amplitudes do
not increase. Every ray with $v_z>0$ enters \eqref{eq:cusp}
near zero since $k/l>1$.
\end{proof}

In the four-dimensional half-space case of
Theorem~\ref{thm:polycone}, the polynomial cone of the reversed
system gives based choices in strict interior sectors. To obtain
$\Sel$ it suffices to have a based choice on one opposite ray
at arbitrarily small times. The ray may depend on the time.

For the systems of Theorem~\ref{thm:example}, the cone $\Cp$
for the original drift is the half-space \eqref{eq:halfspace}.
Fix a horizon and a unit vector $v$. Every sufficiently small
point of the initial ray $\R_+v$ admits an exact null control.
By Theorem~\ref{thm:rays}, a based choice on this ray exists
exactly when $v_z>0$.
In particular, continuous tangency on the boundary coexists
with failure of a based choice there.

In dimension five, Theorem~\ref{thm:five} gives the upper bound
in \eqref{eq:dimension} by excluding a based choice on the negative
$z$-axis despite \eqref{eq:ball}. It remains open whether
$\Nul$ implies $\Sel$ in dimension four for analytic systems
with one input.

\appendix
\section{The singular equation for one or two heights}\label{sec:singular}

We prove Theorem~\ref{thm:ode}. The contraction giving a bounded
solution also tells us how close that solution can come to a
given definable curve. We will use this information to find
a box on which the equation becomes analytic after taking a
root of $x$. Throughout the proof $\kappa=1$ or $2$ and all
real and complex boxes use the maximum norm. In addition to the
results in Section~\ref{sec:cells}, we use subanalytic preparation
in the form stated at \eqref{eq:prep}. We derive the uniform
extension on rescaled boxes in Lemma~\ref{lem:boxes}.

\subsection{Existence and the leading term of a difference}
For \eqref{eq:briot} the integral equation for a bounded solution
is
\begin{equation}\label{eq:operator}
             b(x)=\int_0^1 t^{a-1}V(tx,b(tx))\ud t .
\end{equation}
On a sufficiently short interval the right-hand side maps the
closed unit ball of bounded measurable functions into itself and
contracts in the supremum norm by $L/a<1$. Here definable
functions are Borel measurable by cell decomposition. The fixed
point tends to zero. Substituting $z=tx$ gives local absolute
continuity and the equation a.e. Conversely integration of
$(x^a b)'$ gives \eqref{eq:operator} for every bounded solution in
the box.

Let $c(x)\to0$ be any definable vector curve. We claim that
either $b=c$ as germs or
\begin{equation}\label{eq:dist}
               b-c=x^\gamma(w+o(1)),\qquad
                  \gamma\in\mathbb Q_{>0},\quad w\ne0 .
\end{equation}
Indeed $c$ is eventually analytic for $x>0$ and $xc'\to0$
by its Puiseux expansion. Thus $R(x)=V(x,c)-xc'-a c$ is
definable and tends to zero by uniform decay of $V$. If $R=0$
the claim follows from uniqueness. Otherwise the least Puiseux
order of its nonzero components gives $\gamma\in\mathbb Q_{>0}$
and $R=x^\gamma(R_0+o(1))$ with $R_0\ne0$.
Subtracting the integral equations for $b,c$ gives
$\sup_{0<y\le x}|b(y)-c(y)|=O(x^\gamma)$, since the error term
has this bound and the difference term has factor $L/a<1$.
The scaled differences
\[
 V_x(v)=x^{-\gamma}\{V(x,c+x^\gamma v)-V(x,c)\}
\]
are equi-Lipschitz. For each fixed $v$ the arguments lie in
the box for small $x$, and $V_x(v)$ is definable in $x$ since
$\gamma$ is rational. The bound $|V_x(v)|\le L|v|$ and
Section~\ref{sec:cells} give a limit $V_*(v)$. A finite net
gives uniform convergence on compact sets. The equation
$(a+\gamma)w=V_*(w)+R_0$ has a unique solution by contraction,
with $w\ne0$ since $V_*(0)=0$. Put $u=x^{-\gamma}(b-c)$. Its
integral equation has integrand
$t^{a+\gamma-1}\{V_{tx}(u(tx))+(tx)^{-\gamma}R(tx)\}$.
Subtract the constant solution of the limiting integral equation
to obtain
\[
 \sup_{0<y\le x}|u(y)-w|
 \le \frac{L}{a+\gamma}\sup_{0<y\le x}|u(y)-w|+o(1).
\]
This proves \eqref{eq:dist}. It gives a leading term for the
whole vector. Individual components could have much smaller
errors. To use this information in a system, we need a
fiberwise description of where analyticity may fail.

\subsection{Analyticity on rescaled boxes}
We use the preparation theorem of Lion and Rolin
\cite[Theorem~1 in \S0.4 and \S1]{LR} in the globally subanalytic
form of \cite[Definition~2.14 and Fact~2.15, p.~17]{Opris}.
Let finitely many real-valued definable functions have a common
definable domain in $(t,y)$ with last coordinate $y\ne0$ scalar.
There is a finite cell decomposition of this domain with a common
definable center $\xi(t)$ on each cell. On that cell $y-\xi(t)$
has strict constant sign and each function has the form
\begin{equation}\label{eq:prep}
 a(t)|y-\xi(t)|^\alpha
 U\left((b_j(t)|y-\xi(t)|^{\beta_j})_{j=1}^l\right),
\end{equation}
where $\alpha,\beta_j\in\mathbb Q$ and $a,b_j$ are definable.
The coefficient $a$ is identically zero or nowhere zero. All
arguments of $U$ lie in $[-1,1]$, and $U$ is analytic and
positive on a neighborhood of the closed argument cube.
Either $\xi=0$ or $|y-\xi(t)|\le c|y|$ for a constant $c<1$.
In particular, if the fiber at fixed $t$ contains an interval
adjacent to $0+$, letting $y\downarrow0$ gives $\xi(t)=0$.

Write $D_x$ for the fiber of a set $D$ at $x$. We first
construct the exceptional set and prove a uniform extension
on boxes separated from it.
\begin{lemma}\label{lem:boxes}
Let $V$ be as in Theorem~\ref{thm:ode}. There is a definable
set $D$ with $\dim D_x\le \kappa-1$ for each $x$, containing
the boundary of the unit box in each fiber, with the following
property. Let $p(x)$ be a definable curve in the box,
$\delta(x)>0$ definable, with
$\dist(p(x),D_x)\ge c\delta(x)$ for some $c>0$.
Then
\begin{equation}\label{eq:boxdiff}
        \frac{V(x,p(x)+\delta(x)u)-V(x,p(x))}{\delta(x)}
\end{equation}
extends to a real analytic function of $(x^{1/N},u)$ near
$(0,0)$ for some positive integer $N$.
\end{lemma}
\begin{proof}
We prove uniform complex bounds first in each $u$ coordinate
and then jointly. We use preparation once more for the
dependence on $x$.

\par\noindent\textbf{Step 1. One coordinate at a time.}
Take one coordinate $y$ of $b$ last, with $x$ and the other
coordinates as parameters. By analytic cell decomposition, the
partial derivatives in $y$ of all components of $V$ exist in
the open fiber interval except at finitely many points on each
line. Their common domain of existence and the derivatives are
definable by limits, and the derivatives are bounded by $L$.
Include the exceptional points, the faces and $y=0$ in $D$.
Apply \eqref{eq:prep} simultaneously to the derivatives on
their common domain with $y\ne0$. Add the graphs of all finite
fiber endpoints, point cells and centers to $D$, restricting to
the box. Do this in every coordinate. For each
$x$ this is a finite union of graphs over at most $\kappa-1$
coordinates, proving the dimension assertion. A center outside
the box is at least as far from a point in it as its boundary.

Take a real box about $p(x)$ of radius $c_1\delta(x)$
with $0<c_1<c/2$. At each point of this box and in each
coordinate, the relevant center and the cell ends are
at distance at least $c_1\delta(x)$ on that line.
The prepared derivative extends holomorphically to a
disc of radius $c_2\delta(x)$ there, with a bound independent
of the point and $x$. Indeed, for a displacement $\zeta$ the
factor $|y-\xi|^\beta$ extends as
$|y-\xi|^\beta(1+\zeta/(y-\xi))^\beta$ with the branch
at one. For small enough $c_2>0$ the unit arguments stay
in a fixed complex neighborhood of their cube on which
$U$ extends and is bounded. The remaining prefactor on the
real axis is bounded by the Lipschitz bound divided by the
positive minimum of the unit. There are only finitely many
preparations. Integrating the extended derivative in this
coordinate, starting at the real value, now gives a uniform
bound on the one-variable extensions of \eqref{eq:boxdiff}
to discs of fixed radius in $u$.

\par\noindent\textbf{Step 2. Joint extension in $u$.}
Fix real $x$ and scale a smaller, fixed real box around $u=0$
to $[-1,1]^\kappa$. By Step~1 each slice in one coordinate
with the others real extends holomorphically, with uniform bound,
to a common ellipse with foci $\pm1$. A bound $M$ there gives
the Chebyshev coefficient estimate $2M r^{-k}$ at order $k$,
where the ellipse has parametrization $z=(w+w^{-1})/2$,
$|w|=r>1$. Indeed this is the Laurent coefficient estimate
after the substitution. Integrating first in a coordinate of
largest index bounds the tensor coefficient at $\nu$ by
$C r^{-\max_j\nu_j}$.
Since the Chebyshev polynomials satisfy
$T_k((w+w^{-1})/2)=(w^k+w^{-k})/2$, the series converges
normally on a product of smaller ellipses of parameter
$r'$ with $(r')^\kappa<r$. It agrees with the original function
on the real box by uniqueness of the cosine series, or by
polynomial density. We have a common complex polydisc
$|u|<R$ at zero with a uniform bound for all small real $x$.

\par\noindent\textbf{Step 3. Taking a root of $x$.}
Write $G(x,u)$ for \eqref{eq:boxdiff}. Take $R/8<c$. By the
distance bound on $p$ and inclusion of the boundary in $D_x$,
both arguments of $V$ stay in the box for real $|u|<R/8$.
Here $|G|\le L|u|$, and $G$ is definable since $p,\delta$ are
definable and $\delta>0$. Apply \eqref{eq:prep} to its real
components with $x$ last. For the first interval $0<x<c(u)$
refine the base by analytic cells for the coefficients and
$c(u)$. Some cell is open since they cover $|u|<R/8$.

On this open cell the center is zero and $c(u)>0$ is continuous.
For fixed $u$, bounded unit arguments as $x\downarrow0$ require
$b_j(u)=0$ whenever $\beta_j<0$. For a nonzero component,
$\alpha\ge0$ by boundedness of $G$ and positivity of the unit
on the closed cube. Clearing denominators by $x=t^N$ thus gives
a joint analytic extension of $G(t^N,u)$ from $t>0$ to a
neighborhood of $(0,u_*)$ for any $u_*$ in this cell.

We must transfer this extension from $u_*$ to zero, with
the same ramification. For small $t_0>0$ take Chebyshev
coefficients $c_k(u)$ in $t$ on $[0,t_0]$, using the affine
change to $[-1,1]$. The endpoint $t=0$ has measure zero.
Step~2 gives holomorphic, uniformly bounded coefficients for
$|u|<R$. Indeed the bounded extensions for real $t>0$ are
measurable in $t$ by the tensor series construction, so
integration preserves holomorphy.
On a complex polydisc about $u_*$ of some radius
$0<r_0<R/4$ we have $|c_k|\le C r^{-k}$ for an $r>1$
by the joint analytic extension there, taking $t_0$ small.
The extensions in $u$ agree for positive $t$ by uniqueness.
Hadamard's three-circle theorem on complex lines through
$u_*$, with radii $r_0,R/4,R/2$, gives
$|c_k|\le C r^{-\alpha k}$ throughout $|u-u_*|<R/4$
with a fixed $\alpha>0$. This includes a neighborhood of zero.
The Chebyshev series therefore converges holomorphically for
$t$ near $[0,t_0]$ and $|u-u_*|<R/4$.
For each real $0<t<t_0$ it equals $G(t^N,u)$ near $u_*$
by the expansion of the analytic function there, and hence
on this whole polydisc by uniqueness in $u$.
\end{proof}

\subsection{Choosing a curve away from the exceptional set}
We finish Theorem~\ref{thm:ode} in one dimension first, since
the two-dimensional construction will solve scalar equations on
graphs. In either dimension take a finite list of definable curves
tending to zero, including zero itself. If $b$ is one of them
as a germ, it is already Puiseux. Otherwise choose $c$ maximizing
the exponent $\gamma$ in \eqref{eq:dist} over the list. Put
\begin{equation}\label{eq:approx}
          \delta(x)=x^\gamma,\qquad p(x)=c(x)+\delta(x)w .
\end{equation}
It suffices to arrange, for $D$ from Lemma~\ref{lem:boxes},
that some $c_0>0$ satisfies
\begin{equation}\label{eq:separation}
                 \dist(p(x),D_x)\ge c_0\delta(x)
\end{equation}
for all small $x$.

\par\noindent\textbf{One component.}
Take all branches of the finite fibers $D_x$ tending to zero,
using cell decomposition. Failure of \eqref{eq:separation}
would imply that the definable ratio of distance to $\delta$
tends to zero. Some branch would be at distance $o(\delta)$
from $p$ and hence from $b$, contradicting maximality of
$\gamma$.

\par\noindent\textbf{Analytic solution under \eqref{eq:separation}.}
We give the deduction for both dimensions. Write $b=p+\delta v$,
so $v\to0$. Then
\begin{equation}\label{eq:regular}
 xv'+(a+\gamma)v=
 \frac{V(x,p+\delta v)-V(x,p)}{\delta}
       +\frac{V(x,p)-xp'-a p}{\delta}.
\end{equation}
The first term is analytic in $(x^{1/N},v)$ at $(0,0)$
by Lemma~\ref{lem:boxes}. The second is a Puiseux germ
with limit $V_*(w)+R_0-(a+\gamma)w=0$.
Enlarge $N$ as needed and call the right-hand side
$G(x^{1/N},v)$. The derivative in $v$ at zero has real
maximum-norm operator bound $L$. Its complex maximum-norm
bound is the same by the absolute row sums.
Thus on a small complex polydisc the derivative has norm
at most $L'<a+\gamma$.

For $z=x^{1/N}$ the equation for $v$ has the integral form
\[
       f(z)=\int_0^1 t^{a+\gamma-1}
                 G(t^{1/N}z,f(t^{1/N}z))\ud t .
\]
On bounded holomorphic functions in a small disc, the right
side is a contraction on a small closed ball centered at zero.
Indeed the factor is $L'/(a+\gamma)$ and the image of the
zero function is arbitrarily small as the disc shrinks,
since $G(0,0)=0$. The fixed point agrees with $v(x)$ at
$z=x^{1/N}$ by the same contraction for bounded solutions on
the positive axis. This proves the Puiseux conclusion, in
particular for $\kappa=1$.

\par\noindent\textbf{Two components.}
Now suppose $\kappa=2$. The fibers $D_x$ can be covered, for all
small $x$, by a fixed finite collection of graphs
\begin{equation}\label{eq:lipgraph}
             b_j=\phi(x,b_i),\qquad \{i,j\}=\{1,2\},
\end{equation}
with $\phi$ definable, valued in $[-1,1]$ and $1$-Lipschitz
in $b_i$ on $[-1,1]$. To see this, decompose with $x$ first.
Each one-dimensional fiber piece is vertical or an analytic
graph over an interval. Split the graphs where the absolute
derivative is at most one or greater than one, using another
cell decomposition and separating derivative signs. Invert the
strictly monotone pieces in the latter set. Vertical pieces
and isolated points are covered by constant graphs with the
appropriate choice of base. Take one-sided limits at any
missing interval endpoints and extend by constants. All these
operations are definable, and finitely many cells suffice.

For each graph use the already proved scalar result to solve
\[
 x c_i'+a c_i= V_i(x,c),\qquad c_j=\phi(x,c_i).
\]
The scalar right-hand side is definable on the full strip
$|c_i|\le1$, tends uniformly to zero and, by the maximum norm,
has Lipschitz constant at most $L<a$ in $c_i$.
The resulting two components are definable since the first
has a convergent Puiseux series and the second is its
composition with $\phi$. Include this $c$ in the list
whenever both components tend to zero.

Divide the distance from $p$ to each covering graph by $\delta$.
These finitely many ratios are definable in $x$ by
\eqref{eq:approx} and real quantification over the graphs, so
each has a limit in $[0,\infty]$. If \eqref{eq:separation}
fails, some graph \eqref{eq:lipgraph} is therefore within
$o(\delta)$ of $p$ for all small $x$. Since $|b-p|=o(\delta)$,
the Lipschitz bound gives
$|b_j-\phi(x,b_i)|=o(\delta)$. The scalar integral equations
then yield
\[
 \sup_{0<y\le x}|b_i(y)-c_i(y)|
 \le \frac{L}{a}\sup_{0<y\le x}|b_i(y)-c_i(y)|+o(x^\gamma).
\]
It follows that $|b_i-c_i|=o(\delta)$ and hence
$|b_j-c_j|=o(\delta)$ as well. This $c$ tends to zero
and had to be included, contradicting maximality of $\gamma$.
We have proved \eqref{eq:separation}. Equation~\eqref{eq:regular}
now proves the result in dimension two. Finally both sides
of \eqref{eq:briot} are definable along the Puiseux solution.
Equality almost everywhere implies equality on a sufficiently
short interval by o-minimality. This proves
Theorem~\ref{thm:ode}.\hfill$\square$

\section{Scalar comparison without a Puiseux assumption on the solution}\label{sec:lowdim}

We give an alternative proof of Theorem~\ref{thm:lowdim},
constructing the families of Theorem~\ref{thm:power}(3) along
a scalar solution of a continuous slope equation. Here the
threshold for choosing the speed is the least speed with
nonnegative minimum mean height velocity. It can be zero.

\subsection{Evaluation along a scalar solution}\label{sec:comparisons}
We use the cells and expansions of Section~\ref{sec:cells}.
Compare \cite[\S4.2]{LuThree} for a fixed control cube.
Call a function flat at $0+$ if it is $o(x^N)$ for every
positive integer $N$. The solution graph in the next two
lemmas need not be definable.

\begin{lemma}\label{lem:scalar}
Suppose $z'=V(x,z)$, $|z(x)|\le x$ for $0<x<x_0$, with $V$
continuous and definable on this region.
\begin{enumerate}
\item In each finite definable partition the graph eventually lies
in a single piece. Every real-valued definable function evaluated along the
graph is eventually $C^1$ and monotone.
\item If $D(x,z)$ is continuous, nonnegative and definable with
$D(x,z(x))>0$, then either $D(x,z(x))\ge c x^N$ for some $c,N>0$,
or a definable $\beta$ exists with $D(x,\beta(x))=0$ and
$z(x)-\beta(x)$ flat.
\item Fix a finite definable cell decomposition of the region.
Suppose $D(x)=\widetilde D(x,z(x))$ for all sufficiently small
$x>0$, where $\widetilde D$ is real-valued and definable on
each cell met by this part of the graph. If
$c x^N\le D(x)\le C$ for some $c,C,N>0$, then $|xD'(x)/D(x)|$
is bounded. Hence $D(t)\asymp D(x)$ on $x/2\le t\le x$, and
$D(t)/D(x)\to1$ when $t/x\to1$ as $x\downarrow0$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textbf{(1).} Refine the partition by analytic cells with $x$
first, including the domain boundaries and making any given
definable function analytic on its cells.
For a definable cell boundary $\beta(x)$ the derivative of
$z-\beta$ at a contact is $V(x,\beta(x))-\beta'(x)$. Eventually
this has fixed strict sign or vanishes identically. A fixed
strict sign permits at most one contact. In the second case
refine by the sign of $V(x,y)-\beta'(x)$. In the strip
immediately above the boundary this expression has fixed sign
or vanishes. A positive excursion of $z-\beta$ cannot have
two contact endpoints, since near both ends it lies in this
strip. The same argument works below. Thus eventually there
is equality or a strict side. Boundaries outside the region
are immaterial. On the resulting cell the derivative of a
definable function along the solution is again the evaluation
of a definable function, by the chain rule on strips or the
one-variable assertion on graphs. Applying the first assertion
to the sign of this derivative gives monotonicity.

\smallskip
\noindent\textbf{(2).} If there are no zeros on the fibers near
zero, the minimum over $|z|\le x$ is a positive definable function
of $x$ and has a power lower bound. Otherwise the zero fibers
are finite unions of closed intervals and points, with definable
boundary functions. By (1) a nearest boundary to $z(x)$ can be
chosen from a fixed one of these functions for small $x$.
If the distance is not flat, (1) applied to comparisons with powers
gives a lower bound $x^m$ for some $m$. Minimize $D$ on each fiber
at distance at least $x^m$ from the zeros. These minima are positive
and definable, giving the desired bound. The remaining possibility
gives $\beta$.

\smallskip
\noindent\textbf{(3).} By (1) the solution eventually lies
in one cell after refinement for analyticity and sign of
$\widetilde D$. On a strip, $xD'/D$ is the evaluation of
$x(\partial_x\widetilde D+V\partial_z\widetilde D)/\widetilde D$.
On a graph cell we differentiate the one-variable restriction.
In both cases the function to be evaluated can be extended by
zero off the cell, so $xD'/D$ is eventually monotone by (1).
A limit $+\infty$ would give $xD'/D\ge N+1$ and hence
$D=O(x^{N+1})$ by integration. A limit $-\infty$ would similarly
give $D\ge c'/x$ for some $c'>0$. Both contradict the bounds.
Thus $|\log(D(t)/D(x))|\le C'|\log(t/x)|$ for small $x,t>0$,
which gives both comparisons.
\end{proof}

A divergent speed ratio must eventually dominate an inverse
power if the solution has power asymptotics relative to all
definable centers. We need this even when the ratio itself is
not known to be a Puiseux germ.

\begin{lemma}\label{lem:subpower}
Suppose the graph in Lemma~\ref{lem:scalar} satisfies the following
comparison for every one-variable definable germ $\beta$. Either
$z=\beta$ eventually or $z-\beta\sim c x^\rho$ for some $c\ne0$ and
$\rho\in\mathbb Q$. If a positive definable function $f(x,z)$ tends
to infinity along the graph, then $f(x,z(x))\ge x^{-\delta}$ for
some $\delta>0$ and all small $x$.
\end{lemma}
\begin{proof}
Suppose to the contrary that $t(x)=1/f(x,z(x))$ tends to zero
more slowly than every positive power, by Lemma~\ref{lem:scalar}(1).
If $z$ is eventually definable this contradicts the one-variable
expansion. Otherwise the graph lies eventually in a strip on which
$1/f(x,y)$ is analytic with nonvanishing $y$-derivative, after
partitioning by the derivative sign. The case of zero derivative
on a strip would again give a one-variable definable $t$.
Write $y=B(x,t)$ for the definable inverse on this strip.

For each positive definable $a(t)$ near zero one has
$x<a(t(x))$ eventually by the power lower bound for $a$.
Thus in a cell decomposition of the inverse domain with $t$ first,
the points $(t(x),x)$ eventually lie in the first positive strip
$0<x<a(t)$, $0<t<t_1$, which therefore belongs to that domain.
Write $b(x,t)=\partial_t B(x,t)\ne0$ there.
For fixed $t$ the Puiseux order of $b$ in $x$ is
$\lim_{x\downarrow0}x\partial_x b/b$. This limit is definable
in $t$ with image in $\mathbb Q$, hence finite image by
o-minimality. Thus the order is eventually constant, say $p$,
and $x^{-p}b(x,t)\to c(t)\ne0$ with $c$ definable. Applying
the same argument to the difference from $c(t)$ and shrinking
the strip gives
\[
              |x^{-p}b(x,t)-c(t)|\le x^\eta
\]
for some fixed rational $\eta>0$. Indeed the difference either
vanishes as a germ or has a fixed positive leading exponent, and
a threshold for the inequality with a smaller exponent is definable.
The strip width has a power lower bound in $t$. Consequently for
fixed sufficiently small $t_0>0$ the estimate holds simultaneously
on $t(x)\le t\le t_0$ when $x$ is small. Integrating gives
\[
       x^{-p}(B(x,t_0)-z(x))=\int_{t(x)}^{t_0}c(t)\ud t+O(x^\eta).
\]
Write $c(t)\sim c_0 t^q$ with $c_0\ne0$. If $q\le-1$ the integral
diverges in magnitude more slowly than every inverse power of $x$,
contradicting the comparison with $B(x,t_0)$. If $q>-1$, subtract
$x^p\int_0^{t_0}c(t)\ud t$ from that definable germ.
The remaining difference divided by $x^p$ is asymptotic to
$-c_0t(x)^{q+1}/(q+1)$, also impossible.
\end{proof}

\subsection{The scalar slope and its critical speed}\label{sec:scalar-speed}
We use \eqref{eq:system} with the original drift in dimension
three, with $m=1$ and $\Nul$. By the target inversion following
the proof of Theorem~\ref{thm:point}, a neighborhood is attainable
from rest at each small time within the same integral budget.
To get Theorem~\ref{thm:power}(3), it suffices in analytic
coordinates to have, for each signed coordinate direction,
a continuous family starting at zero indexed by $A\downarrow0$.
For some $M,\epsilon>0$ the cost and duration must be at most
$C A^\epsilon$, with endpoint of norm at least $c A^M$ tending
in direction to that axis.
Indeed take $0<A\le(h/C')^{1/\epsilon}$ and pad initially at
rest, with $C'$ large. Finitely many exponents can be replaced
by common bounds. The resulting choice with power bounds
transfers back under the coordinate change.

Section~\ref{sec:reduction} applies to this dynamics from rest.
Write $a$ for the signed transverse coordinate and $W$ for
the scalar height. In the flow chart $\dot r=f(r,a,W)+u$,
so the integral cost for prescribed $r$ is at most
$\operatorname{Var} r+Ct$. The ramps and smooth pulses of
Corollary~\ref{cor:low} give the first two signed directions.
Indeed a linear ramp to $\pm A^2$ in time $A$ has control
amplitude $O(A)$ and gives transverse state
$O(A^3)$. For a smooth nonnegative nonzero $\varphi$ supported
inside $(0,1)$ the pulse $\pm A^2\varphi(t/A)$ gives transverse
endpoint
$\pm A^{2d+1}e_1\int_0^1\varphi^d+O(A^{2d+2})$
for the odd order $d$ of Section~\ref{sec:reduction}.
The subtraction of the orbit graph and the estimate
\eqref{eq:comparison} apply unchanged.

On a side $x=\sigma a>0$ use \eqref{eq:signed} with excursion
length $A$. The travel times are continuous for any real
$0<\nu<1/\max(d,q)$, with the ramps of sufficiently high order.
The parity alternatives give both signs unless $j,q$ are even.
Orient the height so $c>0$. If $q<d$ the scalar estimate also
takes the following form. On $W=0$,
$P(r,a)\ge c_1|r|^q-C|a|$ and $|g(r,a,0)|\le C(|r|^d+|a|)$.
Thus $F(r,a,0)\ge c_0|a|^j|g(r,a,0)|-C|a|^{j+1}$.
For an actual motion returning to $a(t)=0$, with $D=\max|a|$,
\[
 \dot W\ge c_0 |a|^j|\dot a|-C D^{j+1}-C|W|,
 \qquad \int_0^t |a|^j|\dot a|\ud s\ge D^{j+1}/(j+1).
\]
An integrating factor for $-C\sgn W$ yields
$W(t)\ge(c_1-C't)D^{j+1}$ at short times, impossible for a
negative return.

It remains to produce the negative direction for even $j,q$
with $q>d$. Set $W=x^jz$, $|z|\le x$, so $b=z/x$ in
Section~\ref{sec:duality}. Write $g(r,x,z)$ for the oriented
velocity there and $P(r,x,z)$ for the normalized height
velocity $p$. The latter equals the earlier $P(\sigma r,\sigma x)$
plus $z Q(\sigma r,\sigma x,x^jz)$ since $j$ is even. Both
extend analytically to zero. Let $d_0(x,z,s)$ denote $D(s)$
in \eqref{eq:primal}. The support inequality \eqref{eq:dual}
reads
\[
 P-vg\ge d_0(x,z,s)+\lambda(|g|-s),\qquad \lambda\ge0.
\]
The compact dual formula and \eqref{eq:Dlip} give a uniform
Lipschitz bound in $(z,s)$ at fixed $x$. The finite mixture
formula gives definability of $d_0$. For speeds in $[0,s_0]$ put
\[
 s_c(x,z)=\min\{s\ge0:d_0(x,z,s)\ge0\},\qquad
             s=\max(K_0 x,s_c/2).
\]
Indeed $d_0\ge-Cx$, and by \eqref{eq:data},
$\langle|g|\rangle\le C(\langle |r|^q\rangle^{d/q}+x)$.
For $\langle P\rangle\le0$ this is at most $C x^{d/q}$. Thus $d_0(x,z,s_0)>0$ and
$s_c\le Cx^{d/q}$. Use Lemma~\ref{lem:support} at $s$, $K_0x$
and $s_c$ when $s_c\ge K_0x$. Its test at $r=\pm x^\eta$,
$0<\eta<1/q$, gives $|v|+\lambda\le Cx^{\eta(q-d)}$ since
$x^{\eta d}\gg x^{d/q}$. The balanced mixture gives
$d_0\le Cx^{\eta q}$ and every active level satisfies
$|r|^q\le C(x^{\eta q}+x^{\eta(q-d)})$. The two active signs
with speed at least half the prescribed speed determine the
unique continuous definable slopes at fixed speed.

The chosen $v,\lambda$ at $s=\max(K_0 x,s_c/2)$ are continuous even if $s_c$ jumps.
Indeed any two distinct limits of critical speeds (including the value at the
point) bound an interval of zeros of the nondecreasing continuous value function
in $s'$, except that $s_c=0$ when $d_0(x,z,0)>0$, which persists locally. A nontrivial
interval of zeros extends to speed zero by convexity and monotonicity. If the
associated choices of $s$ differ, they lie within the zero interval and strictly
below its upper endpoint. There $\lambda=0$ since it is a subgradient of the value
in $s$ on the interior of a constant interval. With $\lambda=0$ the supporting
inequality is independent of the speed, so uniqueness gives the same slope at both
speeds.

To obtain $B'=x^j v$ in physical coordinates use the chosen
slope in
\begin{equation}\label{eq:graphode}
    z'=v(x,z)-jz/x,\qquad z=o(x),\qquad B(x)=x^j z(x).
\end{equation}
For existence start at $x=\varepsilon$ with $z=0$, use local existence for a
continuous right-hand side and integrate $(x^j z)'=x^j v$. The bound
$v=O(x^\alpha)$ gives $z=O(x^{1+\alpha})$ uniformly up to a fixed small upper
endpoint. For completeness, local existence away from $x=0$ follows by Euler
polygons on a rectangle with bounded continuous right-hand side. Their common
Lipschitz bound gives a uniformly convergent subsequence and uniform continuity
gives the integral equation in the limit. The estimate $|z|\le Cx^{1+\alpha}<x/2$
prevents exit and allows continuation. Extend by zero below $\varepsilon$.
Uniformly bounded derivatives on the two pieces give a subsequence converging on
the fixed interval, with the equation valid on every compact subinterval of $x>0$.
Thus Lemma~\ref{lem:scalar} applies with $V=v-jz/x$, definable
on $|z|\le x$, $x>0$, and continuous even at jumps of $s_c$
as shown above. We have $B'=x^j v\to0$. We now evaluate all
unmarked optimum quantities at $(x,z(x))$.
When comparing $P(z),g(z)$ with $P(\beta),g(\beta)$ the arguments $r,x$ are held
fixed.

\subsection{Two power estimates when the speed ratio diverges}
By Lemma~\ref{lem:scalar}(1) applied to $s_c/x$ along
\eqref{eq:graphode}, this ratio either tends to infinity or stays
bounded. In the first case we need power bounds for the time spent
on the graph and for the decrease in height. We first compare the
solution with a definable function $\beta(x)$, $|\beta|\le x$.
For these comparisons write $w=z-\beta$. Suppose a bounded
definable slope $v_\beta$ satisfies
\begin{equation}\label{eq:lowdim2}
|v-v_\beta|\le C |w|/s .
\end{equation}
If $s/x\to\infty$, then either $w=0$ eventually or $w\sim c x^\gamma$ for some
nonzero $c$ and rational $\gamma$. Indeed
\[
  w'=(-j+o(1))w/x+\Gamma,\qquad
        \Gamma=v_\beta-j\beta/x-\beta'.
\]
We have $|w|\le2x$. On an interval $(0,x_1)$ where
$w\ne0$, the propagator from $t$ to $x$ is $\exp(\int_t^x(-j+o(1))\,d\xi/\xi)$,
with the $o(1)$ evaluated at $\xi$. By Lemma~\ref{lem:scalar}(1) the alternative
is eventual equality. The homogeneous contribution from an initial point
$\varepsilon$ tends to zero at each fixed $x>0$, since the propagator is bounded
by $(x/\varepsilon)^{1/2}$. Thus $\Gamma\equiv0$ would give $w=0$.
Otherwise the Puiseux expansion gives $\Gamma\sim c'x^l$ with
$l\ge0$, since $v_\beta$ is bounded and $|\beta|\le x$ implies
boundedness of $\beta'$ by the same expansion. Integrating from
zero and setting $t=xu$, the propagator tends to $u^j$ and is bounded by
$u^{-1/2}$. Dominated convergence gives $w\sim c' x^{l+1}/(j+l+1)$. When instead
$s\ge K_0 x$, \eqref{eq:lowdim2} still implies that a superpolynomially small $w$
vanishes identically near zero. In fact $w'=O(|w|/x)+\Gamma$, and a nonzero
Puiseux $\Gamma$ contradicts such smallness by integration on $[x,2x]$. Then
$|w'|\le C|w|/x$ gives the assertion by integrating from $\varepsilon$ and letting
$\varepsilon\downarrow0$.

\par\noindent\textbf{The speed and the decrease in height.}
Suppose $s_c/x\to\infty$, so $s=s_c/2$. Write $D=-d_0(x,z,s)>0$.
Convexity gives $0\le\lambda\le D/s$. We show
\begin{equation}\label{eq:lowdim3}
s_c\ge c x^{1-\delta}\quad\hbox{for some }\delta>0,\qquad
    D\ge c x^M\quad\hbox{for some }M.
\end{equation}
For the first bound, suppose $s_c/x$ grows more slowly than every inverse power,
the only alternative by Lemma~\ref{lem:scalar}(1) applied to each comparison
with $x^{-1/m}$, $m=1,2,\ldots$. For any
definable $\beta$ as above, $s_c(x,\beta)$ is either $O(x)$ or larger than $s_c$
by a factor tending to infinity, by Puiseux expansion. In the former case take
$v_\beta$ at speed $K' x$ for sufficiently large fixed $K'$, so
$d_0(x,\beta,K'x)\ge0$. Lipschitz comparison gives $D\le C |w|$. Evaluating the dual at
$\beta$ on the two active controls at $z$ with velocities of each sign of
magnitude $u\ge s/2$ gives \eqref{eq:lowdim2}. Indeed $|w|\le 2x=o(s)$, so their
speeds at $\beta$ exceed $K'x$. Thus $P(z)-v_\beta g(z)\ge-C|w|$ there, while
$P(z)-vg(z)\le\lambda u$. The two signs give \eqref{eq:lowdim2}.

In the latter case let $S=s_c(x,\beta)\gg s_c$. At $s_c$ the value at $\beta$ is
at least $-C|w|$ by comparison with $z$. Convexity on $[0,S]$ with value zero at
$S$ implies $d_0(x,\beta,0)\ge-2C |w|$. Thus $D\le C' |w|$. Take $v_\beta$ at
$S/2$, where the multiplier is $O(|w|/S)$ again by convexity. Then
$P(\beta)-v_\beta g(\beta)\ge-C'|w|$ for every $r$. The same active-point
comparison gives \eqref{eq:lowdim2}. We have shown that for every definable center
$\beta$ the difference $z-\beta$ has a nonzero power asymptotic or is identically
zero. Centers outside $[-x,x]$ already have this property because $z=o(x)$.
Lemma~\ref{lem:subpower} applied to $\max(1,s_c(x,z)/x)$,
eventually $s_c/x$ on the solution, contradicts the assumed
slow growth. This proves the first bound in \eqref{eq:lowdim3}.

For the second, convexity gives $D\ge -d_0(x,z,K_0 x)/2$. If there is no power lower
bound for $-d_0(x,z,K_0 x)$, apply Lemma~\ref{lem:scalar}(2) to the positive part of
$-d_0(x,z,K_0 x)$. This gives a definable $\beta$ superpolynomially close with
$s_c(x,\beta)\le K_0 x$. As in the case $s_c(x,\beta)=O(x)$,
we obtain \eqref{eq:lowdim2}. Hence $w=0$, a contradiction.

\subsection{Realizing a negative displacement on the graph}
Suppose $s_c/x\to\infty$. On a branch of speed $u=|g|$ in a
minimizing mixture the discrepancy \eqref{eq:residual-height} is
\begin{equation}\label{eq:lowdim4}
H=x^j[\lambda(u-s)-D] .
\end{equation}
By Section~\ref{sec:cells} choose active levels and minimizing
mixtures definably in $(x,z)$ at the selected speed. Along the
solution each selected $r$ is eventually monotone and $C^1$ by
Lemma~\ref{lem:scalar}(1) and tends to zero by a power. For
$u\ge c s$ the travel time from zero to $A$ or back is
$O(A^\delta)$ by \eqref{eq:lowdim3}, and $|H|/u\le C l$,
where $l=x^jD/s$.

Since $s=s_c/2>0$ and $D=-d_0(x,z,s)$, the functions $s$,
$x^jD$ and $l$ are evaluations of definable data. All have power
lower bounds by \eqref{eq:lowdim3} and $s\le s_0$, and tend to
zero by $s\le Cx^{d/q}$, $D\le Cx$ and $x/s\to0$.
Lemma~\ref{lem:scalar}(3) thus applies to each. By part~(1),
$s,l$ eventually increase and the comparisons below hold on
a whole interval near zero.

\par\noindent\textbf{Case 1. $\lambda=0$.}
Use one active branch of each sign with $u\ge s/2$. The
residual is everywhere negative and its absolute integral
is bounded below by a power by \eqref{eq:lowdim3} and the
uniform upper speed bound.

\par\noindent\textbf{Case 2. $\lambda>0$.}
The mean speed is exactly $s$. Use the two passages of
Section~\ref{sec:excursion} on the support of a minimizing
mixture of at most four points. If all speeds are at least
$c s$, the smallest $u_\pm$ of each sign again satisfy
$1/u_++1/u_-\ge2/s$. With the scalar residual
\eqref{eq:lowdim4}, the sum per unit distance is
\[
 x^j[2\lambda-(D+\lambda s)(1/u_++1/u_-)]\le-2l
\]
and the sum of absolute values is at most $C l$.
Integrating on $[A/2,A]$ gives a lower bound $c A l(A)$
for the magnitude by Lemma~\ref{lem:scalar}(3) applied to $l$.

Otherwise choose a support speed $u_0=o(s)$ of fixed sign
of velocity or zero. As in \eqref{eq:slowtime}, insert the
interval of duration $16A/s(A)$ at the maximum between fast
branches of opposite signs with speeds at least $s/2$.
For zero velocity wait on that level. For nonzero velocity
use the interval $[A_0,A]$ in the appropriate direction.
Since $s$ increases and $u_0=o(s)$, for each fixed
$\eta\in(0,1)$ the travel time on $[(1-\eta)A,A]$ exceeds
$16A/s(A)$ for small $A$. Strict monotonicity of the time
integral gives a continuous $A_0$ with $A-A_0=o(A)$.
The duration is $O(A^\delta)$. Since $A_0/A\to1$,
Lemma~\ref{lem:scalar}(3) applied to $x^jD(x)$ gives
$x^jD(x)\sim A^jD(A)$ uniformly on $[A_0,A]$.
The slow contribution is at most $-8A l(A)$ with absolute
value at most $C A l(A)$, by $0\le\lambda\le D/s$.
Each fast contribution is at most $A l(A)$ since $H/u\le l$,
and its absolute integral is $O(A l(A))$. Thus
$-\int H\ud t\ge6A l(A)$ with the insertion. In all cases
$-\int H\ud t\ge c A^M$ for some $M$ and
$\int |H|\ud t\le C|\int H\ud t|$.

\par\noindent\textbf{Passage to integrable controls.}
In both cases we traverse each branch by the time integral $dx/u$
with its indicated orientation. On an open interval $r$ is $C^1$ in time and
monotone, with a continuous limit at each end. Hence it is absolutely continuous,
since integrating its derivative on interior subintervals and taking limits gives
the total increment. Its variation is bounded above by a positive power of $A$ by
the active-point estimates. The times at which each branch starts or stops vary
continuously with $A>0$. For the full fast branches this uses convergence of
$\int_0^A dx/u$. For truncated branches it uses continuity of the limits of
integration and positivity of the speed. Thus their derivatives as functions of
time, extended by zero, vary continuously in $L^1$. Indeed they are truncations of
fixed integrable profiles on a common time axis followed by translation or
reflection. On a slow moving branch this argument is local near any given $A>0$
away from $x=0$. Waiting at zero velocity has constant $r$ and zero derivative.
Insert linear ramps as after \eqref{eq:comparison}, at endpoint
error of order at most their total duration. The lifted endpoint
approaches the negative height direction with the power bounds
of Section~\ref{sec:scalar-speed} on cost, duration and endpoint
norm. Continuity in $L^1$ after initial padding follows for $\dot
r$ by the truncation argument, and for $f$ by uniform convergence of the
integrated profiles and of the transverse solutions. The inserted ramps have total
duration $o(A^M)$ and the graph comparison error is $o(|\int H|)$. This proves the
desired negative family in the case \eqref{eq:lowdim3}.

\subsection{Excluding a negative return at bounded critical speed}
If the preceding construction is unavailable, then $s_c=O(x)$
by Lemma~\ref{lem:scalar}(1). Put $S=\max(K_0 x,s_c)$ and take
$V,L$ to be the dual slope and multiplier at $S$.
Thus $d_0(x,z,S)\ge0$. Since $s\le S\le 2s$, the subgradient inequality and
\eqref{eq:slopemon} give $0\le\lambda\le L$ and
\begin{equation}\label{eq:lowdim5}
|V-v|\le C L .
\end{equation}
Indeed when $s<S$ we have $d_0(x,z,s)<0$. On the two active
signs at $s$ with $u\ge s/2$, the bounds $P-Vg\ge L(u-S)$
and $P-vg\le\lambda u$ also give \eqref{eq:lowdim5} directly.

If $P-vg\ge0$ for all $r$ along the graph, we already have a nonnegative residual
for $B$ and need no further argument on this side. Otherwise, by the conclusion of
Lemma~\ref{lem:scalar}(1), $d_0(x,z,s)-\lambda s<0$ throughout a sufficiently
short interval. In that case $L>0$, since $L=0$ would give $V=v$ by
\eqref{eq:lowdim5} and then $P-vg\ge0$ by \eqref{eq:dual} at $S$. We show that
$L$ is bounded below by a power. This ensures that its integral on an interval to
zero controls its endpoint value times the interval length.

\par\noindent\textbf{Comparison with the zero set.}
If $L$ has no power lower bound, Lemma~\ref{lem:scalar}(1) applied to
the comparisons with $x^m$ for all integers $m\ge1$ implies that $L$ is flat. Consider
the continuous nonnegative quantity
\[
          J(x,z)=|d_0(x,z,0)|+|d_0(x,z,K_0 x)|.
\]
Both terms are at most $C xL$ along the graph, since the value is nondecreasing,
its value at zero is at least $-SL$, and its value at $K_0 x$ is at most
$d_0(x,z,s)<s\lambda$. If $J=0$ then the value is zero on $[0,K_0 x]$. In
\eqref{eq:dual} at speed zero a positive multiplier can be discarded while
preserving the inequality. Thus a dual with multiplier zero is also valid at
$s=S=K_0 x$, giving $\lambda=0$ by uniqueness. This contradicts the strict
inequality. Thus $J>0$, and Lemma~\ref{lem:scalar}(2) gives a definable $\beta$
with $J(x,\beta)=0$, $w=z-\beta$ smaller than every power and $w\ne0$. At $\beta$
and $K_0 x$, write $v_\beta$ for the unique dual slope. We have $P(\beta)-v_\beta
g(\beta)\ge0$ for every $r$.

When $s=s_c/2$, write $D=-d_0(x,z,s)>0$. Then $\lambda\le D/s$ by convexity.
Lipschitz comparison of $d_0$ at $\beta$ gives $D\le C|w|$, since
$d_0(x,\beta,s)\ge0$. Testing $P(\beta)-v_\beta g(\beta)\ge0$ on the two fast
active signs as in the proof of \eqref{eq:lowdim3} gives \eqref{eq:lowdim2}, so
$w=0$, a contradiction.

It remains to consider $s=K_0 x$. Set $e=d_0(x,z,s)$.
Since $J(x,\beta)=0$, $|e|\le C|w|$. The two fast signs
at $z$ and the supporting inequality at $\beta$ give
\begin{equation}\label{eq:lowdim6}
|v-v_\beta|\le \lambda+C|w|/s.
\end{equation}
The comparison of active speeds in Lemma~\ref{lem:lip} applies
exactly here, with $b=z/x$, $\tilde b=\beta/x$,
$\tilde\lambda=0$ and $\delta=|w|$. Indeed, if
$\lambda s\gg |w|$, \eqref{eq:highchange} requires $u\ge s/10$
at every active point. Then \eqref{eq:inverseest} bounds
the derivative difference at speed $y$ by $C|w|/y$.
The comparison of minima for unequal speeds and stationarity
at equal speeds give the same strict ordering of speeds as
in Step~2 of the lemma, impossible by Step~3. Thus
\eqref{eq:lip} gives \eqref{eq:lowdim2} also in this case.
The flat difference must vanish. This contradiction proves
the lower power bound for $L$.

\subsection{Integration of the comparison inequality}
On this side put
\[
       \widetilde B(x)=\int_0^x \xi^j V(\xi)\,d\xi,\qquad
       l(x)=x^j L(x),\qquad I(x)=\int_0^x l(\xi)\,d\xi .
\]
The unique dual slopes $V,L$ at $S=\max(K_0x,s_c)$ are
evaluations of definable functions, hence continuous near $0+$
by Lemma~\ref{lem:scalar}(1). Both tend to zero by the dual
estimates, so $\widetilde B'(0)=0$. If $P-vg\ge0$ we simply
take $\widetilde B=B$, $l=I=0$. Otherwise
$|\widetilde B-B|\le C I$ by \eqref{eq:lowdim5}. The bounded
positive evaluation $l=x^jL$ inherits a power lower bound
from $L$. Thus Lemma~\ref{lem:scalar}(3) applied to $l$ on
$[x/2,x]$ gives $x l(x)\le C I(x)$. On $B$, \eqref{eq:dual}
at $S$ reads in the original height units
\[
 F(r,x,B)-x^j V\,g_{\rm phys}(r,x,B)
       \ge l(x)\big(|g_{\rm phys}(r,x,B)|-S\big).
\]
Here $g_{\rm phys}$ and $F$ are the actual velocities of $x,W$
before the substitution $W=x^j z$. Since $S=O(x)$ the right
side is at least $l(x)|g_{\rm phys}|-C I(x)$.
For $Y=W-\widetilde B(x)$ on an actual motion we obtain
\[
              \dot Y\ge l(x)|\dot x|-C I(x)-C|Y|.
\]
For $l=I=0$ this follows directly from the nonnegative
residual. Otherwise bounded derivatives in physical coordinates
bound the effect of replacing $B$ in the fields by $W$ by
$C(I+|Y|)$.

If this applies on both sides the graphs join $C^1$ across
zero. The inequality holds there by $F(r,0,0)\ge0$ and the
vanishing slopes. For a motion from zero ending at $a(t)=0$,
let $M$ be the largest $I$ reached on either side. The chain
rule and $I(0)=0$ give $\int l|\dot x|\ud t\ge M$. An
integrating factor for $-C\sgn Y$ yields
$Y(t)\ge e^{-Ct}M-Cte^{Ct}M\ge0$ for short times.
The integral budget gives uniform smallness in the flow chart,
so this excludes the negative height axis, contradicting
attainability from rest. Thus some side supplies the negative
family. Together with the other signed directions this proves
Theorem~\ref{thm:power}(3) in dimension three for $p=1$,
as claimed in Theorem~\ref{thm:lowdim}.\hfill$\square$

\section*{Use of artificial intelligence}
OpenAI Codex was used extensively in developing and checking the
mathematical arguments, locating and comparing sources, writing
and reorganizing the manuscript, producing the figures and
preparing and running the reproducibility checks. The computations
check selected finite identities and estimates. The conclusions
rest on the proofs in this article. The author takes responsibility
for the manuscript.

\end{document}